\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,mathtools}
\usepackage[letterpaper,textwidth=6.46in,textheight=9.22in,headsep=15pt,footskip=25pt]{geometry}
\usepackage{booktabs,fancyhdr}
\usepackage[hidelinks,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={Veselov's conjecture on Hermite Wronskians}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\He}{\operatorname{He}}
\newcommand{\Wr}{\operatorname{Wr}}
\newcommand{\core}{\operatorname{core}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F}
\newcommand{\OO}{\mathcal O}

\allowdisplaybreaks
\newtheorem{comparison}{Comparison}

\newcommand{\pp}{\mathfrak h}
\AtBeginDocument{%
 \setlength{\abovedisplayskip}{7pt plus 3pt minus 2pt}%
 \setlength{\belowdisplayskip}{7pt plus 3pt minus 2pt}%
 \setlength{\abovedisplayshortskip}{2pt plus 2pt}%
 \setlength{\belowdisplayshortskip}{4pt plus 2pt minus 1pt}}
\title{\bfseries\Large Veselov's conjecture on Hermite Wronskians}
\author{Khai-Hoan Nguyen-Dang}
\date{}
\begin{document}
\maketitle

\begin{abstract}
We prove Veselov's conjecture that the Wronskian of any finite family of distinct Hermite polynomials has only simple zeros away from the origin. 
\end{abstract}

\section{Introduction}\label{intro}

Let $H_n$ be the Hermite polynomials defined by
$\sum_{n\ge0}H_n(z)t^n/n!=\exp(2zt-t^2)$.
For an increasing sequence $\boldsymbol n=(n_1,\ldots,n_r)$
of nonnegative integers, put
\[
  \mathcal W_{\boldsymbol n}(z)
   =\Wr(H_{n_1},\ldots,H_{n_r})(z)
   =\det\bigl(H_{n_j}^{(i-1)}(z)\bigr)_{1\le i,j\le r}.
\]
Every zero of this determinant has triangular multiplicity.
At the origin the multiplicity can be arbitrarily large.
In the 1990s Veselov conjectured that a multiple zero could
occur only there \cite[\S6, Conjecture~1]{FHV}.

\begin{theorem}\label{main}
For every $r\ge1$ and every $0\le n_1<\cdots<n_r$, every nonzero
complex zero of $\Wr(H_{n_1},\ldots,H_{n_r})$ is simple.
\end{theorem}

Here is the elementary reason for the triangular numbers.
At any point, elimination gives a basis of the span of the $H_{n_j}$
with distinct Taylor orders. Since $\partial_z^2-2z\partial_z$
preserves the span, these orders are closed under subtraction
of two whenever the result is nonnegative. If there are $l$ even
and $m$ odd orders, the leading Vandermonde determinant gives
\[
 \ord_z\mathcal W_{\boldsymbol n}
   = l(l-1)+m^2-\binom{l+m}{2}=\binom{l-m}{2}.
\]
At zero, $l$ and $m$ count the even and odd indices, respectively,
by parity and linear independence. For instance, the indices
$1,3,\ldots,2r-1$ give order $r(r+1)/2$. At every other point
the theorem rules out all triangular numbers greater than one.

\subsection{Background}
One source of the question is the spectral theory of the harmonic
oscillator. In Crum's construction \cite{Crum}, using the oscillator
eigenfunctions $e^{-z^2/2}H_{n_j}(z)$ gives, up to an additive
constant, the potential
\[
               z^2-2\frac{d^2}{dz^2}\log\mathcal W_{\boldsymbol n}(z).
\]
Oblomkov's classification of monodromy-free rational
Schr\"odinger operators with quadratic growth gives precisely
these potentials in the normalized setting \cite{Obl}.
A zero of order $k$ contributes $2k$ to the coefficient of the
double pole. Thus off the origin all these coefficients are two.
In particular the simple locus studied by Felder and Veselov
\cite{FV} is characterized by $l-m\in\{-1,0,1,2\}$ at the
origin. For the relation with the Stieltjes equations and the
fourth Painlev\'e hierarchy, see \cite{Ves}.

For consecutive degrees Karlin and Szeg\H{o} determined the number
of real zeros and proved that they are simple \cite{KS}. The same
determinants occur as generalized Hermite polynomials in
the description of rational solutions of Painlev\'e~IV
\cite{NY}. Simplicity in this family and in the generalized
Okamoto family is recorded in \cite[Proposition~A.1]{MR}.
Dur\'an gave a direct proof for consecutive degrees
using exceptional Hermite polynomials \cite{Duran}.
Garc\'ia-Ferrero and G\'omez-Ullate proved the assertion for
two arbitrary degrees in their work on oscillation of Wronskians
\cite[Proposition~3.2]{GFGU}. Grosu and Grosu studied the Newton
polygons and congruences of Hermite Wronskians and proved the
conjecture for the partitions $(n,k,k-1,\ldots,1)$ \cite{GG}.
Wu and Zhang treated three classes of arithmetic progressions
\cite{WZ}.

The arithmetic question is particularly natural in the
description by partitions. Bonneux and Stevens found a recurrence
involving partitions of the two preceding sizes \cite{BS}.
Bonneux, Hamaker, Stembridge and
Stevens identified Wronskians of Appell sequences with Schur
specializations \cite{BHSS}. Bonneux, Dunning and Stevens
expressed the coefficients of Hermite Wronskians in terms of
cores and quotients \cite{BDS}. Here we keep all the skew
Schur coordinates throughout the recursion. A coordinate of
weight three will remain a unit when the two coordinates in
the simplicity question cease to be units.

\subsection{The two coordinates}
Use the monic polynomials
$\He_n(a)=2^{-n/2}H_n(a/\sqrt2)$, with generating series
$\exp(az-z^2/2)$. Put $\lambda_i=n_{r+1-i}-r+i$ and
$N=|\lambda|$. With $\mathfrak h_\lambda$ the product of the
hook lengths, we have
\[
 W_\lambda(a):=
 \frac{\Wr(\He_{n_1},\ldots,\He_{n_r})(a)}
      {\prod_{j<k}(n_k-n_j)}
 =\mathfrak h_\lambda s_\lambda[a,-1,0,\ldots].
\]
Here $s_{\lambda/\nu}[p]$ denotes the skew Schur function
at power sums $p=(p_1,p_2,\ldots)$. Its Jacobi--Trudi entries
are $h_{\lambda_i-i-\nu_j+j}$, where
\[
 \sum_{m\ge0}h_m z^m=\exp\Big(\sum_{k\ge1}p_k z^k/k\Big),
 \qquad h_m=0\quad(m<0).
\]
The Wronskian entries are $n_j!\,h_{n_j-i+1}[a,-1,0,\ldots]$.
Transpose, reverse both orders, and use
$\mathfrak h_\lambda=\prod_j n_j!/\prod_{j<k}(n_k-n_j)$.

Write $D_k=p_k^\perp=k\partial_{p_k}$ for the adjoint of
multiplication by $p_k$ in the Hall inner product, in which the
Schur functions are orthonormal. The operator $D_k$ removes
a rim hook of length $k$ with sign $(-1)^{\rm height}$,
where the height is the number of occupied rows minus one.
Also $s_\nu^\perp s_\lambda=s_{\lambda/\nu}$.
We use the conventions of \cite[Ch.~I]{Mac}.

For $a\ne0$ take
\[
     y=a^2,\qquad x=-\frac{1+y^{-1}}2,\qquad
     p(x)=(1,1+2x,0,\ldots).
\]
Differentiating \emph{before} using homogeneity gives
\begin{equation}\label{herm}
 \frac{W_\lambda(a)}{\mathfrak h_\lambda a^N}=s_\lambda[p(x)],
 \qquad
 \frac{W'_\lambda(a)}{\mathfrak h_\lambda a^{N-1}}
        =s_{\lambda/(1)}[p(x)] .
 \tag{H}
\end{equation}
A multiple zero would therefore make the first two coordinates
of the same array vanish. As usual $s_{\lambda/\nu}=0$ for $\nu\not\subseteq\lambda$.

\paragraph{Cores and quotients.}
The beta set of $\lambda$ is $\{n_1,\ldots,n_r\}$.
Padding the partition by a zero replaces it by
$\{0,n_1+1,\ldots,n_r+1\}$. For a positive integer $b$, sort the
beads into runners by their residues modulo $b$, subtract the
residue on each runner and divide by $b$. The resulting beta
sets give the $b$-quotient. Packing each runner into its
smallest positions gives the $b$-core $\core_b\lambda$.
We keep the same padding when comparing quotients.

A hook corresponds to a bead and a vacant position of smaller
index, with length their difference. In particular $W_j^{(p)}$,
the total size of the $p^j$-quotient, counts the hooks divisible
by $p^j$, and $v_p(\mathfrak h_\lambda)=\sum_{j\ge1}W_j^{(p)}$
for $p$ prime. Removing rim hooks of lengths $bk$ corresponds to
removing rim hooks of lengths $k$ on the runners, with a sign
correction depending only on the endpoints. Indeed, compare
the bead orders by position and by runner followed by position.
The change of the relative permutation sign accounts for
exactly the crossings on different runners.

For $b=2$ the packed set has $l$ even and $m$ odd beads.
Its partition has size $\binom{l-m}{2}$. Thus, by the order at
zero and parity, or by maximal domino removal \cite[Theorem~1]{BDS},
\begin{equation}\label{rem}
 W_\lambda(a)=a^{|\core_2\lambda|}R_\lambda(a^2),\quad
 R_\lambda(0)\ne0,\quad \deg R_\lambda=W_1^{(2)} .
 \tag{R0}
\end{equation}
Consequently the first entry in \eqref{herm} equals
$\mathfrak h_\lambda^{-1} y^{-W_1^{(2)}}R_\lambda(y)$.

For a partition with all multiplicities even the indices
come in consecutive pairs, so $W_\lambda(0)\ne0$. In this case
Theorem~\ref{main} supplies the simplicity hypothesis for the
exceptional zeros in \cite[Theorem~2.3]{KM}.

\subsection{Outline of the proof}
The essential choice is to measure both entries in \eqref{herm}
relative to \emph{all} the minors. Normalize the valuation by
$v(2)=1$. At a putative common zero, pass to a dyadic embedding
and multiply the entire array $s_{\lambda/\nu}[p(x)]$ by one
scalar so that its minimum valuation is zero.
Proposition~\ref{dyadic} bounds the smaller valuation of the first
two entries by a strict inequality, $d<3/4$. It applies also
to a second specialization which recurs after taking quotients.

Section~\ref{terminal-section} gives the reduction. At level zero the
Artin--Hasse exponential reduces the problem to a four-core.
At positive level the two-quotient produces two arrays one level
lower. We call these the children. When $d>0$ both contribute
to the first two minors. Separating two parameters that normally
vary together lets us lift a pair of equations with invertible
Jacobian. A first failure at level $h$ would consequently produce
a point of level $h$ in the field of a zero of level $h-1$.

The expected degree obstruction is easy to describe. A point
of level $h$ generates a field of ramification index divisible
by $2^h$. If each level cost at most a factor two in the count
of conjugates, the field at level $h-1$ would be too small.
There are two difficulties. The fields along the chain of zeros
need not be nested, and a disk can contain four equally separated
zeros. We address the first by using a single ramification
filtration, with a change of scale for each field
(Section~\ref{ram}). The ratio $Q$ in that
filtration starts at $2^h$ and ends at one.

Proposition~\ref{assertions} in Section~\ref{induction} isolates
the only exceptional drop of $Q$. At a step where the expected
lower bound is $M$, the ratio can fall from $2M$ to $M/2$.
The proposition then excludes approximation from the current
field and gives enough information to resume the induction.
The need for a simultaneous calculation arises when \emph{both}
lower arrays have four zeros in the relevant disk. Their leading
quartics may agree. In Section~\ref{simul} we retain the terms
of degrees five and six and compare the changes of both arrays
under the same embeddings.

For example, in the small-displacement case of two successive
deficits (Section~\ref{border-prev}) there is a tower $D\subset B\subset E$ with both degrees four.
Write $u=Z(2)/Z(2,1)=\sum_{a=0}^3 U_a$ with
$U_a\in\pi_E^a B$. The comparison at the first quartet forces
$2v(U_2)=3/4-i$, where $i$ is the relative displacement there.
An approximation at the second quartet would give
$2v(U_2)>3/4-i$ by Lemma~\ref{parity}. The obstruction is that
$U_2^2$ has odd valuation in units of the value group of $B$.
Section~\ref{successive} gives the argument for two successive
quartets, treats a low preceding defect and completes the induction.

\subsection{Organization of the paper}

Section~\ref{terminal-section} develops the dyadic reduction and local lifting argument. Section~\ref{ram} introduces the common ramification filtration. Section~\ref{induction} formulates the induction and isolates the exceptional cases. Section~\ref{simul} establishes the simultaneous comparison
of the two quotient components. Finally, Section~\ref{successive} resolves the exceptional cases and completes the proof of Theorem~\ref{main}.

\section{Dyadic reduction and local lifting}\label{terminal-section}
We first count the zeros on disjoint disks. The count is made
with a constant scaling on each disk. To detect a multiple zero
we then normalize all the minors at a single point, where that
constant scaling may cease to be primitive.

\subsection{Reduction at a four-core}
Write $v=v_2$ with $v(2)=1$. Work in an algebraic closure of the
completion $L$ of the maximal unramified extension of $\Q_2$.
Its residue field is $\overline{\F}_2$ and $v(L^\times)=\Z$.
Fix $\iota^2=-1$, $q=1+\iota$ and $\xi=(-1+\iota)/2$.
Congruences modulo $q$ mean differences of valuation at least $1/2$.
A bar denotes reduction modulo the maximal ideal.
We write $O(v\ge a)$ and $O(v>a)$ for errors with the indicated
valuations. For a series on a closed disk, such bounds refer to
the Gauss valuation, the minimum valuation of the coefficients
in a unit-disk coordinate. Equivalently, for the coordinate
$z$ of weight $r$ this minimum is $\min_n(v(c_n)+nr)$ for
$\sum_n c_nz^n$. Initial forms at any fixed rational valuation
are obtained by dividing by a common scalar of that valuation
and reducing. Comparisons up to a fixed nonzero scalar are
independent of the choice of scale. We set $v(0)=+\infty$. An expression
$v(x),v(y)\ge a$ means that both inequalities hold.
For a four-core $\eta$ put $f_\eta(X)=s_\eta[1,1+2X,0,\ldots]$.

\begin{lemma}[Four-core reduction]\label{terminal}
The skew versions of $f_\eta$ belong to $\Z_2[X]$.
The reduction of $f_\eta$ is squarefree of degree
$(|\eta|-|\core_2\eta|)/2$.
\end{lemma}
\begin{proof}
The assertion for $\eta=\varnothing$ is immediate. For any
specialization $p$ the coefficient of $s_\nu$ in
\[
       \exp\Big(\sum_{k\ge1}(p_k/k)D_k\Big)s_\lambda
\]
is $s_{\lambda/\nu}[p]$. This follows by applying
$s_\nu^\perp$ and taking the constant term. Here and below
the exponential acts before evaluation, with the $p_k$ in
its coefficients treated as scalars. To factor this translation
over $\Z_2$, for $j\ge0$ set
\[
 A_j(B)=\exp\Big(\sum_{k\ge0}B^{2^k}D_{2^{j+k}}/2^k\Big).
\]
The coefficients preserve the integral Schur lattice over $\Z_2$.
The adjoint multiplier in symmetric variables $X_l$ is
$\prod_l \mathcal E(BX_l^{2^j})$, where
$\mathcal E(T)=\exp(\sum_{k\ge0}T^{2^k}/2^k)
=\prod_{m\ {\rm odd}}(1-T^m)^{-\mu(m)/m}$ has integral coefficients.
This is the Artin--Hasse exponential \cite[Ch.~VII, \S2]{Robert}.
The product follows by taking logarithms, and its exponents
are $2$-adic integers.
The monomial and Schur bases of the integral symmetric
functions are related by a unimodular matrix, proving the
asserted preservation.
For example $D_j^2\equiv D_{2j}$ modulo two, since
$p_j^2-p_{2j}$ has even monomial coefficients.
Apply $A_0(1)A_1(X)$ to $s_\eta$. Higher power sums of index
divisible by four are immaterial since $D_{4m}$ annihilates $s_\eta$.
This proves integrality. The highest coefficient is a unit by maximal
domino removal, since both quotient components are staircases with
odd hook products. The signs are constant after passing to the quotient.

It remains to exclude simultaneous vanishing of two reduced
minors. Fix an integral lift $X$ of a residue and put $b=1+2X$. On the finite space with
basis $e_j$ for $0\le j\le\max n_i$ let $S e_j=e_{j-1}$ with
$e_{-1}=0$ and $Ne_j=j e_j$. Apply $B=\exp(S+b S^2/2)$ to the span
of the beta-set vectors of $\eta$. The maximal minors of the resulting
column matrix are precisely the
skew specializations by Jacobi--Trudi. They are integral and one is $1$.
Hence the plane has an integral basis with primitive exterior product,
obtained by elimination using that unit minor. Its reduction is invariant
under the reductions of all integral operators preserving the plane.
Two such operators are
\[
 M=BNB^{-1}=N+S+bS^2,\qquad P=(M^2-M-b^2S^4)/2.
\]
Indeed $S^4$ preserves the plane by the four-core property.
In $P e_j$ the coefficient of $e_{j-2}$ is
$(1+(2j-3)b)/2$, the coefficient of $e_{j-3}$ is $b$,
and the remaining coefficients are $\binom j2$ and $j-1$.
Thus in the reduced plane the possible least indices of nonzero
vectors are closed under subtraction of both two and three.
Indeed $M$ lowers a least index by two when it can and
$P$ lowers it by three. If their maximum is $B_0$, every index up to $B_0-2$ occurs.
The pivot set, of size $r$, is either $0,\ldots,r-1$ or $0,\ldots,r-2,r$.
Thus the empty and one-box minors cannot both vanish. These are
$f_\eta$ and $|\eta|f_\eta-(1+2X)f_\eta'$ by Euler's identity.
\end{proof}

\paragraph{Four small quotient shapes.}
Fix a two-core $\delta$ of size $t$. For the four shapes obtained by
taking each quotient component to be empty or one box, the reductions
of $f$ are respectively
\[
 1,\quad X+a_0,\quad X+a_1,\quad X^2+X+1,
 \qquad \{a_0,a_1\}=\{0,1\}.                              \tag{1}\label{eq:1}
\]
To see this, with $r$ beads and runner counts $c_0,c_1$, the target
positions of the two single moves are $n_s=2c_s+s$ (pad if needed).
The added contents sum to $d_s=2(n_s-r)-1$, so $d_0=-d_1$ is odd.
The coefficient of $p_1^{n-2}p_2$ in a Schur function of weight $n$
is the sum of contents divided by the hook product, by the transposition
character formula. The staircase has content sum zero.
For a single move of sign $\epsilon_s$ the same coefficient equals
$\epsilon_s/(2\pp_\delta)$ by domino removal. Thus the reduced constant
of its $f$ is the reduction of $(1+d_s)/2$.
For both moves the coefficient linear in $p_2$ is zero and the
quadratic coefficient is $\epsilon/(4\pp_\delta)$, with $\epsilon$
the total sign. The signed Vandermonde formula for the inverse hook
product, $\prod_{j<k}(n_k-n_j)/\prod_j n_j!$ on increasing beads,
shows that the signed double ratio is the product of the signed single
ratios times $(n_0-n_1)^2/((n_0-n_1)^2-4)$, by cancelling all factors
except the one involving both moving beads. As $n_0-n_1=d_0$, this
gives $4\pp_\delta/\pp_{\rm both}=-\epsilon/(d_0^2-4)$. The constant
of $f_{\rm both}$ is $\epsilon(d_0^2-5)/(4\pp_\delta(d_0^2-4))$, a unit.

\subsection{Two specializations and their disks}
Consider the array
\[
 Z(\nu)=s_{\lambda/\nu}[p],\quad p_1=1,\quad p_2=1+2x,\quad
 p_{2^k}=c_k(-2)^{2^{k-1}-1}p_2^{2^{k-1}}\quad(k\ge2)
\]
and all other power sums zero. The $c_k$ are initially integral
constants. We call the choices $c_k=0$ and $c_k=1$ for all
$k\ge2$ the \emph{original} and \emph{canonical} specializations,
respectively. The point of the second choice will be apparent
from the splitting formula.

Omit parentheses around a partition in an argument.
Divide all entries by one of least valuation, possible over
the field of definition since the unscaled $Z(\lambda)$ is one.
For this normalized array put
\[
 E=Z(\varnothing),\qquad F=Z(1),\qquad d=\min(v(E),v(F)).
\]
The operators act before evaluation and common scaling. Thus
$D_1E=F$, and $D_mZ(\nu)$ is an integral signed sum of entries
obtained by adding a rim hook to $\nu$. In a Taylor expansion
the scaling is held fixed at the center. In a count on a disk
we use one constant scaling for the entire disk, which need not
normalize the array at each point.

\paragraph{The transition.}
Let $g(x)=-1/2-1/(4x^2)$. Set $\mathcal D_0=\OO$, the valuation ring,
and $\mathcal D_h=g^{-1}(\mathcal D_{h-1})$. Each is a single closed
ball of the form $x_0+\OO$, stable under Galois. Indeed the two
preimages of any point of the preceding ball have valuation $-1/2$ and
differ by an element of valuation $1/2$. On points of valuation $-1/2$
one has
\[
 v(g(x')-g(x))=2s\quad\text{if }s=v(x'-x)<1/2,
 \quad v(g(x')-g(x))\ge1\quad\text{if }s\ge1/2.
\]
These statements follow from the factorization of $x'^2-x^2$.
Since $g(\xi)=\xi-\iota$, induction gives, for $x\in\mathcal D_h$,
$h>0$, $e=2^h$,
\[
 v(x-\xi)=-1/(2e),\qquad v(qx-1)=1/2-1/(2e).
\]
Thus the balls are disjoint. At such a point put
\[
 A=1/x,\qquad T=g(x)+p_4/(4x^2)
             =g(x)-c_2(1/x+2)^2/2 .
\]
Then $T\in\mathcal D_{h-1}$. At fixed $c_2$ the extra term changes
by valuation at least $\min(3/2+s,1+2s)$, so the same difference rule
holds for $T$. For a shift $\Delta x$ of valuation $s<1/2$, the
leading increment is a unit times $(\Delta x)^2$ with unit residue one
(the denominator $4x^4$ has residue one). For polynomial increments on a disk the same lower bounds
hold coefficientwise (in the Gauss valuation).

\begin{proposition}[Dyadic bound]\label{dyadic}
For every partition $\lambda$, every $h\ge0$ and every
$x\in\mathcal D_h$, the normalized skew coordinates of
both the original and the canonical specialization satisfy
\[
          d=\min\{v(Z(\varnothing)),v(Z(1))\}<3/4 .
\]
\end{proposition}
We refer to $d$ as the \emph{defect} of the array.
It takes values in $[0,+\infty]$ before the bound is proved.
In the splitting calculation alone the $c_k$ may be arbitrary
integral parameters. We use
$v(q/(2x)-1)\ge1/2-1/(2e)$ at positive level, since
$q^2=2\iota$ and $v(\iota-1)=1/2$.

\subsection{Splitting and the zero count}\label{disks}
\paragraph{Level zero.}
At level zero, after scaling, the array is congruent modulo $4$ to
$s_{\eta/\nu}[1,1+2x,0,\ldots]$ with $\eta=\core_4\lambda$.
Write the translation as $\prod_j A_j(b_j)$ with
$b_0=1,b_1=x$ and $\sum_{l\le j}2^l b_l^{2^{j-l}}=p_{2^j}$.
Then $v(b_2)=-2$ and $v(b_j)=2v(b_{j-1})-1$ for $j\ge3$,
since the preceding term is uniquely dominant. In fact for
$l\ge2$ the excess over $1-3\cdot2^{j-2}$ of the term from $l<j$
is $2^{j-l}-(j-l)-1$, and terms from $0,1$ have valuation at
least $-j$. All leading forms for $j\ge2$ are constant.
For the high operators $j\ge2$ let $m_j$ be the exponents of $b_j$
and $K_j=\sum_{l\ge j}2^{l-j}m_l$. The abacus rule gives
$K_j\le W_j^{(2)}$ and the weight is $-2K_2-\sum_{j\ge3}K_j$.
Simultaneous equality strips successively to the $2^j$-cores.
At each step only powers of $D_{2^j}$ act, since longer hooks
annihilate the current $2^{j+1}$-core. The maximal coefficient is
up to sign the reciprocal of the product of the hook products of
the staircase quotient components, a unit, by the multinomial and
hook formulas. Terms with maximal $K_2$ all reach the same four-core
and combine into one scalar with constant leading form. Any deficit
at $K_2$ costs at least two. The two remaining operators are integral,
giving the assertion. In particular $d=0$ by Lemma~\ref{terminal}.
More precisely, divide by the total coefficient $C$ of the
four-core from the terms with $K_2=W_2^{(2)}$. The quotient of
$C$ by its leading scalar is analytic with constant reduction one.
The congruence modulo $4$ holds coefficientwise after this division,
including after application of a fixed rim-hook operator to the
array, since that operation is an integral linear combination of
coordinates.

\paragraph{The splitting formula.}
At positive level remove $A_0(1)$ from the translation and pass to
the two quotient components. The new power sums are
$p'_k=(p_{2k}-1)/(2x^k)$ for powers of two, all others zero. This
is the preceding family with parameter $T$, and
\[
 c'_k=(1-p_{2^{k+1}})/(1-p_4)^{2^{k-1}}\equiv1\pmod4
 \quad(k\ge2).
\]
Indeed the abacus rule transforms $D_{2k}$ into the sum of the two
$D_k$ up to endpoint signs, and the powers of $x$ rescale the degrees.
Explicitly the parent array, up to a common factor, is
\[
 Z(\nu)=\sum_\gamma\epsilon_\gamma
     s_{\gamma/\nu}[p_{2^j}=1,\ p_{\rm other}=0]\,
     \prod_{l=0,1} A^{|\gamma_l|} Z_l(\gamma_l).               \tag{2}\label{eq:2}
\]
Here $\gamma$ ranges over partitions with the same two-core as
$\lambda$, $\gamma_l$ are its quotient components, and $Z_l$
is the array for component $l$ of $\lambda$ at $p'$.
The sign $\epsilon_\gamma$ is the change of bead-order sign
from $\lambda$ to $\gamma$. With unscaled arrays the omitted
factor is exactly $x^{W_1^{(2)}}$. Rescaling either child
merely changes this common factor.

\paragraph{Counting zeros with multiplicity.}
We start the count with constant $c_k$. After one or more
splittings the resulting parameters can be rational functions
of the original disk coordinate with denominators of constant leading
form. We use the Gauss valuation on that coordinate. The terminal
calculation holds without change when $x$ and the $c_k$ are integral
in this valuation, since the dominant terms in the $b_j$, $j\ge2$,
still have constant leading forms. At each nonterminal splitting,
the new $c'_k$ differ from $1$ by valuation at least two in the
Gauss valuation itself. Thus their variation makes no contribution
to the reduction of the next $T$. Every inversion in these
splittings has denominator with constant leading form, by the disk
description and $v(p_4)\ge1$.
On $\mathcal D_h$, the Gauss reduction of the empty entry after
constant scaling is, up to a unit,
\[
 \prod_\rho \bar f_{\core_4\rho}(\overline V),
 \qquad V=\text{parameter after $h$ successive splittings}.
                                                               \tag{3}\label{eq:3}
\]
Here $\rho$ runs with multiplicity through the $e$ components of the $e$-quotient.
The argument $\bar V$ is a translate of the $e$th power of the
disk coordinate. This follows by induction using the difference
formula and the fact that the variable $c'_2$ differs from $1$
by a multiple of $4$. At each level the two children have nonzero
empty reduction as a polynomial, while all entries are bounded
in the same scaling. Thus only the two empty components contribute
generically in \eqref{eq:2}, with staircase coefficient a unit. This proves
\eqref{eq:3}. All common powers of the nonintegral parameters have constant
leading forms. 

By factorization over the algebraic closure a nonzero polynomial
scaled to Gauss valuation zero has as many zeros in a closed unit
disk as the degree of its reduction. The multiplicity at an individual
residue counts the zeros in that open residue class. The same applies
after clearing denominators of constant leading form.
For each component $\rho$, the degree of $f_{\core_4\rho}$ is
the two-quotient size of $\rho$ minus twice its four-quotient size,
since removing four-hooks preserves the two-core.
The degree in \eqref{eq:3} is $2^h(W_{h+1}^{(2)}-2W_{h+2}^{(2)})$,
by the sizes of the four-cores in the quotient.
Summing over $h$ gives $W_1^{(2)}=\deg R_\lambda$.
The sum is finite, and all counts include multiplicities.

\begin{proof}[Proof of Theorem~\ref{main} assuming Proposition~\ref{dyadic}]
For the original specialization \eqref{herm} and \eqref{rem}
identify the empty entry with a polynomial in $x$ of degree
$W_1^{(2)}$ since $R_\lambda(0)\ne0$. The count just proved
exhausts that degree on the disjoint disks $\mathcal D_h$.
If $a\ne0$ is a multiple root of $W_\lambda$, it is algebraic
over $\Q$. Embed $\Q(a)$ into the chosen dyadic algebraic
closure. Its parameter $x=-(1+a^{-2})/2$ lies on one of these
disks. By \eqref{herm}, both coordinates vanish there, contradicting
Proposition~\ref{dyadic}. The change of normalization from $\He_n$
to $H_n$ preserves all multiplicities.
\end{proof}

\subsection{The first four minors and their variation}\label{collisions}
Hereafter we prove Proposition~\ref{dyadic}. We first determine
which inputs in \eqref{eq:2} can give positive defect. We then
separate $T$ and $A=1/x$ as independent variables. This makes
it possible to lift two equations even at a multiple zero
of the empty entry. Within a single disk the $c_k$ are held
constant unless a change is specified.

We will repeatedly use a Pl\"ucker relation and a rim-hook identity,
\[
 E Z(2,2)=F Z(2,1)-Z(2)Z(1,1),\qquad Z(2)-Z(1,1)=D_2 E .
 \tag{M}\label{minors}
\]
Euler's identity gives $v(D_2E)\ge\min(1,d)$ because $p_2$ is a unit
and all $p_{2^k}$ for $k\ge2$ have valuation at least one. Consequently
\[
 v(Z(2)),v(Z(1,1))\ge \min(1,d)/2.                       \tag{4}\label{eq:4}
\]
Indeed, if one had smaller valuation, both valuations would be equal
and their product would have insufficient valuation.

We call a point with $d>0$ a \emph{collision}. We refer to the two
quotient arrays as the children, and to the array obtained from
them as the parent. In \eqref{eq:2} call a child \emph{active} if $v(E_l)\ge d_l+1/2$.
If both children have $d_l<1$, divide their contributions by
$B_l=AF_l$ for active children and $B_l=E_l$ otherwise.
The contributions are integral. For $|\gamma_l|=2$ use \eqref{eq:4}
to get valuation at least $(1-d_l)/2>0$ and for sizes at least
three the lower bound is $1-d_l>0$. At least one joint coordinate
is a unit before the last operator $A_0(1)$, which is integrally
invertible. This gives a normalized parent. An inactive child
contributes just the empty shape in reduction. An active child
contributes the empty shape and one box with coefficients
$u_l=E_l/(AF_l)$ and $1$.
With $t=|\core_2\lambda|$, $G=F-tE$, formula \eqref{eq:1} therefore gives
the following reductions of $(E,G)$ for zero, one or two active
children, with all quantities taken in the residue field,
\[
 (1,0),\qquad (u_l+a_l,1),\qquad
 ((u_0+a_0)(u_1+a_1)+1,\ u_0+u_1+1).                      \tag{5}\label{eq:5}
\]
In fact on the four small shapes the $G$ coefficient is $f'(0)$
modulo two by Euler. In particular $d>0$ requires both children
active and then $u_l+a_l=1$ in the residue field.

We will use a further minor at these binary values. Increasing
both $u_l$ by $z$ changes the reduction of $Z(2)$ with linear
coefficient one. Indeed on the core the $Z(2)$ coefficient is
$\binom t2$ modulo two. On the two single-move shapes the coefficients
are $\binom{t+2}2 a_l-t$ modulo two. This follows on applying
$(D_1^2+D_2)/2$ to the two-term Schur specialization before putting
$p_1=p_2=1$. The coefficient sought is therefore
$\binom t2+\binom{t+2}2=1$ modulo two.

\paragraph{A stronger derivative estimate.}
Suppose the array defect is $d<1$, and write $P=p_2$.
Euler and $D_1^2\equiv D_2\pmod2$ imply
$v(D_1^l E)\ge d$ for every $l$. For an arbitrary integral array
coordinate $H$ we also have $v(D_1^lH)\ge1/2$ for $l\ge4$, since the Euler recurrence modulo $q$ begins, according to degree parity,
with $a,b,b,0,0,0$ or $a,b,a+b,a+b,0,0$.
We claim the stronger bound
\[
 v(D_1^l E)\ge d+1/2\quad(l=4\text{ or }l\ge8).
\]
Let $B=D_1^k E$ with $k=0$ or $k\ge4$, of remaining degree $n$.
Every product of the $D_{2^j}$ applied to $B$ has valuation at
least $d$, since modulo $2$ it is a power of $D_1$.
Write $R=s_{11}^\perp$. Then $D_1^2=D_2+2R$ and
$D_1^4\equiv D_2^2\pmod4$. Applying Euler first to $D_2 B$
and then to $D_1 B$ gives
\[
 P^2D_2^2 B\equiv ((n-2)P+1)D_2 B-(n-1)D_1 B+2RB
               \pmod{v\ge1+d}.
\]
The last term has valuation at least $d+1/2$ by \eqref{eq:4} for $k=0$
and by the general bound on $D_1^k Z(1,1)$ otherwise.
Modulo valuation $d+1/2$ the other terms reduce to
$(n-1)(nB-2D_1 B)$, using $P\equiv1\pmod q$ and Euler again.
This proves the claim.

\paragraph{Changing the higher power sums.}
When the $c_k$ change by multiples of $4$, every entry changes
by an element of $(2)$ at fixed scaling. Indeed the change acts by
\[
 \prod_{k\ge2}\exp((\Delta p_{2^k}/2^k)D_{2^k}).
\]
Each scalar in the exponent has valuation at least
$2^{k-1}+1-k\ge1$. Thus every nonconstant coefficient has
valuation at least one by $v(l!)=l-s_2(l)$, with $s_2(l)$ the
sum of the binary digits. For $d<1$, every product of these
derivatives on $E,F$ has valuation at least $d$, as above.
Thus the change in $E,F$ has valuation at least $1+d$, which
preserves the defect, activity and reductions in \eqref{eq:5} at a child.
If the $c_k$ change by multiples of eight the bounds improve to
$2$ and $2+d$, respectively.

For the Hermite and canonical parents we have
$c'_k\equiv1\pmod8$ for all $k\ge2$. Indeed $p_2^2\equiv1\pmod2$
so $p_4\equiv-2c_2\pmod4$ and
$(1-p_4)^2\equiv(1+2c_2)^2\equiv1\pmod8$ for $c_2=0,1$.
The numerator is $1$ modulo eight. Thus in \eqref{eq:2}, when $d_i<1$,
replacing both children by the canonical ones changes every
normalized parent coordinate by terms of valuation at least one.
For size zero or one use $2+d_i-v(B_i)\ge3/2$, and for larger
sizes $2+|\tau|/2-v(B_i)>1$.

\paragraph{Translation when both child defects are below one.}
At positive level with $d_i<1$ for both children, on $x+qu$
one has, with $\ell=qA/2$ and common normalization at $x$ held fixed,
\[
 Z_{x+qu}(\nu)\equiv
 Z_x(\nu)+q(u+\ell u^2)D_2 Z_x(\nu)\pmod{q^2}.
 \tag{T}\label{eq:T}
\]
Here $\ell$ is a unit of residue one. This assertion does not
require a bound on the parent defect. All the estimates on
polynomials in $u$ are coefficientwise.
The high power sums change by exponential arguments of valuation
at least $3/2$, by binomial expansion. Their effect is negligible
once translation of $p_2$ alone is known to be bounded. The latter
acts by $\exp(quD_2)$ and pulls back to $\exp(qAuD_1)$ on each
actual child, by the abacus rule for a domino before $A_0(1)$.
The coefficient of $u^l$ has valuation $s_2(l)$ before the
derivative. Compare this exponential on a child with
$1+qA(u+\ell u^2)D_1$, taking account of the factor $A^{|\tau|}/B_i$.
In the empty entry the quadratic term uses
$v(D_1^2 E_i-F_i)\ge\min(v(E_i),d_i+1/2)$ by Euler and \eqref{eq:4}.
The higher powers of two use the stronger derivative estimate.
For a one-box entry every change is in $(2)$ by $v(D_1^l E_i)\ge d_i$.
For a two-box entry $H$, the external scaling
$A^2/B_i$ has valuation at least $1/2-d_i$.
We retain its linear term. Since
$v(D_1^2H-D_1H)\ge\min(d_i/2,1/2)$ by Euler and \eqref{eq:4},
its quadratic term agrees modulo $2$ with the prescribed multiple
of the linear term. Higher powers of two use
$v(D_1^lH)\ge1/2$ for $l\ge4$.
All other powers have coefficient valuation at least two.
For entries of size at least three the external factor has positive
valuation. Thus after normalization each change is congruent to
$qA(u+(qA/2)u^2)D_1$ acting on that entry, modulo $2$.
All changes have valuation at least $1/2$, so cross terms vanish
modulo $2$. This proves \eqref{eq:T} by the exact linear term on the parent.
For the terminal level zero one has instead
$Z_{x+qu}(\nu)\equiv Z_x(\nu)+quD_2Z_x(\nu)\pmod{q^2}$
after removal of the common unit factor from the high operators,
by the four-core formula modulo $q^4$ and ordinary Taylor expansion.
In particular if $v(E)\ge d+1/2$ and $d<1/2$, then
$F$ keeps valuation $d$ throughout the disk and
\[
 \overline{E(x+qu)/(qF(x+qu))}
 =\overline{E(x)/(qF(x))}+
 \begin{cases}u,&h=0,\\u+u^2,&h>0.\end{cases}
 \tag{R}\label{eq:R}
\]
Here $D_2E/F\equiv-1$ in the residue field by Euler. Thus there is
a zero of $E$ at distance valuation at least $1/2$, by Hensel.
In the zero-level formula a four-core ratio is sufficient, and $D_2E$
means the derivative of its Schur specialization in the variable $x$.

\paragraph{Level one.}
At $h=1$, $d=0$. To prove this, if both children are active, their
terminal four-core polynomials vanish at the residue of $T$. Choose
a lift $b\in L$ of that residue. Both $f(b)$ have valuation at least
one because the coefficients and $b$ are unramified. At each child
the terminal formula and simplicity imply $v(T-b)\ge1/2$.
Taylor expansion and the formula for $F$ in Lemma~\ref{terminal}
then show that both $u_l$ have residue $(T-b)/A$ reduced modulo
the maximal ideal. This excludes the last vanishing case of \eqref{eq:5}.

\subsection{An approximation in the field of a child}\label{jacobian}
Fix $x\in\mathcal D_h$ with $h\ge2$ at either specialization.
Assume that both canonical children at $T(x)$ have defect $d_i<3/4$
and satisfy the hypotheses of \eqref{eq:T}.
Write $P_i=1+2T(x)$ and let $N$ denote the size of child $i$.
For any unscaled coordinate $V$ of that child of remaining degree
$m$, write $V'$ for the derivative in the child parameter.
All nonconstant power sums other than $p_1$ have the form
$\text{constant}\cdot P_i^{k/2}$ at index $k$, so homogeneity gives
$P_i V'=(m-D_1)V$. The same identity holds at the parent with
$P=1+2x$ and for any fixed common scaling. Let $Q$ be any scalar of valuation $1/2$ with
$Q/q$ of residue one. For an active child set
\[
  V_i(U)=\frac{E_i(T(x)+QU)}{Q F_i(T(x))}.
\]
Its coefficients through degree three are integral and its linear and
quadratic coefficients have residue one. The coefficients from degree
four on have valuations at least $1/2-d_i$ by \eqref{eq:T}.
Indeed, applying the derivative identity twice gives
\[
 P_i E_i'=N E_i-F_i,\qquad
 P_i^2 E_i''= N(N-2)E_i-(2N-3)F_i+D_1^2 E_i .
\]
Using Euler on $D_2 E_i=D_1^2 E_i-2Z_i(1,1)$ one obtains
\[
 P_i^2 E_i''=(N(N-2)+N/P_i)E_i
 +(3-2N-1/P_i)F_i+2Z_i(1,1)+O(v\ge1+d_i).
\]
The coefficient of $E_i$ has valuation at least $1/2$, and the
coefficient of $F_i$ equals $2T(x)/P_i$ modulo two. By \eqref{eq:4}
and activity, $Q E_i''/(2 F_i)$ has residue one.
The third derivative has valuation at least $d_i$ by repeated
homogeneity and the bounds on $D_1^lE_i$. This proves the estimates.
All the normalized nonempty inputs, with $QF_i$ fixed in the
denominator and $A=QY$, are integral on the unit bidisk in $U,Y$,
and their reductions are independent of $U$. Indeed \eqref{eq:T} shows that
$F_i$ changes by terms of valuation $\ge\min(1,d_i+1/2)>d_i$ by
Euler. For two boxes, use \eqref{eq:4} at the center and \eqref{eq:T} for the
increments, and for larger sizes use the weight. The bounds also show
that the original normalization of the entire child array is valid
throughout the disk, even if $V_i$ takes nonintegral values.

Suppose now $d>0$ at the parent. Both children are active.
Take the two variables $T'=T(x)+QU$, $A'=QY$ in \eqref{eq:2}, with
fixed denominators as above. We write the normalized coordinates
of this construction using the parent notation. At the actual
point $U=0$, $Y=A(x)/Q$, their errors have valuation at least one
by the stability estimate. Retain the terms of total degree at most two in $U,Y-1$
before taking residues. In this truncation the empty inputs
are $z_i=\bar u_i+U+U^2$, the one-box inputs are $Y$, and
the other inputs vanish. Substitution into the bilinear
formula behind \eqref{eq:5} gives, modulo $(U,Y-1)^3$,
\[
 \bar E=(z_0+a_0Y)(z_1+a_1Y)+Y^2,\qquad
 \bar G=Y(z_0+z_1)+Y^2.             \tag{6}\label{eq:6}
\]
In particular the two quadratic increments cancel in $G$.
The equations $G,Z(2)$ have invertible Jacobian at $(0,1)$. Indeed
$G_Y$ and $Z(2)_U$ are units, while $G_U$ vanishes in reduction,
by \eqref{eq:5} and the calculation immediately following it.
At this point we have more precisely
\[
       Y E_U\equiv G,\qquad G_U\equiv 0\pmod q.             \tag{D}\label{eq:D}
\]
For an entry of remaining degree $m$ the derivative with respect to
$U$ is $Q(m-D_1)/P_i$ before inserting the weights. Replacing
$(m-D_1)/P_i$ by $-D_1$ costs at least $d_i+1/2$ at the
empty entry, $d_i$ at one box, $d_i/2$ at two boxes, and zero
otherwise, by activity and \eqref{eq:4}. With the weights and the factor
$Q$ all errors have valuation at least $1/2$. Multiplication
by $Y$ therefore gives the sum of the two $-A D_1$ actions,
which induces $-D_2$ by the abacus rule. Euler applied to the
actual parent gives $D_2E\equiv tE-F$ and
$D_2 F\equiv(t-1)F-D_1^2 E\equiv t(F-E)$ modulo $q$.
This proves \eqref{eq:D}.

For the next estimate choose $Q=A(x)$, so $Y=1$. Put $c=\min(d,1)$. At a collision the two binary values of the
ratios satisfy the more precise estimate
\[
 v(u_i-(1-a_i))\ge
    \min\{c/2,(1-\max d_i)/2\},                            \tag{L}\label{eq:L}
\]
where the $a_i$ in \eqref{eq:1} are lifted to zero and one.
In fact the discarded child entries have valuations at least
$(1-\max d_i)/2$. In the bilinear expression for $G,Z(2)$
the difference matrix in the two empty inputs is invertible in the
common residue class. Its first row reduces to $(1,1)$ and its
second row has sum one. At the binary values the two entries
vanish modulo two, and at the actual point their valuations
are at least $c,c/2$ respectively. This proves \eqref{eq:L}.

\begin{lemma}[Approximation from one quotient component]\label{approx2}
Under the hypotheses of this subsection, put $c=\min(d,1)$.
Assume $d\ge1/2$. Let $s$ be the child whose $u_s$ has residue zero.
It has a canonical zero $\alpha$ with $v(T(x)-\alpha)>5/8$.
There are $T_*,X_*\in L(\alpha)$ solving $G=Z(2)=0$ in the
two independent variables $T_*,1/X_*$ with canonical children,
such that
\[
 v(T_*-T(x))\ge 1/2+c/2,\qquad v(X_*-x)\ge c-1/2.
\]
If both $d_i\le1/2$, we have $v(T(x)-\alpha)\ge3/4$.
\end{lemma}
\begin{proof}
By \eqref{eq:L}, $v(V_s(0))>1/8$. On the disk $v(U)\ge1/8$ the
higher terms in $V_s$ have Lipschitz constant strictly smaller
than one, since $3/8-1/4>0$. The linear term is a unit.
The contraction principle gives a zero $\alpha$ at the stated
distance. When $d_i\le1/2$ we use $v(V_s(0))\ge1/4$ instead.

Take $Q=1/\alpha$ and use coordinates $T'=\alpha+QU$, $A'=QY$.
The actual point has $v(U)>1/8$, $v(Y-1)\ge1/4$. In denominators
we may replace $F_i(T(x))$ by $F_i(\alpha)$, a change by a unit,
since the fixed child normalization cancels in every ratio
with denominator $F_i(\alpha)$. Thus the two equations
have coefficients in $L(\alpha)$. Around the actual point the terms of total degrees two and three
are integral. For a term of degree $k\ge4$ one loses less than
$1/4$ in valuation per factor of degree at least four in the
children, so the loss is less than $k/16$.
On the ball of increments of valuation at least $1/8$ the
nonlinear part therefore contracts strictly. Indeed a difference
of monomials of total degree $k\ge4$ gains at least
$(k-1)/8-k/16=(k-2)/16>0$ over the smaller input precision.
The gain for $k=2,3$ is at least $(k-1)/8$. The Jacobian at $(0,1)$ has the same invertible
reduction, by these bounds. Iterating subtraction of the two equations
multiplied by the inverse of this fixed Jacobian defines a strict
contraction of the ball into itself. This follows by comparing at
the actual point, where the values have valuation at least $c/2$.
Starting at $(0,1)$ gives a solution over $L(\alpha)$, with both
increments from the actual point having valuation at least $c/2$.
At this smaller scale the nonlinear terms cost at least $c$,
since $c/2\ge1/4$. By \eqref{eq:D} the increment in $Y$ costs at least
$c$ as well. This gives the asserted estimates.
We will also use this solution when $x$ is itself a canonical
zero and $d\ge1/2$. The independent equations here are those
formed from \eqref{eq:2} with canonical children and no common power
of $x$. Changing the nonvanishing common denominator does
not change their simultaneous zero. Since $v(X_*-x)\ge0$,
$X_*$ lies on the same level as $x$. At $T_*$ the children
remain active with the same defects and binary residues.
Indeed $v(T_*-T(x))\ge3/4$, so the empty input changes to
positive valuation by the coefficient estimates for $V_i$.
The one-box denominators change by units with residue one.
\end{proof}

\subsection{The unit minor and the two types of disk}\label{unitminor}
At a collision on a positive level suppose the canonical
children have $d_i<3/4$ and satisfy \eqref{eq:T}. We claim that
$Z(2,1)$ is a unit. As in Lemma~\ref{terminal}, the normalized
minors reduce to a nonzero decomposable exterior product.
Indeed using the rows of a unit minor as a basis gives an integral
matrix by Cramer's rule. Row echelon form gives a unique nonzero
term of minimum weight, since the pivot indices are componentwise
no larger than the indices of any nonzero minor.

Let $\mathcal N$ multiply coordinate $\nu$ by $|\lambda|-|\nu|$.
Euler gives $(\mathcal N-D_1-D_2)\bar Z=0$. The lowest
homogeneous component shows that $D_2$ annihilates the term of
minimum weight, so its diagram is a two-core. Its weight is at
least three since $\bar E=\bar F=0$. For the reverse bound,
use \eqref{eq:2} with each input divided by $AF_i$. The operator
$A_1(z)$ commutes with $A_0(1)$ and on the runners replaces
$(u_i,1)$ by $(u_i+z,1)$ in reduction. By \eqref{eq:5} the new
empty entry is $z^2$. Its quadratic coefficient comes from
weight four, so the minimum weight is at most four. The only
two-core in this range is $(2,1)$.

In this scaling $Z(2,1)$ has residue one, since the binary
inputs belong to $\F_2$ after reduction. The common increment
acts to first order as $D_2$, so $D_2Z(2)$ is a unit too.
If in addition $0<d<3/4$ and $v(E)\ge d+1/2$, then
$v(D_2E)=d$ by Euler and \eqref{minors} gives
\[
                  v(Z(2))=v(Z(1,1))=d/2 .
\]

\begin{proposition}[A disk with four zeros]\label{highdisk}
Suppose $b$ is at level $h\ge2$, $E(b)=0$, $d=v(F(b))\ge1/2$ and both canonical
children at $T(b)$ have defect $<3/4$ and satisfy \eqref{eq:T}.
For a canonical or Hermite specialization there is a fixed
unit $c$ such that on the closed disk $b+qz$,
\[
 \overline{E(b+qz)/(c q^2)}=z^4+a(z^2+z),\qquad
 a=\overline{-F(b)/(cqP)},\qquad P=1+2b .
\]
If $d=1/2$ the four zeros in this disk have pairwise
distance valuation $1/2$. For $1/2<d<3/4$ their pairwise
distance valuation is $(1+d)/3$.
\end{proposition}
\begin{proof}
Take $Q=A(b)$, $Y=A(b+qz)/Q$ and
$U=(T(b+qz)-T(b))/Q$.
The increment $Y-1$ has valuation one, with reduction $z$
after division by $q^2$. The variable $U$ has valuation $1/2$,
with reduction $w=z^2+z$ after division by $q$.
For each child take the fixed denominator $QF_i(T(b))$.
Canonical replacement gives errors of valuation strictly
greater than one by the stability estimate modulo eight. With
this scaling the two-child calculation differs from the original
one by a common factor, unit $c$ at the center, of constant
leading form. The common factor is a power of $b+qz$ times a
constant, so its relative change has valuation at least one.
To justify this estimate on the entire disk, the change in each
child argument costs at least one. By \eqref{eq:T} and Euler the changes of
$E_i,F_i$ therefore cost at least $\min(1+d_i,3/2)$.
Thus the fixed denominators have the required valuations
throughout. These estimates hold in the Gauss valuation.

By Section~\ref{jacobian} the two empty ratios have unit
linear and quadratic coefficients of residue one. The cubic
coefficients are integral, and coefficients of higher powers of
$U$ have valuation $\ge1/2-d_i>-1/4$. All nonempty inputs
are integral with reductions independent of $U$.

Consequently in $E/c$ only the $U$, $U^2$ and $Y-1$ terms
can contribute through valuation one. Indeed $v(U)\ge1/2$,
so a term of degree $\ge4$ from one child contributes
with valuation $>3/2$, and two such terms contribute with
valuation $>3$. Formula \eqref{eq:6} gives unit coefficients of residue one
for $U^2$ and $Y-1$ at the collision. In computing $U^2$
one includes the common quadratic increment in the inputs, whose
linear contribution vanishes in \eqref{eq:6}. The coefficient of $U$
has valuation at least $1/2$ by \eqref{eq:D}. Hence after scaling by $q^2$
the reduction is $w^2+z+kw$ for a residue $k$.
Here the fixed factor $c$ is chosen so that the reduced
two-child formula has the normalization in \eqref{eq:6}.
The linear coefficient is $1+k=a$ by the exact derivative
$P E'=nE-F$ at $b$. This proves the formula.

In particular $d=1/2$ gives four roots with mutual gaps of
valuation $1/2$, since $a\ne0$. If $1/2<d<3/4$, the gap valuation
is $(1+d)/3$ for all pairs. Indeed the first three nonconstant
coefficients in the expansion in $z$ before dividing by $q^2$ have valuations
$d+1/2,\ge d+1/2,\ge d+1/2$ by the same homogeneity
bounds used above for the children, and the fourth has valuation
one. Rescaling $z$ by valuation $(d-1/2)/3$ gives a reduction
with just the linear and quartic terms, hence four distinct
residual roots.
\end{proof}

We also need the calculation with $v(E(b))\ge1$ and
$1/2\le d=v(F(b))<3/4$. Exactly the same calculation applies
with the constant $\overline{E(b)/(cq^2)}$ added to the
reduction. In particular there are still four roots.
Throughout this disk $F$ retains its valuation by \eqref{eq:T},
since $v(D_2 F)\ge d$ by Euler. The unit minor is unchanged
in reduction. Centering at any of the four zeros now proves
the asserted pairwise distances also in this case.

\paragraph{The low pair.}
Under the lower-level hypotheses of \eqref{eq:T}, at a zero
$b$ with $d<1/2$ on a positive level there
are two zeros in the closed $q$-disk by \eqref{eq:R}, at separation
of valuation $1/2$. Call the other $b'$. If $0<d<1/2$,
the next calculation gives more precision.

The nearest change of $w=Z(2)/Z(2,1)$ has valuation
\emph{exactly} $1-d$. At $-b$, the
normalized empty entry changes by valuation exactly one.
Indeed the variable $Y$ changes by $-2Y$ and its derivative
in the empty equation is a unit by \eqref{eq:6} at the binary
collision. The normalized $T$-increment has valuation at
least two and the replacement errors have valuation
strictly greater than one. The common scalar has no effect
on this valuation, since the center is a zero. Since $v(-b-b)=1/2$, factoring the two zeros on
the disk of Gauss valuation $1/2+d$ gives $v(b'+b)=1-d$.
The leading expression in \eqref{eq:T} for the change of $w$
has a unit factor times $q(z+\ell z^2)$ with
$z=(b'-b)/q$, $\ell=q/(2b)$. This quadratic vanishes
at $-2b/q$ and has unit derivative there after division by
$q$. Its valuation is $1-d<1$, proving the assertion.

\paragraph{The obstruction from two quartets.}
In the empty ratio $V_i(U)$ the denominator has valuation
$1/2+d_i$. At a child of defect $d_i>1/2$ with $v(E_i)\ge d_i+1/2$,
the quartic coefficient of the numerator has valuation one.
The quotient therefore loses $d_i-1/2$ at degree four.
If both children have four zeros, their initial equations may
coincide. Lifting near the side with zero residue still works
by Lemma~\ref{approx2}. The problem is to exclude the resulting
approximation in the field of that root. We will first count
conjugates and then, in the exceptional case, compare both
children on the very same embeddings.

\section{A common ramification filtration}\label{ram}
The two quotients produce zeros in fields which need not
contain one another. In this section we set up the comparison
we will use for all of them. We work with relative changes of a
uniformizer. For the classical ramification filtration and the
Herbrand function see \cite[Ch.~IV]{Serre}. We prove the formulas
in our normalization, including the comparison for intermediate
fields which are not normal.

\subsection{Relative displacements and the counting function}
Let $K$ be a finite normal extension of the original dyadic base
containing the elements used in the proof. Replace the base by
the fixed field of the wild inertia of $K$, still denoted by $L$.
Its value group is $D^{-1}\Z$ with $D$ odd, and $[K:L]$ is a
power of two. Indeed finite extensions here are totally ramified.
For a uniformizer $\pi$ of $K$ the map
$\sigma\mapsto\overline{\sigma\pi/\pi}$ on the original
Galois group has cyclic image of odd order. Its kernel has a
filtration by the successive orders of $\sigma\pi/\pi-1$,
whose successive quotients embed in the additive group of the
residue field by taking initial coefficients. This proves the
claim. All automorphisms over $L$ preserve all initial forms.
Every intermediate field is generated by a
uniformizer with Eisenstein minimal
polynomial. For $L\subseteq E\subseteq K$
write $\Sigma_E=\operatorname{Gal}(K/E)$. An embedding of $E$
will always mean an $L$-embedding into $K$. Fix a uniformizer $\pi$ of
$K$ and put
\[
 I(\sigma)=v(\sigma\pi/\pi-1),\quad
 I_E(\tau)=v(\tau\pi_E/\pi_E-1)
\]
for an $L$-embedding $\tau$ of $E$ and a uniformizer $\pi_E$.
Expanding $a\in K$ in powers of $\pi$ over $L$ with
distinct term valuations gives $v(\sigma a-a)\ge v(a)+I(\sigma)$.
The analogous estimate holds in $E$ for $\tau$. Applying each
estimate to another uniformizer and interchanging the two
choices proves independence of the uniformizers.
Write $\infty$ for the displacement of the identity.
The relative formula is
\[
 I_E(\tau)=\sum_{\sigma|_E=\tau} I(\sigma).
 \tag{A1}\label{eq:A1}
\]
Indeed let $P=\sum_{j=0}^n b_j X^j$ be the Eisenstein polynomial
of $\pi$ over $E$. For $\tau\ne1$, the term of least valuation in
$\sum_{j<n}(\tau b_j-b_j)\pi^j$ is the constant term, of valuation
$v(b_0)+I_E(\tau)$ since $b_0$ is a uniformizer. Factoring
$\tau P(\pi)$ over all lifts proves \eqref{eq:A1}.
\paragraph{The counting function.}
Suppose $p\in K$ has valuation $1/e>0$ and $[K:L]=me$,
where $e>1$ and both integers $e,m$ are powers of two. Write $p=f(\pi)$ with
$f\in L[X]$ of degree less than $me$. The smallest term valuation
is attained at the index $m_0$ congruent to $Dm$ modulo $me$.
The polynomial
\[
       g(Z)=\frac{f(\pi(1+Z))-p}{p}
\]
is integral and reduces to $(1+Z)^{m_0}-1$, of order $m$ at zero.
Let $\Phi(r)$ be the Gauss valuation of $g$ on $v(Z)\ge r$ for
$r\ge0$. It is continuous, strictly increasing, piecewise linear and
unbounded, starting at zero. Put $\lambda(R)=\Phi^{-1}(R)$.
At all but finitely many $R>0$ the degree $k(R)$ of the normalized
disk reduction at $\lambda(R)$ is the slope of $\Phi$ there.
To see why this is a power of two, consider the coefficient $g_j$ of $Z^j$. The summands from $f_l\pi^l\binom lj/p$ have distinct valuations
modulo $1/D$. If $j$ is not a power of two, take the minimizing $l$.
By the binary expansion of $l$ there is an index $a=2^s\le j$
with $v\binom la\le v\binom lj$. Indeed one may use any bit of $l$
at or below the highest bit of $j$, and if none exists use the
highest power of two below $j$. In that case $\binom{l-1}{j-1}$
is odd and $v\binom lj=v(l)-v(j)$. Thus $g_j Z^j$ is never
minimal at positive $r$. In particular $k$ is nonincreasing.

Put $\mathcal G(R)=\{\sigma:I(\sigma)\ge\lambda(R)\}$,
a decreasing family of normal subgroups. Call its elements
central at $R$ and call $R$ an event if a central element has
$v(\sigma p/p-1)=R$. All central elements satisfy the weak
inequality $\ge R$. With one-sided limits at breaks define
\[
 Q(R)=\frac{|\mathcal G(R)|}{k(R)},\quad
 D_E(R)=[\mathcal G(R):\mathcal G(R)\cap\Sigma_E],\quad
 H_E(R)=\sum_{\sigma\in\Sigma_E}\min(I(\sigma),\lambda(R)).
\]
In particular $Q$ is a power of two, possibly with
negative exponent. It starts at $e$ and ends at one. Indeed the initial slope
of $\Phi$ is $m$ and the final slope is one, since $f'(\pi)\ne0$
by $\deg f'<[K:L]$ and $f$ is nonconstant. Although
both its numerator and denominator are nonincreasing, their
ratio may increase. At a threshold we use the weak inequality
for the group, so $\mathcal G(R)=\mathcal G(R-)$. On the open linear pieces
\[
 H_E'=Q/D_E,\qquad H_L'=Q.                               \tag{A2}\label{eq:A2}
\]
If $p\in E$ then after $D_E$ becomes one there is no further
event.

\subsection{Truncation and the change in the count}
Given an embedding $\tau$ of $E$, choose a lift of maximum
displacement $u$. The other lifts have displacements
$\min(u,I(\sigma))$, for $\sigma\in\Sigma_E$, by the
ultrametric inequality and maximality. Thus $\tau$ has a
central lift exactly when $I_E(\tau)\ge H_E(R)$, with
equality exactly when $u=\lambda(R)$. Partitioning the
sum by restrictions gives, for $P\subset E$,
\[
 H_P(R)=\sum_{\tau:E/P}\min(I_E(\tau),H_E(R)).
                                                               \tag{A3}\label{eq:A3}
\]
In particular $H_E\ge H_P/[E:P]$. The criterion for a
central lift will be used in both directions. For instance,
if the central group fixes $E$ at every threshold strictly
above $R$, then $I_E(\tau)\le H_E(R)$ for every nonidentity
$\tau$. Conversely, the restrictions of central elements
at $R$ have displacements at least $H_E(R)$.

\paragraph{Loss at an event.}
The factor $Q_-/Q_+$ is at most the number of distinct initial
shifts of $p$ under the central group, including zero. Take the
initial polynomial $P_0$ of $g$ at input valuation $r=\lambda(R)$
and output valuation $R$. It is additive of degree $k_-$ with least
exponent $k_+$, so has $k_-/k_+$ distinct roots. The initial
forms of $\sigma\pi/\pi-1$ at $r$ constitute an additive
group $V$ of order $|\mathcal G_-|/|\mathcal G_+|$,
and the initial forms in question are $P_0(V)$. Hence
\[
 \frac{Q_-}{Q_+}=\frac{|V|}{|\ker P_0|}\le |P_0(V)|.       \tag{A4}\label{eq:A4}
\]
In particular a fall requires an event.

Suppose equality holds, and the restrictions of the central
elements to a field $E$ agree exactly when their initial
$p$-shifts agree. For a central element with nonzero
$p$-shift we then have
\[
 I_E(\sigma|_E)=H_E(R),\qquad
 [\sigma\pi_E/\pi_E-1]=C[\sigma p/p-1]^{Q_+}.              \tag{A5}\label{eq:A5}
\]
Here brackets denote initial forms with fixed scales, $C\ne0$
is independent of the element, and dyadic roots in the residue
field are unique. In fact $\mathcal G_+$ fixes $E$,
and the central elements fixing $E$ fill the kernel of
$P_0$ in $V$ since equality holds in \eqref{eq:A4}.
Evaluate the Eisenstein polynomial of $\pi$ over $E$
at $\sigma\pi$. By subtracting its conjugate as in \eqref{eq:A1}
the leading form is proportional to the relative change of
$\pi_E$. Indeed the constant coefficient is a uniformizer
$u\pi_E$. In the expansion of the unit $u$ in powers of
$\pi_E$ all nonconstant terms have positive valuation, so
$v(\tau u-u)>I_E(\tau)$ for $\tau\ne1$. In the product over its roots, factors outside the
central group have initial form independent of $\sigma$, while the others give, with $w=[\sigma\pi/\pi-1]$,
\[
       \prod_{a\in\ker P_0}(w-a)^{|\mathcal G_+|}
                   =C' P_0(w)^{|\mathcal G_+|/k_+}.
\]
This proves \eqref{eq:A5}.

\paragraph{Fields of disks.}
For a disk centered at $b\in K$, its stabilizer is a
subgroup of $\operatorname{Gal}(K/L)$, containing the
subgroup fixing $b$. The fixed field $P$ of this stabilizer
lies in $E=L(b)$. The embeddings of $E$ over $P$ correspond
exactly to the conjugates of $b$ in that disk, since a disk is
unchanged on replacing its center by any of its points.
In particular their number $[E:P]$ is a power of two.
This applies to both open and closed disks.

We also use the ultrametric on embeddings obtained by
measuring the differences of the images of a uniformizer.
In a transitive family of four members there are at most
two distinct finite displacements, since a strict refinement
of the partition by displacement replaces one class size
by a proper divisor. If one member
sees two different displacement valuations, the smaller
one occurs twice. Indeed the equivalence classes for a
strictly larger displacement have equal sizes by transitivity,
so they have size two. If all three displacements from
one member have the same valuation, the three initial
forms are distinct, by transitivity again.
These observations apply also to the metric obtained
from any generator of $E/P$.

\paragraph{Coefficient comparison.}
In computations with $[E:P]=4$, put
$y=Y_0+Y_1+Y_2+Y_3$ with $Y_a\in\pi_E^a P$.
For $\tau:E/P$ and $\chi=\tau\pi_E/\pi_E-1$ we have
\[
 \tau y-y=(Y_1+3Y_3)\chi+Y_2\chi^2
                 +2Y_2\chi+3Y_3\chi^2+Y_3\chi^3 .
\]
The valuations of the nonzero $Y_a$ are distinct modulo
the value group of $P$. For $0<v(\chi)<1$ the last three
terms are strictly higher than the minimum of the first
two, whenever that minimum is finite. At a tie we will
often compare two different leading values of $\chi$.
If $x_1,x_2$ are units with distinct residues, the matrix
with rows $(x_j,x_j^2)$ is invertible over the valuation ring.
It follows that agreement of two expressions linear and
quadratic in $x_j$ on these two arguments, to any prescribed
precision, implies the corresponding agreement of their
coefficients. The same applies after a common Frobenius
power. This is the coefficient comparison used below.

\subsection{The chain of zeros and its thresholds}\label{failure}
Suppose the bound $d<3/4$ fails for the first time at level $h$,
at either a canonical or an original specialization, at some
point $x$ defined over a finite extension of the complete base.
The calculations at levels zero and one give $h\ge2$.
At a canonical or original parent, the child defects below level
$h$ may always be computed with canonical parameters, by stability
under the change modulo eight.
By Lemma~\ref{approx2} we have a zero $b_{h-1}$ of a canonical
child and
\[
  X\in L(b_{h-1}),\qquad v(X-x)\ge1/4,\qquad
              v(T(X)-b_{h-1})\ge1/2.                        \tag{A6}\label{eq:A6}
\]
The last inequality uses the difference formula for $T$.
Define $t_h=X$, $t_{h-1}=T(X)$ and $t_{j-1}=T(t_j)$ for
$j<h$ using the canonical transition at all the lower steps.
All points are in the disks corresponding to their indices.

Choose recursively a zero $b_{j-1}$ of a canonical child of
$b_j$ with
\[
       v(T(b_j)-b_{j-1})\ge1/2,\qquad v(t_j-b_j)\ge1/2 .
                                                               \tag{A7}\label{eq:A7}
\]
The latter is automatic at each stage since
$v(T(t_j)-T(b_j))\ge1$. At least one child is active by \eqref{eq:5}.
For $j>1$ choose one maximizing the excess
\[
 \delta=\max(\delta_0,\delta_1),\qquad
 \delta_i=\max(0,v(B_i)-1),
\]
where $B_i$ is the normalization in \eqref{eq:5}. Prefer an active
child on ties and the zero-residue side when $d_j>0$ and
both excesses agree. Use a closest zero on that side.
Such a zero exists by \eqref{eq:R} or by Proposition~\ref{highdisk} and the paragraph following it,
including the inactive case with $v(E_i)>1$. The same
estimates show that its defect equals the child's defect
at $T(b_j)$. For an active child of defect $<1/2$ this follows from
\eqref{eq:R} and \eqref{eq:T}. For a high one the entry $F_i$ has constant
valuation, and $E_i$ has valuation at least one in the
whole closed disk. We stop at $b_1$.
Use the normal field $K$ and the odd-degree base change above
for this finite list, adjoining other roots on the disks in
question as needed. No nesting of the fields $L(b_j)$ is
assumed.

\paragraph{A common scale.}
Write $e_j=2^j$, $e=e_h$, $M_j=e/e_j$.
For our point $X$ of level $h$ put
\[
 p=\frac{4Y}{1+Y^2},\qquad Y=1+2X .
\]
Both $Y-\iota$ and $Y+\iota$ have valuation $1-1/(2e)$
by the formula for $v(X-\xi)$. Hence $v(1+Y^2)=2-1/e$
and $v(p)=1/e$. In particular $e$ divides the absolute
ramification index of $L(X)$, and also $[K:L]$ since the
absolute ramification index of $L$ is odd. Below $p_b$ will
denote this same function of a point $b$ on its own level.
We use the ramification count for this $p$. For $s\ge0$ let
\[
          R_j(s)=1/e+s/M_j,\qquad
          R_j(1/4)=R_{j-1}(1/2).
\]
For $0<s\le1/2$ and $1\le j<h$, the shifts at $R_j(s)$
are read off exactly from $b_j$. In detail, for any conjugation
$\sigma$ we have
\[
 v(\Delta p/p)=R_j(s)\quad\Longleftrightarrow\quad
 v(\Delta t_j)=s\quad\Longleftrightarrow\quad
 v(\Delta b_j)=s,\qquad
       [\Delta b_j]=C[\Delta p/p]^{M_j}.                   \tag{A8}\label{eq:A8}
\]
The weak inequalities agree as well. In fact
$v(\Delta X)\ge0$ by the level disks, and is strictly
positive because $t_0$ is integral so has strictly positive
displacement, and a valuation zero displacement stays zero
through the transitions. Subtracting the two expressions for
$p$ gives $v(\Delta p/p)=1/e+v(\Delta X)$, with linear
leading term up to a fixed unit at each scale. Here
$v(1-Y\sigma Y)=1$ by the strict positivity just proved.
The rest follows by repeated squaring in the increment
formula and strict preservation of the leading form in \eqref{eq:A7}.
In \eqref{eq:A8} the comparison with $t_j$ holds also for
$1/2<s<1$, but the comparison with $b_j$ then needs the indicated
error in \eqref{eq:A7} to have change of valuation $>s$.
In particular at a central event with $s\le1/2$ all nonzero
initial shifts on $b_j$ have $I_{L(b_j)}=H_{L(b_j)}(R_j(s))$
by \eqref{eq:A3}.

\paragraph{Initialization.}
At a level-one zero there are at most two conjugates over
the original unramified field. In fact their differences have
positive valuation by the transition to level zero. A terminal
active child at $T(b_1)$ has a simple residue root. Its
empty-to-one-box ratio divided by $1/b_1$ is integral with
fixed residue under conjugation. This forces
$v(\Delta T(b_1))>1/2$ for any conjugate, by simple Taylor
expansion in the terminal residue class, using the four-core
approximation. Thus $v(\Delta b_1)>1/4$. In this open cell,
take a change of valuation $s\in(1/4,1/2)$. Each active
terminal empty input changes by the same nonzero initial
form at valuation $2s-1/2$ by \eqref{eq:R}. Inactive inputs have
constant reductions, with nonconstant terms of strictly
higher valuation at this increment. The parent empty equation
has unit linear coefficient in the common increment by \eqref{eq:5}
since $d_1=0$. Thus no such change is possible. On the closed
disk of radius valuation $1/2$ there are exactly two zeros
with distinct scaled residues by \eqref{eq:R}. This proves the assertion.
In particular every level-two point has $d<1/2$, since otherwise
Lemma~\ref{approx2} would give a level-two point in an
extension of degree at most two, contradicting $v(p)=1/4$
for that point. At level one there is no event before
$R_1(1/2)=2/e$ and the possible drop there is at most two.
Consequently $H_L(2/e)\ge2$, $Q((2/e)+)\ge M_1$ and
$H_{L(b_1)}(2/e)\ge1$.

\subsection{Formal displacement}
The actual embeddings control changes in a finite set of
directions. We also need to know how the valuations change
\emph{between} the corresponding radii. We vary the uniformizer
by an indeterminate and bound the error in multiplication.
Let $K/L$ be the finite normal wild extension used in
the global count, of degree $n$. Let $v(L^\times)=\frac1D\mathbb Z$
where $D$ is odd. Fix a uniformizer $\pi$ of $K$.
For $y\in K$ write $Y$ for its unique representative of degree
$<n$ in $\pi$ with coefficients in $L$. Over the Gauss field
with $v(U)=\lambda(R)>0$ define
\[
             y^*=Y(\pi(1+U)),\qquad \Delta^*y=y^*-y .
\]
This assignment is linear, preserves valuations, and satisfies
\[
 v((yz)^*-y^*z^*)\ge v(y)+v(z)+H_L(R).                    \tag{F1}\label{eq:F1}
\]
Indeed the terms of the representative have distinct valuations
under the Gauss norm assigning $v(X)=v(\pi)$, so their minimum
is $v(y)$. Reducing a polynomial of Gauss valuation at least
$c$ modulo the Eisenstein polynomial $M(X)$ of $\pi$ leaves a
remainder of valuation at least $c$ and a quotient of valuation
at least $c-1/D$, by long division. But the factorization gives
$v(M(\pi(1+U)))=1/D+H_L(R)$. This proves \eqref{eq:F1}, and more
generally justifies any polynomial substitution with every term
of valuation at least $c$, up to error of valuation at least
$c+H_L(R)$. It applies to inverses as well by \eqref{eq:F1}.

For a nontrivial intermediate field $B$ and its uniformizer
$\rho$, one has
\[
             v(\rho^*/\rho-1)=H_B(R).                     \tag{F2}\label{eq:F2}
\]
In fact the lowest term of its representative has index
$[K:B]$, so the polynomial $\rho^*/\rho-1$ reduces to
$U^{[K:B]}$. Its $[K:B]$ roots of positive valuation are
exactly $\sigma\pi/\pi-1$ for $\sigma$ fixing $B$, including
zero. This proves \eqref{eq:F2} by factoring in the Gauss norm.
For $y\in B$ let $Y_B$ be its representative in $\rho$, and
let $\Psi_y(r)$ be the valuation of
$Y_B(\rho(1+V))-Y_B(\rho)$ for a Gauss variable $V$
of valuation $r$. Then
\[
 v(\Delta^* y)=\Psi_y(H_B(R))
 \quad\text{whenever } v(\Delta^*y)<v(y)+H_L(R).          \tag{F3}\label{eq:F3}
\]
Indeed the substitution $Y_B(\rho^*)$ is valid by \eqref{eq:F1}, and
the substitution of $\rho^*/\rho-1$ into the Gauss polynomial
is isometric at the indicated scale because the normalized
reduction is nonconstant. The slopes of $\Psi_y$ are
positive integral powers of two, by precisely the binomial
coefficient argument for $\Phi$. In particular they are
nonincreasing. Here $y$ is nonconstant over $L$.

Take a level $2\le l\le h-1$, write $M_l=e/e_l$,
$s=M_l(R-1/e)$, and suppose $1/4\le s<7/12$.
In the area application below $H_L(R)\ge2$. This bound
already follows by integrating $Q\ge e$ on $0<R<2/e$,
since the first-level zero has no conjugate gaps below
valuation $1/2$ and the upper transitions have error at least
$1/2$. The same conclusion needs only $H_L(R)> 1+s$.
For the exact iterates $t_h=X$, $t_m=T(t_{m+1})$ we have
\[
                         v(\Delta^* t_l)=s.                \tag{F4}\label{eq:F4}
\]
To check this at $X$, put $Y=1+2X$, $p=4Y/(1+Y^2)$.
By definition $v(p^*/p-1)=R$. Since
$1+Y^2=2+4X+4X^2$ has terms of valuation at least one,
\eqref{eq:F1} gives
\[
 v\big(p^*(1+(Y^*)^2)-4Y^*\big)\ge1+1/e+H_L(R)>2+R.
\]
Thus $v(1+(Y^*)^2)=2-1/e$. If $w=v(X^*-X)$,
then $v(1-YY^*)=1+\min(0,w)$ since the constant term has
valuation one, and the increment has zero constant term.
Subtracting $p$ from $4Y^*/(1+(Y^*)^2)$ now gives
$R=1/e+w+\min(0,w)$. Therefore $w=R-1/e>0$.
At each following step \eqref{eq:F1} permits substituting $t_m^*$
in $T$ modulo valuation $H_L(R)-1$, since every term of
the reciprocal formula has valuation at least $-1$.
All preceding displacement valuations are $<1/2$, so the
increment formula doubles them, proving \eqref{eq:F4}.

For $2\le l<h$ we thus have the exact identity
\[
                \Psi_{b_l}(H_{L(b_l)}(R_l(s)))=s
              \quad(1/4\le s\le1/2,\ l\ge2).              \tag{F4a}\label{eq:F4a}
\]
Indeed $\Delta^*(t_l-b_l)$ has valuation strictly greater
than $1/2$ by the definition of the formal change. This strict inequality persists in a right neighbourhood of
$s=1/2$ by continuity. More generally the same
identity extends to $0<s<7/12$ provided $R_l(s)\ge2/e$
and $v(t_l-b_l)\ge s$. Indeed the proof of \eqref{eq:F4} uses the
lower bound on $R$ only to guarantee $H_L(R)\ge2$.
It implies in particular that the slope of $H_{L(b_l)}$
as a function of $s$ is at most one. The formal calculation
can always be performed in an intermediate field $E$ at
its own relative radius $H_E(R)$, by \eqref{eq:F3}. The proofs of
\eqref{eq:F1}--\eqref{eq:F3} apply there using the embeddings of $E$ instead of
the automorphisms of $K$. By \eqref{eq:A3} the error bound from the
base is still $H_L(R)$. This observation also applies to
representatives of elements of smaller fields. At such a
relative radius, the initial degree range of the change of
a smaller uniformizer is read off by factoring as in \eqref{eq:F2}.
In particular the lowest degree is the number of relative
embeddings with displacement strictly larger than that radius.

\section{Induction on the level}\label{induction}
For the current level $j$, write
\[
 b=b_j,\quad E=L(b),\quad d=d_j,\quad M=M_j,\qquad
 R_s=R_j(s),\qquad a=2s-1/2.
\]
When referring to an array, $E(x)$ denotes its empty entry
and $F(x)$ its one-box entry. In field expressions such as
$H_E$ or $[E:B]$, $E$ always means $L(b)$.
The term \emph{area} refers to $H_E$, the integral of
$Q/D_E$ from zero to the argument in question. A gap of
valuation $s$ means a difference between the given root and
a distinct conjugate, with $v(b'-b)=s$.
A direction at an event is an initial shift, including zero.
For example, four directions means three nonzero initial
shifts and the unchanged point.
In the strict case below we always use the corresponding
threshold $R_j(1/2+s_0)$ in the same global count, even
though its parameter lies in the next interval.
The interval $1/4<s\le1/2$ will be called the band of level $j$.
A zero with $d<1/2$ will be called low, one with $d\ge1/2$
high. We distinguish the borderline $d=1/2$ from the strict
case $d=1/2+3s_0$ with $0<s_0<1/12$. A high zero has four
roots in its closed $q$-disk, all gaps of valuation $1/2+s_0$
with $s_0=0$ in the borderline case. When $s_0>0$ the event
for this quartet, if needed, is treated in the initial part
of the following band. We give the precise assertions that will be proved
simultaneously. Section~\ref{endproof} gives their joint proof.

\begin{proposition}[Induction assertions]\label{assertions}
For the chosen chain and $1\le j<h$, the following hold.
For a high zero put $t=1/2+s_0$. Assertions at $R_t$
when $s_0>0$ are made under the additional hypothesis
$v(t_j-b)>t$.
\begin{enumerate}
\item At a low step $Q(R_{1/2}+)\ge M$. At a high step
$Q(R_{1/2}-)\ge 2M$. In both cases $H_E(R_{1/2})>1/8$.
In the high case the fixed field $D$ of the stabilizer
of the closed $q$-disk satisfies $H_D(R_{1/2})>1/2$.

\item At a high step $Q(R_t+)\ge M$ with one possible
exception, a fall from $2M$ to $M/2$ at $d=1/2$ with four
central directions. Call such a fall a \emph{deficit}. At
a deficit, putting $i=H_E(R_{1/2})$, we have $1/8<i<1/4$.
For either choice of the transition to this level every
$Y\in E\cap\mathcal D_{j+1}$ satisfies
\[
             v(T(Y)-b)<1/2,\qquad
 v(T(Y)-b)\le 1-3i\quad\text{if }i>1/6 .
\]

\item At a low step with $Q(R_{1/2}+)=M$ and
$H_E(R_{1/2})\le1/6$, there is an event at $R_{1/2}$.
Put $A=\max_i\max(0,v(B_i)-1)/3$, using the two child
normalizations at $b$. There are exactly four conjugates
in $v(b'-b)>1/4+A/2$, including $b$. More precisely,
$d=1/2-\epsilon$ with $0<\epsilon<1/24$. One conjugate
has gap $1/2$ and uniformizer displacement
$i=H_E(R_{1/2})>1/8+\epsilon$. The other two have gap
$1/4+d/2$ and displacement $i-2\epsilon$.
Both children are active with defects at most
$5/8$. At a high step with $Q(R_t+)\le M$ and
$H_E(R_t)\le1/6+s_0$, there are four central directions at
$R_t$, and $s_0<1/24$.

\item If this and the preceding step are both deficits and
$H_E(R_{1/2})\le1/6$, then $B=L(b_{j-1})\subset E$,
$[E:B]=4$, and, for $i=H_B(R_{1/4})$,
\[
  2v(U_2)=3/4-i,\qquad
  \frac{Z(2)}{Z(2,1)}(b)=\sum_{a=0}^3 U_a,\quad
  U_a\in\pi_E^a B .
\]
This assertion is for every uniformizer $\pi_E$.
\end{enumerate}
\end{proposition}

The fourth assertion keeps the one coefficient needed if a low
step follows two deficits. Only the first two assertions are needed
to finish the proof at level $h-1$.

For a strict quartet where the extra hypothesis at $R_t$
is unavailable, we will also use an elementary implication.
If $Q(R_t-)\ge2M$ and the initial shifts of $p$ correspond
to those of $b$ as in \eqref{eq:A8} at that threshold, then
$Q(R_t+)\ge M$. This is the strict case of \eqref{eq:B1}. It will
be important at the very last step.

\begin{proof}[Deduction of Proposition~\ref{dyadic} from Proposition~\ref{assertions}
and the strict case of \eqref{eq:B1}]
At $j=h-1$ we have $M=2$, and $X,p\in E=L(b)$ by \eqref{eq:A6}.
If $b$ is low, the right limit at $R_{1/2}$ is at least
two and the central group fixes $E$ just afterwards,
by \eqref{eq:A8} and the low-pair count. As $p\in E$, there is no further event.
By \eqref{eq:A4}, $Q$ cannot fall to its final value one. For a borderline $b$ the same argument
works, since a deficit is impossible by \eqref{eq:A6} and the
approximation exclusion.

Finally suppose $d=1/2+3s'$ is strict. The error
$T(X)-b$ lies in $E$ and has valuation at least $1/2$.
By truncation, every central shift from $R_{1/2}$ onwards
changes this error to valuation at least
$1/2+H_E(R_{1/2})>5/8>1/2+s'$. Thus \eqref{eq:A8} holds through
$R_{1/2+s'}$ with no intervening event, even at the precision
of \eqref{eq:A6}. By \eqref{eq:B1} the outgoing ratio is at least $M=2$.
The central group then fixes $E$, giving the same contradiction.
This excludes a first failure of the dyadic bound.
\end{proof}

It remains to prove the induction assertions. We give local
bounds for a single interval, first away from its right endpoint.
A previous deficit requires a separate argument, since the initial
bound for $Q$ is then only half as large. We next consider the
four directions at a high endpoint. The estimate \eqref{eq:B4}
will settle the approximation question for displacements greater
than $1/6$. The smaller displacements require
Sections~\ref{simul} and~\ref{successive}.

\subsection{Local counts in a band}

\paragraph{Small gaps above a high child.}
Recall that $R=R_j(s)$, $a=2s-1/2$ and $dR=da/(2M)$.
By \eqref{eq:A7} we have $v(T(b)-T(t_j))\ge1$, and
\eqref{eq:A8} identifies the shifts in this band. All lower
defects are $<3/4$ by minimality of $h$. The denominator
excesses in the choice of the chain are
\[
 \delta_i=
 \begin{cases}
  \max(0,d_i-1/2)&\text{if child $i$ is active},\\
  \max(0,v(E_i)-1)&\text{otherwise},
 \end{cases}
 \qquad \delta=\max_i\delta_i,\qquad A=\delta/3.
\]
In this section we write $1/b$ for the transition parameter
to distinguish it from the real number $A$.
Assume $\delta>0$ and let $\beta$ denote a
high child with that maximal effective parameter. For an inactive
child with $v(E_i)>1$ its actual defect is $d_i=v(F_i)>1/2$,
and its closed $q$-disk still contains the four high zeros. On
that disk its empty entry has valuation at least one, with
quartic leading term. In particular $v(T(b)-\beta)>1/2$.
An inactive child may have defect larger than
$1/2+\delta_i$. Here $\delta_i$ always refers to the excess
of the denominator valuation over one, when this excess is positive.

Let $D$ be the number of conjugates of $b$ in $v(b'-b)>1/4$.
We show that $D\le16$ by counting all zeros in this open disk.
In each child use fixed denominators at the center, as in \eqref{eq:5}, and
put $U=(T'-T)/(1/b)$. For the active child,
the normalized empty entry $V_i(U)$ has integral coefficients
through degree three, with unit linear coefficient and unit
quadratic coefficient (in positive level), and coefficients of
valuation $\ge-\delta_i$ thereafter. When $\delta_i>0$,
its fourth coefficient has valuation exactly $-\delta_i$,
and all subsequent coefficients have strictly larger valuation
by the high-disk reduction. For the inactive child with $v(E_i)>1$
the same assertions about bounded low terms and the fourth term
follow on multiplying the active scaling by $(1/b)F_i/E_i$.
More explicitly, the linear and cubic coefficients before that
multiplication are integral by canonical homogeneity, while the
quadratic estimate uses $v(E_i)>1$ and
$v(D_1^2E_i+F_i)\ge\min(v(E_i),d_i+1/2)$.
In the second derivative identity preceding \eqref{eq:6} the coefficient of
$E_i$ has valuation at least $1/2$ after Euler's substitution,
the coefficient of $F_i$ has valuation $1/2$, and
$2Z_i(1,1)$ has valuation at least $1+d_i/2$.
Consequently $v(E_i'')\ge 1/2+d_i$, which suffices.
For inactive $v(E_i)\le1$ one has ordinary integrality on
the $U$-disk by \eqref{eq:T}. The nonconstant terms before division
have valuation at least $\min(1,d_i+1/2)\ge v(E_i)$.
All nonempty normalized inputs are integral with constant reductions,
by \eqref{eq:T}, \eqref{eq:4} and Euler. In particular their positive-degree coefficients
have strictly positive valuation. These assertions about the high
disk with $v(E_i)>1$ only use the argument at a zero to the extent
of having $v(E_i)>1$ in place of an exact zero. The constant term
disappears after division by $q^2$, both grandchildren are active
since the defect is positive, and the same proof applies.

On $b'=b+\sqrt q z$ the reduction of $U$ is $z^2$
and the relative change of $1/b$ has positive valuation.
In the case of two positive $\delta_i$, multiplication of the
parent expression by a scalar of valuation $\delta_0+\delta_1$
therefore gives reduction a nonzero multiple of $z^{16}$.
For one positive $\delta_i$, the other factor in the corresponding
lowest-valuation term is either a polynomial with nonzero constant
term or an active empty polynomial plus a constant. In the latter
case its linear coefficient in $U$ is a unit, even if the
polynomial is quartic at the borderline. Its order at $z=0$
is therefore at most two, giving open-cell multiplicity at most $10$.
When only one child is high and both active, the other factor
has nonzero constant term since
$(u_0+a_0)(u_1+a_1)=1$ in reduction. These computations also
show that $D=16$ requires two positive $\delta_i$ and that
the full open disk consists of those conjugates, with multiplicity.
Recall that we are working over the enlarged base $L$,
so $D$ is a power of two. In using disk reductions the canonical replacement
error may be estimated separately on each child. Its normalized
valuation is $>1$ in every nonempty coordinate and $\ge3/2$
in the empty coordinate in the active scaling, by the mod-eight
stability estimate. Multiplication by the other input loses
at most $\delta<1/4$ on the full disk, so these errors cannot
affect the reductions above.

For $d>0$ both children are active. Write
$w=Z(2)/Z(2,1)$ at $b$, so $v(w)=d/2$ by Pl\"ucker.
For a conjugate at $A<a<1/2$ each active child empty ratio
changes with valuation $a$ and the same nonzero initial form, since $4a-\delta_i>a$ and the denominator changes only by terms of
strictly higher valuation. Thus
\[
                   v(\Delta w)=a.                         \tag{E1}\label{eq:E1}
\]
Indeed the coefficients of the change in all nonempty inputs
have strictly positive valuation, and the common increment in
the empty ratios acts on $Z(2)$ with a unit coefficient, as
in \eqref{eq:5}. The variation of the denominator of $w$ is harmless.
For $d=0$ the parent linear increment is a unit times $U$
by \eqref{eq:5}, since inactive empty inputs have vanishing linear
coefficient in reduction. Thus no such gap occurs.
For $d>0$, the relevant
Newton terms in the normalized empty coordinate are
\[
       lU,\qquad mU^2,\qquad cU^4,\qquad
       v(l)\ge\min(d,1/2),\quad v(m)=0,\quad v(c)\ge-\delta ,
                                                               \tag{E2}\label{eq:E2}
\]
with $v(l)=d$ for $d<1/2$, by \eqref{eq:D} at the center.
All other changes have valuation strictly greater than
$\min(2a,a+d)$ for $A<a<1/2$, except that when $d\ge1/2$
one uses $2a$ as the bound. Indeed a single exceptional
degree $k\ge5$ costs at least $5a-\delta>2a$ and two
exceptional inputs cost at least $8a-2\delta>2a$.
The variation of $1/b$ as a relative parameter costs
$3/4+a/2>2a$. Terms of degrees two and three in each active
input are integral, and the coefficient of $U^2$ is a unit
by the common-increment calculation. Consequently
\[
       a=d\quad\hbox{or}\quad a\le\delta/2 .              \tag{E3}\label{eq:E3}
\]
For $a\le\delta/2$ a tie requires
\[
    a-d/2\le\delta/3 .
                                                               \tag{E4}\label{eq:E4}
\]
Indeed if $d\ge a$ this follows from $a/2\le\delta/4$. If $d<a$ we have $3a\le d+\delta$.
In particular when $d\ge\delta$, \eqref{eq:E1} excludes all these
small extra gaps, since a conjugate of an element of positive
valuation changes it to strictly higher valuation over a wild
base. If $d\ge1/2$ this leaves no gaps at all for $A<a<1/2$.

For completeness, among conjugates when $d\ge\delta$ and $d>0$,
any gap $0<a\le A$ requires $a=A$, both $\delta_i=\delta$,
and simultaneous cancellation in the two linear-plus-quartic
changes of the active ratios. In fact $a>\delta/4$ follows
from preservation of the residual input values. Otherwise the
largest quartic term has valuation $\le0$ and is the unique
leading change of that input. The one-box denominator keeps its
leading form by \eqref{eq:T}. If $a<A$,
a maximal empty input changes to valuation $\rho=4a-\delta<a$.
Either it is the only input with that order, impossible by
the parent empty equation, or the two initial forms agree,
so $v(\Delta w)=\rho<d/2$, also impossible. At $a=A$ the
same argument forces both initial changes through valuation
$A$ to vanish. This is only possible with both $\delta_i=\delta$.
The child on the zero-residue side then has
\[
 v(u_i)\ge\min(d/2,(1-\max d_i)/2)>A .
\]
This is \eqref{eq:L} with $c=d$. At that child the canonical zero
$\beta$ can be chosen with $v(T(b)-\beta)>1/2+A$ by the
high-disk factorization, or by the linear-dominant expansion
at normalized radius strictly greater than $A$.
Thus when a gap at $A$ occurs we may take that child
and there is exact equality of the stabilizers
\[
   \{\sigma:v(\sigma b-b)>1/4+A/2\}
          =\{\sigma:\sigma\beta=\beta\}.                \tag{E5}\label{eq:E5}
\]
Indeed the conjugate displacement of $T(b)-\beta$ has valuation
$>1/2+A$, all gaps of $\beta$ in that closed $q$-disk have
valuation $1/2+A$, and $v(\Delta T)=2v(\Delta b)$ for
$v(\Delta b)<1/2$.

\paragraph{No positive excess.}
When $\delta=0$, the open cell has at most four roots,
and at most two if $d=0$. In fact all the normalized inputs
are integral in $U$. Inactive empty inputs have zero linear
coefficient in reduction. For $d=0$, \eqref{eq:5} gives a nonzero
linear coefficient for the common increment. For $d>0$,
both active empty inputs have linear and quadratic coefficients
of residue one. Thus the parent empty reduction in $U$ has
order two at zero. This gives the bounds on substituting the
quadratic reduction for $U$. The same calculation proves
\eqref{eq:E1}--\eqref{eq:E3} for $0<a<1/2$ with $A=\delta=0$.

\paragraph{Counting the new central directions.}
Let $P$ be the field of the stabilizer of $v(b'-b)>1/4$.
Thus $[E:P]=D$. For $1/4<s\le1/2$, \eqref{eq:A8} gives
$D_P(R)=1$. At any event in this range each nonzero initial
shift on $b$ has $I_E=H_E(R)$. By \eqref{eq:A3},
\[
 H_P(R)=\sum_{\tau:E/P}\min(I_E(\tau),H_E(R))
                         \le D H_E(R).                     \tag{E6}\label{eq:E6}
\]
Here $\tau:E/P$ ranges over embeddings of $E$ fixing $P$.

\subsection{The initial part of a band above a strict quartet}
Suppose $\delta>0$, $A=\delta/3$ in the notation of \eqref{eq:E1}--\eqref{eq:E5}.
The preceding canonical zero $\beta$ is chosen from the child of
maximal effective parameter, preferring the zero-residue side on a tie
when $d>0$. Put $B=L(\beta)$, $E=L(b)$, $J=EB$, and
$\omega=T(b)-\beta$. Write $R(a)=R_j(1/4+a/2)$ and $M=e/e_j$.
The preceding step gives
\[
 H_B(R(0))>1/8,\qquad H_P(R(0))>1/2,\qquad
 Q(R(0)+)\ge4M,                                               \tag{C1}\label{eq:C1}
\]
where $P$ is the field of the stabilizer of the open $1/4$-cell
of $b$. Indeed this cell has the same stabilizer as
$v(\beta'-\beta)>1/2$ by the transition and
$v(\omega)>1/2$. The open and closed disks at $\beta$ of
distance valuation $1/2$ have the same stabilizer. Indeed all
conjugates in the closed disk belong to the strict quartet,
so all their finite gaps there have valuation $>1/2$.
During the present interval $D_B\le4$.
We prove that there is no event for $0<a<A$. At $A$ any event
has precisely the same initial shifts as the preceding quartet
through the transition, with no additional directions.

For the chosen child write its actual defect as $1/2+3A_0$,
where $A_0\ge A$, with equality for an active child.
The four roots in the closed child disk have separation of
valuation $1/2+A_0$. We can take $\beta$ to be a closest root.
Factoring the empty polynomial on this disk, of Gauss valuation
one, proves
\[
                   v(\omega)\ge1/2+\delta/4 .                 \tag{C2}\label{eq:C2}
\]
In fact the excess over one in the empty value is the sum of
the four excesses over $1/2$ in the distances to these roots.
If $d>0$ and both effective parameters are equal, then
\[
 v(\omega)>1/2+A
 \quad\text{or}\quad
 d<1/2,\quad v(\omega)\ge1/2+\delta/4+d/8.                  \tag{C3}\label{eq:C3}
\]
Indeed on the zero-residue side use \eqref{eq:L}, with
$(1-\max d_i)/2>1/8>A$. If the resulting lower bound on
$v(u_i)$ exceeds $A$, the excess in the empty value exceeds
$4A$, giving the first alternative. Otherwise it is at
least $d/2$ and the same product proves the second.

Every nontrivial conjugate in the open cell has
$a'=2v(b'-b)-1/2>\delta/4$. The maximal normalized empty input
would otherwise change by its quartic term to valuation
$4a'-\delta\le0$, incompatible with preservation of initial
forms. More precisely, use $E_i/F_i$ also in the inactive
case. The denominator keeps its leading form throughout the
child disk by \eqref{eq:T}, whereas the quartic term would change
the numerator at or below its own valuation.
If $d>0$ and $a'\le A$, both effective parameters are equal.
Below $A$ a unique maximal quartic term would be the sole
leading change in the parent empty equation. At $A$ the two
linear changes cancel by the binary values and the same argument
applies. The changes in nonempty inputs, apart from the unit
one-box input held fixed by the moving denominator, have valuation
strictly greater than $a'$ by the preceding Taylor estimates.

Suppose there is a first event at $0<a\le A$. Use the left
bound $Q\ge4M$ up to this event. Then
\[
 H_B(R(a))>1/8+a/2>2a,                                      \tag{C4}\label{eq:C4}
\]
since $H_B'=Q/D_B$, $dR/da=1/(2M)$ and $A<1/12$.
If a central lift changes $\omega$ at valuation $1/2+a$, then
$H_J(R(a))\le a-\delta/4$ by \eqref{eq:C2}. We include here $a=A$
even if there is no event, assuming no earlier event.
Put $n=[J:B]$. The embeddings over $B$ give distinct
conjugates in the open cell since $v(T(b)-\beta)>1/2$,
so $n\le16$. By truncation, for $n\le8$ we have
$H_B(R(a))\le 8(a-\delta/4)\le 2a$, contradicting \eqref{eq:C4}.

Suppose $n=16$. If $d>0$, both effective parameters are equal.
In fact some conjugate necessarily has $a'\le A$.
Otherwise all sixteen would lie in the disk of increments
with $a'>A$, which has at most eight roots by \eqref{eq:E2} evaluated
just above $A$. To see this, the quadratic term is a unit
times $U^2$, while all terms above degree four are strictly
higher there, and $U$ has quadratic initial form.
Thus \eqref{eq:C3} applies if $d>0$. In either case $d<1/2$ and
\[
 b_0=\delta/4+d/8,\qquad
 v(\omega)\ge 1/2+b_0,\qquad H_J(R(a))\le a-b_0.
\]
For a conjugate under $\tau:J/B$ of gap $a_\tau<a$,
the displacement of $\omega$ is $1/2+a_\tau$ and hence
$I_J(\tau)\le a_\tau-b_0$. Count the identity as $a_\tau=\infty$.
Truncation gives
\[
        H_B(R(a))\le\sum_{\tau:J/B}
                             (\min(a,a_\tau)-b_0).           \tag{C5}\label{eq:C5}
\]

Consider the actual parent empty polynomial, with
fixed normalization at $b$, on disks of increments of valuation
$1/4+a'/2$, from $a'=\delta/4$ to $a'=a$.
Its initial Gauss valuation is nonnegative, since all the
inputs are then integral. Its final Gauss valuation is at most
$a+d$. To see this, in the expansion in the independent
$U=(T'-T)/(1/b)$ and $Y=A'/(1/b)$ keep $Y=1$ first. The
linear coefficient of $U$ has valuation $d$ by \eqref{eq:D} when
$d>0$, since $E=0$ and $d<1/2$. It is a unit for $d=0$
by the simple-root calculation in \eqref{eq:5}. The normalized reduction
of $U$ on this disk is a nonzero multiple of a square of the
disk variable, so substitution preserves the Gauss valuation
in that variable. The relative change in $Y$ costs
$3/4+a/2>a+d$, the common factor has constant leading form,
and the replacement errors have higher valuation.
By factoring the polynomial, twice the increase in Gauss valuation
bounds $\sum_\tau(\min(a,a_\tau)-\delta/4)$ from above, since
the sixteen conjugates are among its zeros. Thus \eqref{eq:C5} gives
$H_B(R(a))\le2(a+d)-16d/8=2a$. This again contradicts \eqref{eq:C4}.

Below $A$, the preceding zero cannot move at the required
valuation, so every event there would give the excluded change
of $\omega$. At $A$ all central changes of $\omega$ have
valuation strictly greater than $1/2+A$, since both summands have
change at least that large, and equality has just been excluded.
Thus every direction, including zero, agrees at the initial scale
with that on $\beta$. If there is an event then $A=A_0$.
At this point we use only the comparison of initial forms in
\eqref{eq:B1}. Its displacement bound comes from \eqref{eq:C1}.
Consequently the outgoing ratio is at least $2M$. If $d\ge\delta$ and $d>0$, \eqref{eq:E5} gives
the stronger information that $v(t_{j-1}-\beta)>1/2+A$
whenever such a gap exists, so the full formal comparison \eqref{eq:F5}
is available. If there is no such gap then the field of the
stabilizer after $A$ is still $P$.

\subsection{Bounds after the initial part of a band}
First take $\delta>0$. The preceding argument, using only
the incoming bounds and the comparison \eqref{eq:B1}, gives
$Q\ge4M$ through $a=A$ from the left and $Q\ge2M$
immediately after that event. We show $Q\ge M$ through
$s=1/2$, including the right limit there if $d<1/2$.
For $d\ge1/2$ there are no events at $A<a<1/2$,
as already seen, and the endpoint is treated separately.
Throughout work up to and including
the first putative drop below $M$, using left limits for
the incoming bounds. From \eqref{eq:E6} we have
\[
 H_P(R)>1/2+2A+(a-A)/2,\qquad
 16H_E(R)\ge D H_E(R)\ge H_P(R),\qquad a>A.              \tag{E7}\label{eq:E7}
\]
By \eqref{eq:A4} and \eqref{eq:A8} the drop factor is bounded
by the number of distinct initial shifts of $b$, including zero.
\paragraph{An extra event above the high threshold.}
For an event at $A<a\le\delta/2$, write $i=H_E(R)$.
Then $d>0$ and \eqref{eq:E1}, \eqref{eq:E4} give $i\le a-d/2\le A$.
As $1/2+2A>8A$, \eqref{eq:E7} gives $D=16$ and
$2i>a-d/2$. We claim the drop factor is at most two.
Otherwise the leading polynomial at this gap has at least
four distinct residual roots in $U$ after scaling, since
$U$ is a nonzero constant times a square at the initial scale.
In \eqref{eq:E2} both the linear and quartic terms must then contribute, since the other possibilities give at most two distinct roots in
characteristic two. In particular
\[
     v(c)=-\delta+\epsilon,\quad
     a=(d+\delta-\epsilon)/3,\quad
     d\le a,\quad 0\le\epsilon\le\delta-2a<A .             \tag{E8}\label{eq:E8}
\]
Since $D=16$, both children have positive $\delta_i$.
These are equal. Indeed, otherwise the single largest quartic
term contributes without cancellation at the center since
both derivatives in the empty inputs are units. Thus
$\epsilon=0$. At the disk of valuation $a'=\delta/4$
in $U$, the maximal child contributes a nonzero quartic
increment and the other is unchanged in reduction. The reduction
of the parent there has degree four in the scaled $U$, so
at most eight conjugate roots lie in the corresponding closed
disk in $b$. All conjugates in the original open disk must lie
there, as each high normalized empty input is integral at the
conjugate point and a smaller $a'$ would make its quartic term
strictly dominant and nonintegral. For this last observation
$F_i$ keeps its valuation by \eqref{eq:T} throughout the closed child disk.

Now both $\delta_i=\delta$. The full open disk contains all
sixteen conjugates. At the earlier valuation
$a_o=(\delta+\epsilon)/4<A$ in $U$, the quartic and octic
terms tie at $2\epsilon$. The octic coefficient has valuation
$-2\delta$. The linear term is higher since
$d=3a-\delta+\epsilon>\epsilon$ and $a_o>\epsilon$,
and the quadratic and cubic terms are higher for the same reason.
All other terms are higher by the coefficient bounds above. One exceptional coefficient of degree at least five contributes
at least $5a_o-\delta=\epsilon+a_o$ and a product with
total degree larger than eight contributes more than
$8a_o-2\delta$. Thus exactly eight of the conjugates have
this earlier gap. If $\epsilon=0$, the changes of both child
empty ratios have valuation zero, contradicting preservation
of residue. Otherwise $v(\Delta w)=\epsilon$ there, since the two
empty changes of valuation $\epsilon$ must agree in initial
form by the parent equation, and the nonempty inputs have
higher changes. Consequently their displacements $I_E$ are
at most $\epsilon-d/2$. At the proposed event, \eqref{eq:E6} now gives
\[
 1/2+2A < H_P(R)\le 8(\epsilon-d/2)+8(a-d/2)
                 =8(\delta-2a)<8A ,
\]
a contradiction. This proves the claim.

In the next two paragraphs we also allow $\delta=0$
provided the starting ratio is at least $2M$, omitting
\eqref{eq:E7} and using the open-cell bound four in this case.

\paragraph{A regular cross event.}
At an interior event with $a>\delta/2$ we have
$a=d<1/2$ by \eqref{eq:E3}. Call this a \emph{cross}, and
write $s_c=1/4+d/2$ for its gap valuation. At this scale
\eqref{eq:E2} reduces, in a scaled increment $z$ of $b$, to
$\ell_0 z^2+m_0 z^4$ with both coefficients nonzero, since
$U$ has quadratic initial form. Each of the two distinct
residues has multiplicity two. In particular, when all four
zeros are conjugate there are two crosses from $b$ and one
other root closer to $b$, its \emph{nearest} partner at gap
valuation $1/2$ by \eqref{eq:R}. We need the additional inequality
\[
                         2H_E(R)>d/2 .                    \tag{E9}\label{eq:E9}
\]
For $d\le2A$, this is immediate from \eqref{eq:E7}.
For $2A<d\le\delta$, consider the field $P'$ of the
stabilizer of $v(b'-b)>1/4+A/2$. There are at most eight
conjugates in that disk by \eqref{eq:E2} applied at radius just above $A$,
so $D'=[E:P']\le8$. To see this even when the quartic
coefficient cancels, note that all terms above degree four
are strictly higher than $2a$ there, and the quadratic term
is a unit. Write $R_A=R_j(1/4+A/2)$. Since
$[P':P]=D/D'$, \eqref{eq:E7} and $D_{P'}=1$ after $R_A$ imply
\[
       H_{P'}(R)>D'(1/2+2A)/16+(d-A)/2 .                  \tag{E10}\label{eq:E10}
\]
If $D'\le4$, this gives $H_E(R)>(1/2+2A)/16+
(d-A)/8=1/32+d/8>d/4$.
If $D'=8$, at most four of these conjugates are in the
closed disk of the regular cross gap $a=d$, by \eqref{eq:E2}.
Each of the others has $a'\le\delta/2$ and thus
$I_E\le(\delta-d)/2\le d/4$ by \eqref{eq:E1}.
If $H_E(R)\le d/4$, norm truncation shows
$H_{P'}(R)\le d+2(\delta-d)=2\delta-d$.
This is impossible since $1/4+(A+d)/2>2\delta-d$
when $d>2A$ and $\delta=3A<1/4$.
Finally if $d>\delta$ there are no intervening events,
$D'\le4$ by \eqref{eq:E3} and the disk count at $d$,
and $Q\ge2M$ up to the event, so the last term in \eqref{eq:E10}
can be replaced by $d-A$. This gives
$H_E(R)> (1/2+2A)/16+(d-A)/4>d/4$.
When $\delta=0$, use the ordinary
open-cell bound four and integrate $Q\ge2M$ from $a=0$
to $d$ to obtain the same strict inequality.
\paragraph{One net drop in the interval.}
At every event with $A<a<1/2$
the element $w$ has $v(w)=d/2$, $v(\Delta w)=a$, and
$2H_E(R)>a-d/2$. Thus a unique odd-exponent term in its
uniformizer expansion controls the leading variation.
Indeed at displacement $0<i=H_E(R)<1$ each even exponent
gains at least $\min(1+i,2i)=2i$, whereas each odd exponent
gains exactly $i$. Their term valuations are distinct.
For any larger uniformizer displacement $i'$ the same odd term
continues to dominate and $v(\Delta w)=a+i'-H_E(R)$,
provided $i'<1$. For $d\ge1/2$ there is no such event, and
we leave the endpoint for the quartet argument.
For $d<1/2$ at the endpoint $s=1/2$ there are at most
two roots in the disk and
$v(\Delta w)=1-d$ for the other one when $d>0$,
by the low-pair calculation. Thus the endpoint drop factor
is at most two.

If $Q$ first drops below $M$, there was a last fall from
$2M$ to $M$ at an event $a$ strictly before this drop.
Between those events $Q=M$ since a rise would require
a later fall to $M$. At the second event $a'>a$ the
increase of $H_E$ is at most $(a'-a)/2$ by integration.
The endpoint displacement is less than one since at the
first event $H_E(R)\le a-d/2$ and the increase is at most
$(a'-a)/2$. The odd term therefore forces
$v(\Delta w)\le a+(a'-a)/2<a'$, including at $a'=1/2$,
contrary to the preceding bounds. This proves the assertion.

\paragraph{Area at a low successor.}
When $\delta>0$ and $0\le d\le\delta$, the same estimates give
$H_E(R_j(1/2))>1/6$. Suppose otherwise.
On $a>\max(d,\delta/2)$ the central orbit
has size at most two, as only the nearest partner remains.
If $Q\ge2M$, then $H_E'\ge M$.
Where $Q=M$, there was a preceding fall to $M$
at an event $a_c<1/2$, where the odd-term calculation applied.
In that case the nearest partner cannot still be in the
central orbit. Indeed, if its displacement $i_n$ is at least
$H_E(R_j(1/4+a_c/2))$ then the same odd term applies.
Also $i_n\le H_E(R_j(1/2))$ since at any strictly larger
threshold the central orbit is a singleton. Therefore
$v(\Delta w)\le a_c+1/6<1-d$, impossible. Consequently
$D_E=1$ and $H_E'\ge M$ here also. From \eqref{eq:E7} and this last
slope estimate,
\[
 H_E(R_j(1/2))>
 (1/2+2A)/16+1/4-\delta/2
 =9/32-11\delta/24>1/6.
\]
At $d=0$ the argument is simpler since no event before the
nearest one can occur.

\paragraph{Small area at an ordinary low step.}
We give the corresponding bounds when the present step
is not preceded by a deficit. Suppose $\delta<d<1/2$,
$M=e/e_j$, $A=\delta/3$, $s_A=1/4+A/2$.
Let $D$ be the field of the stabilizer of
$v(b'-b)>s_A$, so $[E:D]\le4$. Assume the entrance
bounds $H_D(R_{s_A})>1/8+A$ and $Q\ge2M$
up to the cross $s_c=1/4+d/2$. We show that
$H_E(R_{1/2})\le1/6$ again implies \eqref{eq:L7}.
We have
\[
    H_D(R_{s_c})>1/8+d,\qquad
    H_E(R_{s_c})>(1/8+d)/4 .
\]
After the cross, $D_E\le2$. We claim that $H_E'\ge M$
until the nearest threshold. It suffices to check the case
$Q=M$, where a central cross has occurred. At its uniformizer
displacement $r=H_E(R_{s_c})>d/4$ the change of $w$
comes from the odd term. A nearest partner still in the central
orbit would have displacement $n\ge r$ with
$n-r\le 1/2-s_c$ by the formal slope bound, since
$n\le H_E(R_{1/2})$. The same odd term would give
$v(\Delta w)=d+n-r<1-d$, impossible. Hence $D_E=1$
in this case and the claim follows. Integration gives
\[
     1/6\ge H_E(R_{1/2})>
         (1/8+d)/4+1/4-d/2 ,
\]
so $d>11/24$.

By truncation $[E:D]=4$, since $H_D(R_{s_c})>7/12$
and $H_E(R_{s_c})\le1/6$. Moreover the smallest uniformizer
displacement $r$ among the three nontrivial embeddings of
$E$ over $D$ occurs at least twice by transitivity.
Truncation at $R_{s_c}$ gives
\[
           7/12 < H_D(R_{s_c})\le 2r+2/6,
\]
hence $r>1/8>d/4$. At least one cross has displacement $r$.
All changes of $w$ therefore come from the same odd term.
The two crosses have equal displacement $r$, and the nearest
partner has displacement $n=r+1-2d$, by the exact nearest
variation proved above. This gives \eqref{eq:L7}. In fact the cross cannot be central. By \eqref{eq:F4a} the increase
of $H_E$ from $s_c$ to $1/2$ is at most $1/2-s_c$, which
is strictly less than $n-r$. Since $H_E(R_{1/2})\ge n$,
we get $H_E(R_{s_c})>r$. Thus $Q\ge2M$ through the nearest
threshold from the left. In particular
$2S=2(r+n)= H_D(R_{1/2})>5/8$ if the nearest partner
is central, since $H_E(R_{1/2})=n$ then.

\subsection{Recovery after a deficit}
Suppose the preceding chosen child $\beta$ has defect
$1/2$ with $B=L(\beta)$, $1/8<i=H_B(R_{1/4})<1/4$
and $Q(R_{1/4}+)=M$. Here $\delta=0$ since we chose
the maximal excess. Suppose further that $B$ contains no
point $Y$ of the next level satisfying $v(T(Y)-\beta)\ge1/2$.
By the increment formula this gives
\[
       h_0:=\max_{y\in B}v(b-y)<1/4.                        \tag{L1}\label{eq:L1}
\]
The field $B$ is closed and the valuations are discrete.
Only in this recovery argument, write $h$ for the
approximation order $h_0$.

Since $\beta$ lies in the closed $q$-disk at $T(b)$
and all four roots there have distinct residues after scaling,
$\beta\in E$ by Hensel with scale $1/b$. The stabilizer of
$v(b'-b)>1/4$ is exactly the stabilizer of $\beta$,
by strict preservation of the residue of $T(b)-\beta$ after
division by a scalar of valuation $1/2$. Thus $n=[E:B]$
is two or four by \eqref{eq:L1}. On $1/4<s\le1/2$ one has
$H_B'=Q$, which continues thereafter since the central group
is decreasing. All central displacements of $b$ for $s\le1/2$
are the displacements read from $p$. In particular
\[
              H_B(R_s)=i+\int_{R_{1/4}}^{R_s} Q(R)\,dR.
                                                               \tag{L2}\label{eq:L2}
\]

For a uniformizer $\rho$ of $E$ and $n=4$, let
$z=z_0+z_1\rho+z_2\rho^2+z_3\rho^3$ with $z_l\in B$.
If $\sigma$ is a nontrivial embedding over $B$ and
$r=I_E(\sigma)<1$, its variation has valuation at least
\[
 \min(h_o(z)+r,h_2(z)+2r),\quad
 h_o(z)=\min(v(z_1\rho),v(z_3\rho^3)),\quad
 h_2(z)=v(z_2\rho^2).                                     \tag{L3}\label{eq:L3}
\]
Equality holds unless the two quantities agree. This follows
by the binomial formula and distinctness of coefficient
valuations. For $n=2$ there is only the odd term and equality
holds for every $r$.
For $d>0$ put $w=Z(2)/Z(2,1)$ as above, $v(w)=d/2$.
At a cross gap $s_c=1/4+d/2<1/2$ one has $v(\Delta w)=d$
by the common-increment calculation, whereas at the nearest
gap $1/2$ for $d<1/2$ one has $v(\Delta w)\ge1-d$.
At $d\ge1/2$ all three gaps have valuation $S=(1+d)/3$
and $v(\Delta w)=S$. At equality $d=1/2$ use the nonzero
values of $z^2+z$ on the three nonzero residual roots.

\paragraph{Two conjugates.}
For $n=2$ the nontrivial displacement $r$ satisfies
$v(\Delta b)=h+r$. A cross is impossible since
$r=s_c-h>d/2$, contrary to $v(\Delta w)=d$.
Similarly $d\ge1/2$ is impossible, as
$r=S-h>S-d/2$. Thus $d<1/2$, the only possible
event is the nearest one, and $r=1/2-h>1/4$.
We have $H_E(R_{1/2})\ge r$ since the central orbit is
trivial beyond this threshold. If this event occurs then
$H_B(R_{1/2})=2r>1/2$, so \eqref{eq:L2} forces $Q>M$ somewhere
strictly before the event. The possible drop is at most
two, proving the claim. If there is no event the inequality
on $Q$ is immediate.

\paragraph{Four conjugates at low defect.}
Here $0<d<1/2$. There are two crosses and one nearest conjugate.
At each cross $r\le d/2<1/4$ by the variation of $w$.
It follows from \eqref{eq:L3} that
$h=h_2(b)<h_o(b)$, since otherwise $s_c=h+r<1/4+d/2$.
Also, whenever $r>d/4$ at a cross, the variation of $w$
comes from its odd term, with $h_o(w)=d-r$.

The two crosses have the same $r$. Otherwise transitivity
on the four conjugates in the uniformizer metric gives
two displacements $r_1<r_2$, the nearest conjugate in
the $b$-metric sharing $r_1$ with one cross. This follows
since the partition by pairwise uniformizer displacement $>r_1$
has equal class sizes. If $r_1>d/4$, the odd term of $w$
at $r_1$ gives the same variation at that nearest conjugate,
impossible. If $r_1\le d/4$, then $h+2r_1<s_c$.
Thus cancellation in \eqref{eq:L3} forces $h_o(b)=h+r_1$,
and that odd term dominates at $r_2$, giving
$s_c=h+r_1+r_2$. In particular $r_1+r_2>d/2$ and $r_2>d/4$.
The odd term of $w$ at $r_2$ now forces cancellation
at $r_1$, requiring $h_2(w)=d-r_1-r_2<d/2$,
also impossible.

Write $i_c$ for the common cross displacement and $i_n$ for
the nearest one. Then $i_n\ge i_c$ by the same transitivity.
The odd term of $w$ rules out equality for $i_c>d/4$. Otherwise cancellation in \eqref{eq:L3} for $b$ would have to occur
at three distinct nonzero initial uniformizer displacements,
where the leading polynomial has degree at most two.
We obtain
\[
             i_c+i_n>1/4,\qquad i_n-i_c>1/2-s_c .        \tag{L4}\label{eq:L4}
\]
Indeed, if $i_c\le d/4$, cancellation at the cross gives
$h_o(b)=h+i_c$, hence $i_n+i_c=1/2-h>1/4$
when $i_n<1$, which also gives the difference bound.
If $i_c>d/4$, the odd term of $w$ gives
$i_n-i_c\ge1-2d$ when $i_n<1$, proving both inequalities
since $2i_c+1-2d>1-3d/2>1/4$.
For $i_n\ge1$ the displayed bounds are automatic.

At $R_{1/2}$ the central orbit has become trivial just to
the right, so $H_E(R_{1/2})\ge i_n>1/8$ and
$H_B(R_{1/2})\ge2(i_n+i_c)>1/2$ by truncation.
Equation \eqref{eq:L2} shows $Q>M$ somewhere before this threshold.
A drop below $M$ at the end would require both events
to decrease $Q$, from $2M$ to $M$ at the cross and from $M$
to $M/2$ at the nearest, with no intervening rise.
Indeed these are the only two possible events and both
drop factors are at most two. Between them the central orbit
on $E$ has size two since the nearest event occurs.
Consequently $i_n-i_c=(1/2-s_c)/2$ by integration of $H_E'$,
contradicting \eqref{eq:L4}. This proves the required final bound.

\paragraph{Four conjugates at high defect.}
Write $S=1/2+A$ with $A=(d-1/2)/3\ge0$.
Here every conjugate has $r\le S-d/2\le1/4$.
Consequently $h=h_2(b)<h_o(b)$ by \eqref{eq:L3}.
By transitivity either the three $r$ are equal to $i'$
or there are two values $r_c<r_n$, the former occurring twice.
In the first case
\[
                   h+2i'\ge S,\qquad i'>1/8+A/2,          \tag{L5}\label{eq:L5}
\]
since a smaller value forces cancellation on three distinct
initial displacements. In the second case cancellation is
necessary at $r_c$, since otherwise \eqref{eq:L3} would give a
strictly larger variation at $r_n$. Hence
\[
         h_o(b)=h+r_c,\qquad r_c+r_n=S-h>1/4+A.           \tag{L6}\label{eq:L6}
\]

We check $H_B(R_{1/2})>1/2$ before using the high-event
comparison. Put $r=H_E(R_{1/2})$ and suppose $H_B(R_{1/2})\le1/2$.
Use $r_c=r_n=i'$ in the equal case. By \eqref{eq:L5}--\eqref{eq:L6}, $r<r_n$,
since otherwise truncation gives $H_B(R_{1/2})\ge
2(r_c+r_n)>1/2$.
The Gauss variation of $b$ in its $E$-uniformizer at
relative valuation $r$ equals $1/2$ by \eqref{eq:F3}--\eqref{eq:F4},
since $v(t_j-b)\ge1/2$ and the formal increment of any
element has strictly higher valuation than that element.
Consider at this scale the expansion of $b$ in the four
powers of $\rho$ over $B$. A coefficient in $B$ has formal
variation of valuation at least its own valuation plus
\[
                    J=\sum_{\tau:E/B}\min(I_E(\tau),r).
\]
This is \eqref{eq:F1}--\eqref{eq:F3} applied in $E$ with its own deformation
variable. Here $J=H_B(R_{1/2})$ by truncation, and the
Gauss product approximation has error of valuation at least
$H_L(R_{1/2})-1/2>1$. The latter follows by the same
truncation formula up to the base field.
If a coefficient has nonzero variation to the relevant
precision, the least degree in its normalized reduction
is at least the number of embeddings with $I_E(\tau)>r$. Indeed the roots of the relative uniformizer displacement
polynomial of $B$ are precisely those in \eqref{eq:F2}, and its
strictly smaller roots in absolute value give that lower
bound on the least degree. Substituting that polynomial
in the expansion of a coefficient cannot decrease this
least degree, since the substituted polynomial has zero constant term.

If $r<r_c$, the nonconstant powers in the relative expansion
of $b$, with fixed coefficients, have Gauss variation of
valuation at most $h+2r=h+J/2<1/2$ and a leading term in degree
one or two. The variations of those coefficients cost at
least $h+4r$, and the constant coefficient can contribute
in lowest degree at least four only. This contradicts
the required Gauss valuation. If $r_c\le r<r_n$, then
\eqref{eq:L6} applies and there is a linear term of valuation
$h+r_c+r=h+J/2<1/2$, tied possibly with the quadratic term.
Here $J=2(r_c+r)$, so coefficient changes on the nonconstant
powers are again negligible, and the constant coefficient
can contribute in lowest degree at least two only. This is
the same contradiction. Therefore $H_B(R_{1/2})>1/2$.

It follows that $H_E(R_{1/2})>1/8$ by truncation.
By \eqref{eq:L2} and $i<1/4$, $Q$ must have risen to at least
$2M$ before the endpoint, and it cannot fall in the open
interval. This establishes the required incoming bounds for
a high step even after a deficit.

\subsection{High steps}

\paragraph{The change of area through a strict quartet.}
Write $\gamma=b_l$, $B=L(\gamma)$, $M_l=e/e_l$ and
$d_\gamma=1/2+3A$, where $0<A<1/12$. Put $t=1/2+A$ and
$R_s=R_l(s)$. Assume
\[
 v(t_l-\gamma)>t,\qquad
 H_B(R_{1/2})>1/8,\qquad Q\ge2M_l
                         \quad(R_{1/2}<R<R_t).
\]
Then
\[
             H_B(R_t)=H_B(R_{1/2})+A.                      \tag{F5}\label{eq:F5}
\]
Moreover the central orbit size $D_B$ is constant on this
open interval, equal to either two or four, and
$Q=M_lD_B$ there.

To see this, \eqref{eq:F3}--\eqref{eq:F4} applied to $t_l-\gamma$ give
\[
             s=\Psi_\gamma(H_B(R_s))
                          \qquad(1/2\le s\le t).             \tag{F6}\label{eq:F6}
\]
Here the formal deformation can equally be computed directly
with a uniformizer $\rho$ of $B$, by the substitution property
and truncation. On the open interval every central conjugate
of $\gamma$ is in its closed $q$-disk. Thus $D_B\le4$ and
$H_B'=Q/D_B\ge M_l/2$. In particular the slopes of
$\Psi_\gamma$ in \eqref{eq:F6} can only be one or two, and
\[
                   i:=H_B(R_t)>1/8+A/2.
\]
By \eqref{eq:F6}, $D_B(R_t-)\ge2$. Immediately after $R_t$ the
central orbit is trivial because all other conjugates in
the closed $q$-disk have gap $t$ and the chosen approximation
has strictly better precision. Hence the nontrivial central
conjugates of $\gamma$ at $R_t$ all have
$I_B=i$ by truncation.

Let $w=Z(2)/Z(2,1)$ at $\gamma$. Then
$v(w)=d_\gamma/2$ and every nontrivial change in this
disk has $v(\Delta w)=t$ by \eqref{eq:T}. Therefore
$i\le t-d_\gamma/2=1/4-A/2$. For a conjugate with
displacement $j>(t-d_\gamma/2)/2$ the change comes
from the unique least odd term in the uniformizer
expansion of $w$, since even terms have change of valuation
at least $d_\gamma/2+2j>t$, and odd term valuations
are distinct. Hence all such displacements must be $i$.
The remaining ones are at most $1/8$ and do not enter
the central orbit anywhere in the indicated interval
by truncation. This proves the constancy of the orbit size.
If it is two, then $H_B'\ge M_l$ and \eqref{eq:F6} gives the opposite
inequality. This proves all assertions in this case.

Suppose the orbit has size four. On the three nontrivial
central displacements put $\chi=\sigma\rho/\rho-1$
and $z=\sigma\gamma-\gamma$. The three $z$ have valuation
$t$ with distinct nonzero initial forms. We have for fixed
nonzero constants $c,c'$ that
\[
       z=c\chi+O(v\ge t+A),\qquad
       \chi^4=c'\chi+O(v\ge4i+A).                           \tag{F7}\label{eq:F7}
\]
Indeed the even terms in the expansion of $w$ change with
valuation at least
\[
 d_\gamma/2+2i>1/2+5A/2>t+A .
\]
Terms of order at least two in the change of the odd part
have valuation at least $t+i>t+A$, since $i>1/8>A$.
By \eqref{eq:T}, $\Delta w=gz+O(v\ge2t-1/2)$ for a unit $g$,
proving the first assertion since $2t-1/2=t+A$.
Thus the three $\chi$ also have distinct initial forms.
In the empty-coordinate polynomial at $\gamma+qZ$ with
zero constant term the quartic coefficient has valuation
one, the linear one has valuation $1+3A$, and the second
and third coefficients have valuation at least $1+3A$.
All higher coefficients have valuation at least one.
Substitution of $Z=z/q$ of valuation $A$ implies
$z^4=c''z+O(v\ge4t+A)$ for a common nonzero $c''$.
This proves the second part of \eqref{eq:F7}.

Let $\sum_k G_k V^k$ be the polynomial for the change of
$\gamma$ in the $\rho$-uniformizer expansion. Its Gauss
valuation at $v(V)=i$ is $t$ by \eqref{eq:F6}. Every exponent $k$
which is not a power of two contributes at valuation at
least $t+i$, since a strictly smaller exponent has
coefficient valuation at most $v(G_k)$ by the binomial
coefficient argument. All degrees at least eight cost
at least $-1/2+8i>1/2+4A>t+A$. Consequently
\[
 z=G_1\chi+G_2\chi^2+G_4\chi^4+O(v\ge t+A).
\]
Using \eqref{eq:F7} and $v(G_4)+4i\ge t$ gives
\[
      (G_1+c'G_4-c)\chi+G_2\chi^2=O(v\ge t+A).
\]
Two distinct nonzero initial forms of $\chi$ give an
invertible evaluation matrix after scaling to units,
so $v(G_2)+2i\ge t+A$.
Finally put $r_0=H_B(R_{1/2})$. Since the slopes of
$\Psi_\gamma$ are at least one, \eqref{eq:F6} gives $i-r_0\le A$.
For $r_0<r<i$ we have
\[
 v(G_2)+2r\ge t+A-2(i-r)>t-(i-r)\ge\Psi_\gamma(r).
\]
This excludes slope two on the whole open interval.
Thus by \eqref{eq:F6} the slope is one throughout, giving \eqref{eq:F5}
and $Q=M_lD_B$.

\paragraph{Excluding a final orbit of size two.}
The following criterion applies also at $A=0$.
Let $D\subset B$ be the field of the preceding open
cell after the possible earlier exceptional gaps, so
$n=[B:D]\le4$ and all its conjugates of $\gamma$ lie
in the closed $q$-disk. Suppose
\[
            H_D(R_t)>1/2+2A,\qquad H_B(R_t)>1/8.
\]
If the central orbit is nontrivial at $R_t$ and trivial
immediately afterwards, then it has size four at $R_t$.
In fact if the size is two, put $i=H_B(R_t)$, so the
unique other central conjugate has displacement $i$.
As above $i\le t-d_\gamma/2$, also at $A=0$ since
$z^2+z$ is nonzero on each nonzero residual root of
the borderline quartic. Thus $n=2$ is excluded by
$H_D(R_t)\le2i$. When $n=4$ the other two conjugates
have a common displacement $j<i$, by transitivity in
the uniformizer metric and truncation. We have
$H_D(R_t)=2(i+j)$, so $i+j>1/4+A$.
In the expansion of $w$ in $1,\rho,\rho^2,\rho^3$ over
$D$ the odd part has valuation $t-i$ by the conjugate
with displacement $i$, since $2i>t-d_\gamma/2$.
At displacement $j$ this would contribute at valuation
$t-i+j<t$. Cancellation to the required valuation $t$
therefore forces the index-two term to have valuation
$t-i-j<1/4$, contradicting $v(w)=d_\gamma/2\ge1/4$.

\paragraph{The left slope before the strict interval.}
In the four-direction case of \eqref{eq:F5} one also has
\[
              v(G_2)+2i=t+A,\qquad
              Q(R_{1/2}-)\le2M_l .                         \tag{F8}\label{eq:F8}
\]
For the first assertion put $Z=z/q$ and $W=Z+Z^2$.
We retain one more initial coefficient in \eqref{eq:F7}.
In the empty polynomial divided by $q^2$, let $c_4$ denote
the quartic coefficient, a unit, and $a$ the negative of
the linear coefficient divided by $c_4$, of valuation $3A$.
The quadratic coefficient coincides with the linear one
modulo valuation $>3A$. Indeed, the linear one is
$-F/(qP)$ and, by the second derivative identity at $\gamma$,
the quadratic one is
\[
 \frac{E''}{2}=
 \frac{\gamma F}{P^3}+\frac{(1-n)F+Z(1,1)}{P^2}
                         +O(v\ge d_\gamma).
\]
Here $F=F(\gamma)$, $P=1+2\gamma$ and $n$ is the size
of the partition. The factor $-q\gamma/P^2$ has residue one and
$d_\gamma/2=1/4+3A/2>3A$.
All coefficients of degree at least five have positive
valuation, and the cubic coefficient has valuation at
least $3A$. It follows that
\[
 Z^4=aW+O(v>5A),\qquad
 W^4=aW+O(v>5A).
\]
By \eqref{eq:T} and the same odd-term estimates as in \eqref{eq:F7},
$W=C\chi+O(v>2A)$ with $v(C)=A-i$. Indeed, with $Z_{21}=Z(2,1)$,
the quotient difference gives
\[
 \Delta w/q =
 \frac{D_2Z(2)-wD_2Z_{21}}{Z_{21}}
 \left(Z+\frac{q}{2\gamma}Z^2\right)+O(v\ge1/2).
\]
The first factor is a unit by the binary calculation,
$q/(2\gamma)$ has residue one, and the change of $Z_{21}$
has valuation at least $1/2$ in the fixed normalization.
Consequently
\[
 \chi^4=(a/C^3)\chi+O(v>4i+A),\qquad
 z=qC\chi+q C^2\chi^2+O(v>t+A).
\]
For the second equation use $Z=W-W^2+Z^4+2Z^3$
and $4A>2A$, with signs immaterial at this precision.
The coefficient comparison of \eqref{eq:F7}, now with errors
strictly higher, gives
$v(G_2-q C^2)+2i>t+A$. This proves the equality in \eqref{eq:F8}.

At $r_0=i-A$ this quadratic term thus has valuation exactly
$1/2$, equal to $\Psi_\gamma(r_0)$. The left slope there
is at least two. On the other hand the central orbit
immediately to the left of $R_{1/2}$ has size four, since there are no conjugate gaps at $1/2$ and the four directions
are already central at $R_t$. The identity \eqref{eq:F6} extends
slightly to the left by the same argument. It gives the
second assertion of \eqref{eq:F8}.

\subsection{When the count falls below the desired bound}
We explain the only possible exceptional outcome of a step.
Write $M=M_j$, $E=L(b)$ and $d=d_b$.
At a low step the estimates give $Q\ge M$ after the nearest
threshold. If $d=1/2$ the incoming $Q$ is at least $2M$,
and \eqref{eq:A4} gives $Q\ge M/2$ after the event. Call a fall to
$M/2$ a \emph{deficit}. It requires four central directions,
$Q_-=2M$, and equality in \eqref{eq:A4}. The corresponding four
conjugates exhaust the closed disk. Let $B$ be the subfield
of $E$ fixed by its disk stabilizer, so $[E:B]=4$.
All three nonidentity embeddings over $B$ have displacement
\[
                  i'=H_E(R_j(1/2))>1/8.
\]
At a strict quartet of gap $t=1/2+A$, $A>0$, the same fall
is impossible even using only \eqref{eq:A5} when the central shifts
agree with those on the actual roots. In fact equality would
give, with $\chi=\sigma\pi_E/\pi_E-1$,
\[
          [\chi]=C[\Delta b]^{1/2}                           \tag{B1}\label{eq:B1}
\]
for three distinct nonzero displacements, by \eqref{eq:A5} and \eqref{eq:A8}.
Here each central conjugation with zero initial shift fixes
$b$, since $t$ is the maximum conjugate gap. On the other
hand $u=Z(2)/Z(2,1)$ at $b$ has valuation $d/2$ and changes
at valuation $t$ with initial form proportional to $[\Delta b]$
by \eqref{eq:T}. The even terms in its expansion in the uniformizer
have changes of valuation at least $d/2+2H_E(R_j(t))>t$
because $H_E(R_j(1/2))>1/8$. One odd term gives the leading
change proportional to $[\chi]$, a contradiction.

\paragraph{The first parity obstruction.}
We first record two congruences valid at any canonical zero
$b$ of defect $1/2$ in this induction, including an ordinary
quartet. Only the subsequent argument uses the extra condition
\eqref{eq:B1} at a deficit. For a conjugate in the closed $q$-disk put
$Z=Z(2,1)$, $P=1+2b$, $a=-F/(qPZ)$ and $z=\Delta b/q$.
We use \eqref{eq:Q1}--\eqref{eq:Q2} from the single-array
calculation of Section~\ref{single}, independent of the
ramification argument. Its level restriction holds because
$j\ge3$ at every high step, by the initialization.
It gives
\[
  z^4\equiv a(z^2+z),\qquad a\equiv u^2/q
                                            \pmod{v\ge1/4}.  \tag{B2}\label{eq:B2}
\]
Indeed the scaled linear coefficient is $a$, and the
quadratic coefficient is $bF/(P^3Z)$ modulo valuation $1/4$
by the second derivative identity. The other contributions
contain $F/Z$ or $Z(1,1)/Z$. The cubic coefficient
$qE'''/(6Z)$ has valuation at least $1/2$. To see the extra
precision, write the differentiated quantity in the form
\[
 P^2 E''=(n(n-2)+n/P)E+(3-2n-1/P)F+
  2Z(1,1)-P^{-1}\sum_{k\ge2}p_{2^k}D_{2^k}E ,
\]
where $n$ is the size of the partition. Differentiate at $b$.
The two coefficients of $E,F$ have valuation at least $1/2$,
their derivatives have valuation at least one, and
$v(E'),v(F')\ge1/2$ by homogeneity and Euler. Every array
entry has integral derivative, and each $p_{2^k}$ in the sum
and its derivative are divisible by two. Hence $v(E''')\ge1$.
Use \eqref{eq:4} and Pl\"ucker for the second congruence.
By \eqref{eq:T} and \eqref{eq:Q1} we also have
\[
           \Delta u/q\equiv z^2+z\pmod{v\ge1/4}.              \tag{B3}\label{eq:B3}
\]
For a full quartet with common displacement $i'>1/8$, let $B$
again denote its disk field. Write $u=\sum_{l=0}^3 U_l$,
$U_l\in\pi_E^l B$, and
$U_o=U_1+3U_3$. Since $v(u)=1/4$, even terms change above
valuation $1/2$, so $v(U_o)=1/2-i'$ and $i'\le1/4$.
In fact $i'<1/4$ and $i'$ has odd numerator in the value
group of $E$. This follows since $U_o$ has odd numerator
and the absolute ramification index of $E$ is divisible by
eight, by $v(p_b)=1/e_j$ with $j\ge3$.
Now specialize to a deficit. Equality in \eqref{eq:A4} gives
\eqref{eq:B1} as above, so the residues of $z^2+z$ are proportional to those
of $\sqrt z$ on the three directions. Squaring and using
\eqref{eq:B2} yields $\bar a=1$.

If $i'>1/6$, we claim that every point $Y$ of the next
level in $E$ satisfies
\[
                        v(T(Y)-b)\le1-3i'.                  \tag{B4}\label{eq:B4}
\]
Indeed suppose the inequality fails. Set $\delta=1/2-2i'$,
so $0<\delta<i'$ and $\delta<1/4$. For the three
conjugations we have
\[
 v(\Delta Y)=1/4,\qquad
         (\Delta Y)^2\equiv q z\pmod{v>1/2+\delta}.
\]
The error $T(Y)-b$ changes to valuation $>1-2i'$ and the
linear correction from $T$ costs $3/4$. The leading coefficient
$1/(4Y^4)$ agrees with one at greater relative precision by
the level formulas. Expand $Y=\sum V_l$ over $B$ as for
$u$, with $V_o=V_1+3V_3$. Now $v(V_o)=1/4-i'$,
$v(V_2)+2i'>1/4$. Indeed the three initial forms of $\chi$
are distinct by \eqref{eq:B1}. No lower terms in the linear and
quadratic changes could cancel on all these forms. At
valuation $1/4$ the change is proportional to $[\chi]$,
excluding a quadratic contribution. The same calculation
will be needed below.

Set $W=z^2+z$. The quadratic term of $\Delta u$ has relative
valuation at least $2i'-1/4>\delta/2$, and higher changes
of odd terms gain at least $i'>\delta/2$. Thus by \eqref{eq:B3}
and the two preceding estimates, on squaring we obtain
\[
        z\equiv C W^2+D W^4\pmod{v>\delta},\qquad
        C=qV_o^2/U_o^2,\quad D=q^3 V_2^2/U_o^4 .
\]
Here $C$ is a unit and $v(D)>0$. By \eqref{eq:B2},
$W^2\equiv az+(1+a)z^2$ and
$W^4\equiv a^2z^2+(1+a)^2a(z+z^2)$. Comparing the
two coefficients using two distinct nonzero residues gives
$1\equiv Ca+D(1+a)^2a$ and
$0\equiv C(1+a)+Da^2+D(1+a)^2a$. Addition gives
$C\equiv1+Da^2$, and substitution yields $1\equiv a(1+D)$. But $D$ agrees to this precision with an
element of $B$. To see this, $\pi_E^4$ agrees with its
norm counterpart $N_{E/B}(\pi_E)$ to relative valuation
at least $i'$, and the powers of $\pi_E$ in the termwise
fourth power of $U_o$ and square of $V_2$ are divisible
by four. Also $q$ agrees with an element of $B$ to the
required relative precision. Indeed the nonconstant terms of $b$
in its expansion over $B$ have valuation at least $1/2-2i'$
by comparing their changes on the three embeddings. Thus
the reciprocal of its constant term suffices by the level
formula. It follows that $u^2$ agrees with an element of $B$
through valuation $1/2+\delta$. Its terms of even index
before squaring do so separately. Yet the square of the
least odd term has exactly valuation $1/2+\delta$ and its
index is two modulo four. This is impossible, proving \eqref{eq:B4}.

\section{Simultaneous comparison of the two components}\label{simul}
This section is independent of the ramification count. We use
$Q$ locally for a scalar of valuation $1/2$, and $b,c$ as
indices for the two children. The goal is a restriction on how
the independent solution of Lemma~\ref{approx2} moves under
two or more embeddings. We give the three ranges separately
because terms of different degrees reach the required precision.

\paragraph{How the three comparisons fit together.}
In the comparisons $T$ and $A$ are independent, and both
children have a common defect $d$. The principal application
is to the independent solution $G=Z(2)=0$ of Lemma~\ref{approx2}.
In Section~\ref{small-low} we will also use the individual
coefficient calculations at lower precision.
For a shift of $T$ put $z=\Delta T/q$ and $W=z+z^2$.
The comparisons give the following restrictions.
\begin{itemize}
\item For $d=1/2$, use at least two distinct nonzero residues
of $z$. If the changes of $A$ have relative valuation $>1/2$,
any leading changes through valuation $3/4$ are proportional
to $\bar W^2$ on these directions.
\item For $d=1/2+3s$, $0<s<1/24$, use at least two distinct
nonzero initial forms at $v(z)=s$. The corresponding leading
changes through valuation $3/4+s$ are proportional to the
squares of the initial forms of $z$.
\item For $d=1/2-\epsilon$, $0<\epsilon<1/24$, the two shifts
used have $v(z)=-\epsilon/2$ and $0$. Under the hypotheses
of \eqref{eq:P11}, the respective relative valuations $3/4-\epsilon$
and $3/4+\epsilon$ for the changes of $A$ are incompatible.
\end{itemize}
In each case the two individual expansions simplify on addition.
Up to the precisions specified below the resulting expression
for a scaled change of $A$ has the form
\[
              J(1+J)W/c+Jz^2 .
\]
The scalar $c$ here is the common comparison coefficient
(chosen from child $c$), and both $J$ and $c$ are independent
of the shift. The same
$J$ must work on two different directions or at two different
valuations. See \eqref{eq:P10}, \eqref{eq:H7} and \eqref{eq:P18}, respectively.
The stability estimates apply with the common scaling held
fixed wherever we vary a raw child entry. For ratios we change
the denominator as well. In particular $q$ is a fixed
scale in a difference of two evaluations, even if the embedding
in question moves $\iota$.

\paragraph{A common cancellation.}
It will help to isolate the algebra before tracking precisions.
For integers $l,N$ and scalars $B,c$ with $c\ne0$, put
$J_0=N+B+c$ and $\mathcal P(J)=J(1+J)W/c+Jz^2$.
The common part of the three sums is
\[
 \mathcal S=lW+(N+B)z^2+(B^2+B+c(1+l))z^4+c(W^2+W)+W.
\]
Substitution of $W=z+z^2$ gives the exact identity
\begin{equation}\label{cancel}
 \mathcal S=\mathcal P(J_0)+(B^2+B+cl)(z^4-W/c)+\mathcal E,
 \tag{C}
\end{equation}
where
\[
 \mathcal E=(2lc-N(N+1)-2NB-2Nc-2Bc)W/c+2c(z^4+z^3).
\]
The error has valuation at least one for integral $B,z$ and
unit $c$. Above the borderline $v(B)\ge-3s$, $v(c)=-3s$,
$v(z)=s$, giving $v(\mathcal E)\ge1-2s$. Below it $B$ is
integral, $v(c)=\epsilon$ and $v(z)\ge-\epsilon/2$, giving
$v(\mathcal E)\ge1-2\epsilon$. We use the appropriate bound
only after verifying these conditions. What remains is to
evaluate the correction $z^4-W/c$ from a single child and
absorb a multiple of $W/c+z^2$ by changing $J_0$. Indeed
\[
 \mathcal P(J_0+u)-\mathcal P(J_0)
 =u(W/c+z^2)+(2J_0u+u^2)W/c .
\]

\subsection{The expansion of a single array}\label{single}

We need the coefficients of degrees four, five and six at three
different scales. We compute them once, keeping a bound on the
entire remainder. This matters in Section~\ref{twolow}, where the
shift divided by $q$ can have negative valuation.

Consider a canonical array at $b$ of level $j\ge3$. Assume
\[
 11/24<d=v(F)\le5/8,\qquad v(E)\ge d+1/2,
 \qquad k=d/2,\qquad \epsilon=\max(0,1/2-d).
\]
Suppose the canonical children satisfy \eqref{eq:T} and have defects
$d_i<3/4$. If $\epsilon>0$ assume $d_i\le5/8$. Both children
are active by \eqref{eq:5}. Set
\[
 Q=1/b,\quad P=1+2b,\quad T=T(b),\quad P_c=1+2T,\quad
 Z=Z(2,1),\quad w=Z(2)/Z,\quad f=F/Z.
\]
Write $n$ for the size of the partition and put
\[
 r_i=QZ_i(1,1)/F_i,\qquad R=r_0+r_1,\qquad
 L=Z(2,2)/Z,\qquad d_*=L-1-n .
\]
Here $Z_i,F_i$ refer to the canonical children at $T$.
Two precision bounds will be useful. Put
\[
 \gamma=\min\{3/16,(1-d_0)/2,(1-d_1)/2\},\qquad
 \mu=\min\{1/2+2\gamma,7/8-\epsilon\}.
\]
Thus $\gamma>1/8$ and $\mu>3/4$. In this subsection
$\equiv$ means agreement modulo valuation $\ge\mu$ and
$\simeq$ agreement modulo valuation $\ge2\gamma$.
We will prove
\[
\begin{aligned}
 v(R),v(d_*)&\ge\gamma,\\
 v(D_2 Z(2)/Z-1),\ v(D_2 Z(1,1)/Z-1),\
 v(D_2 Z(2,1)/Z-d_*)&\ge k+\gamma .
\end{aligned}\tag{Q1}\label{eq:Q1}
\]
Write $v_\omega(\sum a_jz^j)=\min_j(v(a_j)+j\omega)$ and let
$[\,\cdot\,]_{\ge4}$ retain just the terms of degree at least four.
With the normalization fixed at $b$ we have
\[
\begin{aligned}
 \left[\frac{E(b+qz)}{q^2 Z}\right]_{\ge4}
    &=(1+q+f)z^4+qR(z^5+z^6)+\mathcal E(z),\\
 v_\omega(\mathcal E)&\ge
   \min\{\mu+4\omega,\ 1/2+2\gamma+8\omega\}
   \qquad(-\epsilon/2\le\omega\le0).
\end{aligned}\tag{Q2}\label{eq:Q2}
\]
At $\omega=0$ this gives the coefficientwise congruence
through valuation $3/4$. The term $8\omega$ accounts for a
fourth power of the child increment, whose lowest weighted
term can be quadratic in $z$.

\paragraph{Low coordinates.}
Choose the common unit of the array using \eqref{eq:2}, with the
two inputs divided by $QF_i$ and with the leading scalar
omitted. This choice makes its binary evaluation the
evaluation of the two binary inputs themselves. When varying
$b$ we hold this normalization fixed at the center.
The minimum-weight argument of Section~\ref{unitminor} gives a unit $Z$.
By \eqref{minors} and Euler, $v(w)=k$ and $v(f)=d$.
In each child the size-two inputs have valuation at least
$(1-d_i)/2\ge\gamma$, and sizes at least three cost
$1-d_i\ge2\gamma$. Thus $v(R)\ge\gamma$. The two empty
ratios agree with the binary collision values modulo valuation
$\ge\gamma$ by \eqref{eq:L}, since $k\ge\gamma$. Consequently each ratio with denominator $Z$ agrees to that
precision with its value on the two binary inputs. Here one may
replace the children by their canonical specializations by
Section~\ref{terminal-section}. We bound the error uniformly in
the disk below.

The level formulas give $v(Q/q-1)\ge7/16$ and $v(QT-1)\ge3/8$.
Thus $Q\equiv q$, $P^{-1}\equiv1+q$ and $P_c^{-2}\equiv1$.
In the next calculation the errors involving $E$, $qf$ or $qw^2$
have valuation at least $d+1/2\ge1-\epsilon>\mu$.
Write $g_\nu=Z(\nu)/Z$ and use lists of parts for subscripts.
Since $E\equiv0$, the matrix of hook entries has rank at most
one in these congruences. Indeed every two-by-two minor of hook
entries is, up to sign, $E$ times a two-diagonal coordinate
by the Pl\"ucker relations. Put
\[
 A=g_{31},\quad B=g_{41},\quad C=g_{2111},\quad D=g_{211}.
\]
We get
\[
 g_3\equiv w A,\qquad g_4\equiv w B,\qquad
 g_{1111}\equiv (w+f) C,\qquad w^2\equiv f+wf,
\]
using $D_2 E/Z\equiv f$ by Euler. Euler and the rim-hook rule for
$D_2 Z(2)$ and $D_2 Z(2,1)$ give
\[
 D+L+Bw\equiv(1+q)(nw+Aw+1),\qquad
 B+C\equiv(1+q)(n+1+A+D+L).
\]
For $M=n+A+B+C$ these yield
$M\equiv(n+A+B)w+q(n+1+A)+qBw$.
Hence $M f\equiv(n+A+B)wf$. Multiplying the formula for $M$
by $w$ and using $w^2\equiv f+wf$ gives
\[
 \begin{aligned}
 (s_{11}[p_2])^\perp E/Z
 &= L-D+g_{1111}\\
 &\equiv1+q+Mw+q(n+A)w+C f\\
 &\equiv1+q+qw .
 \end{aligned}\tag{Q3}\label{eq:Q3}
\]
Here $s_{11}[p_2]=(p_2^2-p_4)/2$.

We also need $\bar A=\bar n$. The binary inputs contribute
exactly a single-move shape whose $a_l=1$ and the double-move
shape in \eqref{eq:1}. The empty coefficient after application of
$A_1(z)$ to their sum is $z^2$ in reduction. Thus the binary
value of $Z$ is one, by the minimum-weight argument or by
the fact that all binary entries reduce into $\mathbb F_2$.
With $t$ the size of the two-core, write $\kappa$ for the odd
signed content parameter for this single move. Then
$\kappa\equiv1\pmod4$ by \eqref{eq:1}, and $\kappa^2=8t+1$ since the
runner count difference $h=c_0-c_1$ gives
$t=h(h-1)/2$ and $\kappa=\pm(2h-1)$. The corresponding Schur functions at
$p_1=X,p_2=Y$ are, up to odd units, respectively
\[
 \frac{X^{t+2}/\kappa+X^tY}{2},
 \qquad
 \frac{X^tY^2-X^{t+4}/(8t-3)}4
\]
by the four-small-shapes calculation. Power sums of index
divisible by four do not enter since these are four-cores.
Apply $s_{31}^{\perp}=(D_1^4+2D_1^2 D_2-D_2^2-2D_4)/8$
and set $X=Y=1$. Writing $J_k=(t+k)(t+k-1)(t+k-2)(t+k-3)$,
the sum in the residue field is the reduction of
\[
 \frac{J_2+J_0+4t(t-1)}{16}
 +\frac{J_0-5J_4+8t(t-1)-8}{32}
 =-2t^3-4t^2-9t-4.
\]
We used $8\mid J_k$, $\kappa^{-1}\equiv1\pmod4$ and
$(8t-3)^{-1}\equiv5\pmod8$. Hence $\bar A=\bar t=\bar n$,
and $v(A-n)\ge\gamma$ by the binary approximation.
The Euler equation for $Z(2)$ gives $D_2 Z(2)/Z=1$ modulo
valuation $\ge k+\gamma$, since $v((A+n)w)\ge k+\gamma$
and $k+\gamma\le1/2$. The same holds for $Z(1,1)$, since
$D_2^2 E\equiv D_1^4 E\equiv0$ by the stronger derivative bound.
The exact identity
\[
 s_{31}-s_{211}=\frac{p_1^2p_2-p_4}{2}
                 =s_{11}[p_2]+p_2 s_{11}
\]
and \eqref{eq:Q3} therefore give $v(A+D)\ge k+\gamma$.
By the second Euler equation $D_2Z(2,1)/Z$ agrees with
$n+1+L$, hence with $d_*$, to this precision.
Finally $v(B+C)\ge\gamma$ by the expression for $M$,
so $v(d_*)\ge\gamma$. This proves \eqref{eq:Q1}.

\paragraph{The quadratic and cubic coefficients in the child variable.}
Let $U=(T'-T)/Q$ and $Y=A'/Q$ with $A'$ the independent variable
replacing $1/b$. At $Y=1$ let $S_i$ denote the child vectors
with entries $Q^{|\tau|-1}Z_i(\tau;T)/F_i(T)$, and let $S_i(U)$
be the analogous vectors at $T+QU$ with the denominators held fixed.
Let $N_i$ act on coordinate $\tau$ by $n_i-|\tau|$, where $n_i$
is the child size. Homogeneity and Euler give
\[
 \begin{aligned}
 [U]S_i(U)&=P_c^{-1}(QN_i-D_1)S_i,\\
 [U^2]S_i(U)&\equiv
 \big(P_c^{-2}s_{11}^\perp+(QT/P_c^3)D_1+
       Q((1-N_i)D_1+N_i)\big)S_i .
 \end{aligned}                                             \tag{Q4}\label{eq:Q4}
\]
Indeed for the raw coordinate $V=Z_i(\tau;T)$ of remaining
degree $m=n_i-|\tau|$ we have
\[
 P_c^2 V''=m(m-2)V-(2m-3)D_1V+D_1^2 V.
\]
Use $D_1^2 V=D_2 V+2s_{11}^\perp V$ and Euler to write
$D_2 V=(mV-D_1V)/P_c$ up to high terms. The latter terms,
after multiplication by $Q^2/2$ and the external factors, have
valuation at least $1/2+2\gamma$. Indeed at size zero this
bound follows from
\[
 v(D_{2^l}E_i)\ge\min(1,d_i+1/2)\quad(l\ge2),\qquad
 1+\min(1,d_i+1/2)-1/2-d_i\ge1/2+2\gamma .
\]
Here we used the stronger derivative estimate modulo two.
At size one use $v(D_{2^l}F_i)\ge d_i$, and at larger sizes
use $v(Q^{|\tau|-1}/F_i)\ge1/2-d_i$.
Finally
\[
 (Q^2/2)(m(m-2)+m/P_c)\equiv Qm,\qquad
 (Q/2)(3-2m-1/P_c)\equiv QT/P_c+Q(1-m).
\]
For the first identity use $Q^2T\equiv Q$, and for the
second use $1-1/P_c=2T/P_c$. This proves \eqref{eq:Q4}.

Let $B_k$ be the coefficient of $U^k$ in the parent empty
entry at $Y=1$ formed by \eqref{eq:2} from these vectors, with the same
common factor at the center as for $Z$. In \eqref{eq:Q4} the two
$s_{11}^\perp$ terms and the cross term $D_1\otimes D_1$
give the parent $(s_{11}[p_2])^\perp$ by the abacus rule
applied to $(D_2^2-D_4)/2$ before reduction. The two $D_1$
terms give $D_2$ up to the common scalar $QT/P_c^3$,
whose difference from one has valuation at least $3/8$.
Omitting this scalar costs at least $d+3/8\ge\mu$,
since $v(D_2 E)=d$. The remaining correction divided by $Q$
is needed modulo valuation $\ge2\gamma$. It is the action of
\[
 N+(1+N)(D_{1,0}+D_{1,1}),\qquad N=N_0+N_1
\]
on the child tensor, followed by the abacus map and $A_0(1)$.
Here $D_{1,i}$ acts on child $i$.

On every abacus shape $\eta$, $N$ acts by
$(n-|\eta|)/2\equiv\binom n2+\binom{|\eta|}2$
modulo two. To compute the action of the second summand after
passage to the parent, introduce
\[
 \mathcal H=[z^2] A_0(1+z) A_0(1)^{-1}.
\]
Indeed the empty coordinate from $s_\eta$ under $A_0(1+z)$
is its empty coordinate under $A_0(1)$ times $(1+z)^{|\eta|}$.
The contribution of $\binom n2$ is negligible since $E,D_2 E\simeq0$.
The same is true of the constant $1$ in $1+N$.
Thus the correction equals $\mathcal H(E+D_2E)$ in this
precision, with operators understood before evaluation.
Expanding the exponential gives the integral operator identity
\[
 \mathcal H=\sum_{k\ge0}(s_2[p_{2^k}])^\perp
    +\sum_{0\le k<l}D_{2^k}D_{2^l}
    +\sum_{k\ge1}(2^{k-1}-1)D_{2^k}.
\]
The last two sums applied to $E,D_2E$ vanish at this precision
by $D_{2^k}\equiv D_1^{2^k}$ modulo two and Euler.
In the first sum $k\ge2$ gives zero at this precision by
the abacus rule. A child size of at least three costs
$1-d_i\ge2\gamma$ and a pair of size-two inputs costs at
least $2\gamma$, leaving total quotient size at most three. The first-sum operators in question remove
at least four quotient boxes and are integral on the tensor
by the same abacus rule. For $k=0,1$ we obtain
\[
 \begin{aligned}
  \mathcal H E &\simeq Z(2)+Z,\\
  \mathcal H D_2 E &\simeq D_2 Z(2)
                  +(s_2[p_2])^\perp D_2E.
 \end{aligned}
\]
For the first line use \eqref{eq:Q3} and $D_4 E\simeq0$.
Now $D_2 Z(2)\simeq Z$ by \eqref{eq:Q1}. The last three-box
operator has value $R$ after division by $Z$, to this
precision. In fact the child inputs are
$u_i s_\varnothing+s_1+r_i(s_2+s_{11})$ modulo valuation
$\ge2\gamma$, by Euler and \eqref{eq:4}. The first $D_2$ acts on the
tensor as the sum of the child $D_1$, annihilating
$s_2+s_{11}$ in characteristic two. The subsequent
$s_2[p_2]$ adjoint then takes the other two-box vector
to its empty coefficient $r_i$. The core scalar and $Z$
agree modulo valuation $\ge\gamma$ by the binary approximation,
so their difference times $r_i$ costs at least $2\gamma$.
Thus $\mathcal H(E+D_2 E)/Z\simeq w+R$.
The corrections just computed give
\[
 \frac{B_2}{Z}\equiv
 \frac{(s_{11}[p_2])^\perp E}{Z}+\frac{D_2E}{Z}+Q(w+R).
\]
Inserting \eqref{eq:Q3}, the two terms $qw$ and $Qw$ cancel
to the required precision, giving
\[
             B_2/Z\equiv1+q+f+qR.                           \tag{Q5}\label{eq:Q5}
\]

We also have $B_3/Z\simeq R$. Every nonempty input
is constant modulo valuation $\ge2\gamma$ in $U$ by \eqref{eq:T}.
At size one the gain is $\min(1-d_i,1/2)$ after division by
$F_i$, and at size two it is at least $1-d_i$ after weighting.
For the empty input the linear and quadratic coefficients agree
with $1,1+r_i$ respectively to this precision by \eqref{eq:Q4},
since $v(QT/P_c^3-1)\ge3/8\ge 2\gamma$.
Its cubic coefficient vanishes to this precision. To see
this compare coefficients of $U^2$ in the first derivative
identity for $V_i=E_i(T+QU)/(QF_i(T))$, obtaining
\[
 3P_c[U^3]V_i=Q(n_i-4)[U^2]V_i
        -[U^2]\big(F_i(T+QU)/F_i(T)\big).
\]
Only the two products of a linear and a quadratic coefficient
remain. Their sum is $(1+r_0)+(1+r_1)\simeq R$. The same
comparison of the core scalar with $Z$ proves the assertion.

\paragraph{Returning to the disk.}
Put $b'=b+qz$, $h=qQz$, $Y=(1+h)^{-1}$. Since
$T(b)=-5/2-2Q-3Q^2/4$, the increment $U=(T(b')-T)/Q$
is given by
\[
 U=-2(Y-1)-\frac{3Q}{4}(Y^2-1),\qquad
 [z^m]U=(-1)^{m+1}(qQ)^m\left(2+\frac{3(m+1)Q}{4}\right)
 \quad(m\ge1).
\]
In particular, writing $U=q(\alpha z+\beta z^2)+U_{\ge3}$, we have
\[
 \alpha=2Q+3Q^2/2,\qquad \beta=-2qQ^2-9qQ^3/4 .
\]
Now $v(\alpha-1)\ge1/2$, and $-9qQ^3/4=9(Q/q)^3$ gives
$v(\beta-1)\ge7/16$ and $v(\beta^2-1)\ge7/8$.
For $-\epsilon/2\le\omega\le0$ it follows that
\[
 v_\omega(U)=1/2+2\omega,\qquad v_\omega(Y-1)=1+\omega,\qquad
 v_\omega(U_{\ge3})\ge5/2+4\omega .
\]
For the last inequality use $v([z^3]U)\ge7/2$ and the
bound $m-3/2$ for $m\ge4$.

Write $\mathcal B(U,Y)=\sum B_{mn}U^m(Y-1)^n$ for the independent
empty entry formed from $Y^{|\tau|}S_i(U)_\tau$. Thus $B_{m0}=B_m$.
We first justify the replacement of the actual children at $b'$
by these canonical inputs. In the Gauss valuation the child shift
$QU$ costs at least $1-\epsilon$. By \eqref{eq:T} and Euler the
changes in $E_i,F_i$ cost at least
\[
 \min(1-\epsilon+d_i,3/2-\epsilon)>d_i+1/2 .
\]
Hence the child arrays remain integral, the active bounds persist
and $F_i$ keeps valuation $d_i$. The derivative bounds apply
over the whole disk. Also $p_2(b')^2\equiv1\pmod2$, so the
calculation modulo eight in Section~\ref{terminal-section} holds
in the same Gauss valuation. In a normalized empty input the
linear $D_4$ term in the replacement costs at least
\[
 2+\min(1,d_i+1/2)-1/2-d_i\ge3/2+2\gamma .
\]
All remaining exponential arguments and all products of order
at least two have scalar valuation at least three, including
the factorials. At size one use $v(D_{2^l}F_i)\ge d_i$, and at
larger sizes use $2+1/2-d_i\ge3/2+2\gamma$. Thus by bilinearity
and the common factor in \eqref{eq:2},
\[
 E(b')=(1+h)^{W_1^{(2)}}\big(\mathcal B(U,Y)+e(z)\big),
 \qquad v_\omega(e)\ge3/2+2\gamma .
\]

We next bound the omitted monomials before dividing by $q^2Z$.
By Section~\ref{jacobian}, only the empty inputs in $U$-degrees
at least four can have nonintegral coefficients. These have
valuation at least $1/2-d_i\ge-(1/2-2\gamma)$. It follows that
\[
 v(B_{mn})\ge-(1/2-2\gamma)\lfloor m/4\rfloor .
\]
For $m\ge4$ each monomial therefore costs at least
$3/2+2\gamma+8\omega$, since each additional block of four
powers has positive cost. Among the terms with $m\le3$ and
$n\ge1$ the part of $z$-degree at least four costs at least
$2+5\omega$. This follows at once for $n\ge2$ or $m\ge2$.
When $n=1$, use $v([z^l](Y-1))=l$ for $l\ge1$. In particular
$[U(Y-1)]_{\ge4}$ has valuation at least $5/2+4\omega$,
by treating the two leading terms of $U$ separately from
$U_{\ge3}$.

At the center $v(B_{00})\ge1-\epsilon$ by the replacement
estimate. Also $v(B_{10})\ge1/2-\epsilon$, since the first
line of \eqref{eq:Q4} gives $-D_2 E/P_c$ up to terms of valuation
at least $1/2$. Hence $v_\omega(\mathcal B)\ge1-\epsilon+2\omega$,
using $1+4\omega\ge1-\epsilon+2\omega$ for the quadratic term.
The change of the common power therefore costs at least
$2-\epsilon+3\omega$. Both this bound and $2+5\omega$ are
at least $1+\mu+4\omega$. Thus all these errors, including
the terms involving $U_{\ge3}$, meet \eqref{eq:Q2} after
division by $q^2Z$.

It remains to substitute in $B_2 U^2+B_3 U^3$. In degrees at
least four the quadratic term after division gives
$(1+q+f+qR)z^4$ up to valuation $\mu+4\omega$ by \eqref{eq:Q5}
and the estimate for $\beta^2$. The cubic gives
\[
 qR(3\alpha^2\beta z^4+3\alpha\beta^2z^5+\beta^3z^6)
\]
up to valuation $1/2+2\gamma+6\omega$. Each multiplier of
$qR$ here can be replaced by one at that precision, since
$v(R)\ge\gamma$ and $7/16\ge\gamma$. The two copies of $qR$
in degree four sum to $2qR$. This proves \eqref{eq:Q2}.

\subsection{Two children at the borderline}\label{twoequal}

In this subsection $\equiv$ means agreement modulo valuation
$>3/4$, and $\simeq$ agreement modulo valuation $>1/4$.
Consider two canonical children indexed by $b,c$ at the same
argument $T$ of level at least three. Each satisfies the hypotheses
of Section~\ref{single} with $d=1/2$. Write $n_b=n$,
$n_c=l$ for their sizes. Label the quantities $R,d_*$ in
\eqref{eq:Q1}--\eqref{eq:Q2} by $R_i,\delta_i$ respectively when applied to
child $i$. Thus $v(R_i),v(\delta_i)>1/8$. Let $A$ be of
valuation $1/2$, with $v(A/q-1)>1/4$, and form a parent by
\eqref{eq:2} at the independent pair $T,A$ with these two canonical
inputs, dividing each child's contribution by $AF_i$.
Assume $G=Z(2)=0$ in this parent. Fix $\theta^2=q$, put
$P=1+2T$, and write
\[
 Z_i=Z_i(2,1),\quad w_i=Z_i(2)/Z_i,\quad f_i=F_i/Z_i,\quad
 m_i=E_i/(q F_i),\quad r_i=q Z_i(1,1)/F_i.
\]
Here $r_b,r_c$ refer to the two children and $R_i$ to the sum
of the two corresponding quantities, with the scale $1/T$,
one generation below child $i$. Assume the binary collision
residues of \eqref{eq:5}, labeling the children so that $m_b,m_c$
have residues zero and one.

\begin{comparison}[Borderline]\label{border}
Under the preceding assumptions,
consider at least two conjugations in the wild group such that
$z=(\sigma T-T)/q$ have distinct nonzero residues and
\[
               v\big((\sigma A-A)/A\big)>1/2.                  \tag{P0}\label{eq:P0}
\]
Write $W=z^2+z$. Then the $f_i/q$ have the same nonzero
residue $a$, and $\bar z^4=a\bar W$. Either all the changes
of $A$ have relative valuation strictly greater than $3/4$
or they all have the same relative valuation at most $3/4$
and their initial forms are proportional to $\bar W^2$
by a common constant. In particular their leading forms
in the latter case cannot be proportional to $\bar W$,
since $\bar W^2=a\bar W+\bar z^2$ and the two functions
$\bar W,\bar z^2$ are linearly independent on the given points.
When $a=1$, $\bar W=\sqrt{\bar z}$.
\end{comparison}

\begin{proof}
Throughout, $\Delta$ means changing $T,A$ to their conjugates,
keeping $q,\theta$ as fixed scales. We require only that
all Galois changes preserve leading forms in the field of
the unscaled quantities, as holds after the tame base change.

\paragraph{The parent variation.}
Denote the child inputs in \eqref{eq:2} by
$C_i(\tau)=A^{|\tau|-1} Z_i(\tau)/F_i$. The empty input is
$q m_i/A$, and the one-box input is one. For size two the
input is
\[
 (A/q)r_i(s_2+s_{11})+A s_2\pmod{v>3/4},
\]
since $D_2 E_i/F_i$ agrees with one modulo valuation at
least $1/2$. Entries of size three have valuation at least
$1/2$, and those of larger size have valuation at least
one. Both deviations $m_b,m_c-1$ have valuation at least
$1/4$, by the Jacobian of $G,Z(2)$ in the empty inputs
at the binary collision, as in the proof of \eqref{eq:Q1}. Here
the bound for the omitted inputs is at least $1/4$.

Let $H$ denote the bilinear empty-coordinate operation \eqref{eq:2},
reduced modulo two, and put
$\mathcal D=\sum_{j\ge0}D_{2^j}$ acting on a child input.
Euler at the final specialization in \eqref{eq:2} and the abacus
rule give
\[
 G=H(\mathcal D C_b,C_c)+H(C_b,\mathcal D C_c)
                                \pmod2.
\]
Indeed the sizes of all contributing parent shapes have
the same parity as the core. Since
$\mathcal D(s_2+s_{11})=0$ modulo two, the coefficients
of $r_i A/q$ in $G$ against the opposite empty and one-box
inputs are constants $h_b,h_c$ independent of the empty inputs.
Their sum is one. In fact these are the four terms of
$p_4 s_\delta$ evaluated at the final specialization, where
$\delta$ is the two-core. Adding a four-hook amounts to adding
a two-hook to one quotient, with signs irrelevant modulo two.
Also $p_4=1$ and $s_\delta$ has residue one at that specialization.
Every remaining correction to
$1+(q/A)(m_b+m_c)+(A/q)\sum_i h_i r_i$ has valuation at
least $1/2$.

The changes of $m_i$ have valuation $>1/4$. For $E_i/(A F_i)$
this follows by preservation of leading forms of the
deviations from the binary values, and the relative change
of $A$ has valuation $>1/2$ by \eqref{eq:P0}. At fixed scaling
all raw child entries change by valuation at least $1/2$ by
\eqref{eq:T}. The relative change of $F_i$ has valuation at least
$1/2$, using $v(D_2 F_i)\ge1/2$. Consequently
$v(\Delta r_i)\ge1/2$. The size-three entries change by
valuation at least one, and all corrections of valuation
at least $1/2$ in the preceding formula for $G$ have changes
of valuation $>3/4$. In fact the extra size-two term $A s_2$
has this property, and the product of the two $r_i$ does
not appear since $\mathcal D(s_2+s_{11})=0$.
Thus $v(\Delta(m_b+m_c))\ge1/2$ and
\[
 0\equiv\Delta(m_b+m_c)+h_b\Delta r_b+h_c\Delta r_c
                         +\Delta A/A.                       \tag{P1}\label{eq:P1}
\]
Here the first bound allows the factors $q/A,A/q$ to be
removed since $v(A/q-1)>1/4$. Also the term involving the
change of $A$ times $r_i$ or $m_b+m_c-1$ has valuation
strictly greater than $3/4$.

\paragraph{The individual changes.}
Put $c_i=q/w_i^2$ and $a_i=f_i/q$.
Since $\Delta m_i$ vanishes in reduction, \eqref{eq:Q2}, \eqref{eq:T} and
the first two derivatives below give
$\bar W+\bar z^4/\bar a_i=0$. Indeed the cubic coefficient
vanishes in reduction, the linear and quadratic coefficients
have residue one and $\Delta F_i/F_i$ has positive valuation.
Hence both $\bar a_i$ coincide and $\bar W\ne0$. Denote their
common residue by $a$. Choose a unit $\alpha$ lifting $\sqrt a$
and set $h=1/\alpha$, $p=h^2$.
By Pl\"ucker, $w_i/\theta$ has residue $\bar\alpha$ and
$r_i/\theta$ has residue $\bar h$. The formula for $G$
therefore gives
\[
 m_b\simeq\mu\theta,\qquad m_c\simeq1+(h+\mu)\theta             \tag{P2}\label{eq:P2}
\]
for some integral $\mu$. Products with $\theta$ in
congruences through valuation $1/4$ depend only on the
residues of the other factors.

By \eqref{eq:Q1} and \eqref{eq:T},
using $v(q/(2T)-1)>1/4$, we obtain
\[
  \Delta w_i\equiv q W,\qquad
  \Delta Z_i/Z_i\equiv q\delta_i W.                         \tag{P3}\label{eq:P3}
\]
The denominator correction in the first congruence has
valuation strictly greater than $3/4$. By Euler and Pl\"ucker
\[
\begin{aligned}
 \frac{w_i^2}{f_i}
 &\equiv 1+\frac{w_i}{P}+n_i q m_i w_i
                         +q m_i(1+n_i+\delta_i),\\
 r_i&\equiv \frac{q}{w_i}+\frac{q^2}{w_i}m_i(1+n_i).
\end{aligned}                                               \tag{P4}\label{eq:P4}
\]
Indeed $Z_i(2)-Z_i(1,1)=D_2 E_i$ and the high power sums in
Euler contribute negligibly by $v(D_{2^k}E_i)\ge1/2$.
The term with $\delta_i$ in the second equation has
valuation $>3/4$. These formulas remain valid at the
conjugates, with $v(\Delta\delta_i)\ge1/2$.
It follows that
\[
 \frac{\Delta F_i}{F_i}\equiv
 q\big(c_iW^2+(1+\alpha\theta+\delta_i)W\big),\qquad
 \Delta r_i\equiv q\big(c_iW+h^3\theta W^2\big).                 \tag{P5}\label{eq:P5}
\]
In fact the relative change of $w_i^2$ is $q c_i W^2$
through valuation $3/4$, while the right side of the
first equation of \eqref{eq:P4} changes by $qW$ at this precision
and its reciprocal satisfies $\simeq 1+\alpha\theta$.
The quadratic term of the reciprocal $1/w_i$ in the second
equation produces the $h^3\theta W^2$ term.

We now use the child expansion
\[
 \frac{\Delta E_i}{q F_i}
 \equiv L_i z+B_i z^2+C_i z^3+D_i z^4+
                   q R_i (z^5+z^6)/a_i ,
\]
where
\[
\begin{aligned}
 L_i&\equiv -1/P+n_i q m_i,&
 B_i&\equiv B_*+n_i q+n_i q m_i+r_i,\\
 C_i&\equiv q/a_i,&
 D_i&\equiv (1+q)/a_i+q,
\end{aligned}                                               \tag{P6}\label{eq:P6}
\]
with $B_*=q/P^2+qT/P^3\simeq1$ independent of the child.
The terms of degree at least four are given by \eqref{eq:Q2}. The
linear and quadratic coefficients follow from homogeneity
and the identity
\[
 P^2 E_i''=\big(n_i(n_i-2)+n_i/P\big)E_i
   +(3-2n_i-1/P) F_i+2 Z_i(1,1)
       -P^{-1}\sum_{k\ge2} p_{2^k}D_{2^k}E_i .
\]
In the quadratic coefficient the last terms are negligible
since $v(D_{2^k}E_i)\ge1$ by the derivative estimate.
For the cubic coefficient differentiate this identity.
After division by $F_i$ the differentiated high terms have
valuation at least one, using $v(D_{2^k}F_i)\ge1/2$.
Derivatives of the scalar coefficients and the $P^2$ factor
are negligible as well. The first two contributions cancel
to the required precision. Indeed $E_i'/F_i\simeq1$ and
$F_i'/F_i\simeq n_i$ by homogeneity and Euler, while the
two multipliers agree with $n_iq$ and $q$ through valuation
$3/4$, respectively. Finally $Z_i(1,1)'/Z_i\simeq1$
by Euler and the calculation in \eqref{eq:Q1}, so multiplication by
$q^2/6$ gives $C_i\equiv q/a_i$.

Since $v(\Delta m_i)>1/4$, the denominator correction is simply
\[
 \Delta m_i\equiv
 L_i z+B_i z^2+C_i z^3+D_i z^4+q R_i(z^5+z^6)/a_i
                          +m_i\Delta F_i/F_i.                \tag{P7}\label{eq:P7}
\]
Put $c=c_c$. Initially $w_b-w_c$ has valuation strictly
greater than $1/4$. In fact
\[
                      v(w_b-w_c)\ge1/2.                    \tag{P8}\label{eq:P8}
\]
Otherwise let its valuation be $t<1/2$. In the sum of \eqref{eq:P7}
the combined quartic coefficient has valuation $2t-1/2$
by \eqref{eq:P4}, from $c_b-c_c$. All other terms, including
the correction $r_b+r_c$ of valuation $t$, have strictly
higher valuation. This contradicts the first estimate
preceding \eqref{eq:P1}, since $z$ is a unit.

\paragraph{The final cancellation.}
Put $D=(w_b-w_c)/q$, $N=n+l$, and write $\Sigma$ for
summation over the two children. By \eqref{eq:P8}, $D$ is integral
and $c_i\simeq c$. Since $v(\Delta m_i)>1/4$, \eqref{eq:P7} yields
\[
 0\simeq W+h\theta z^2+(c+h\theta)z^4,\qquad
 c z^4\simeq W+\theta(\alpha W+h z^2),                         \tag{P9}\label{eq:P9}
\]
where we have used $\bar z^4=a\bar W$.

Using \eqref{eq:P2}, \eqref{eq:P4}, and \eqref{eq:P6}, we obtain
\[
\begin{aligned}
 \Sigma L_i/q
     &\simeq l+\theta(lh+\mu N),\\
 \Sigma r_i/q
     &\simeq Dc+\theta(h^3D^2+h(1+l)),\\
 \Sigma B_i/q
     &\simeq \Sigma L_i/q+N+\Sigma r_i/q,\\
 \Sigma C_i/q&\simeq0,\\
 \Sigma D_i/q
     &\simeq D^2c^2+Dc+c(1+l)+\sum_i c_i m_i\delta_i\\
     &\quad+\theta(h^3D^2+lh+p(\mu N+h(1+l))).
\end{aligned}
\]
For instance $1/w_b+1/w_c\simeq Dc+\theta h^3D^2$ by
expanding in $qD/w_c$. For the last line expand
$1/a_i=c_i(w_i^2/f_i)$ by \eqref{eq:P4}. The constant terms
contribute $D^2 c^2$ after summation and division by $q$,
the terms $w_i/P$ contribute $Dc+\theta h^3D^2$,
the terms $n_i q m_i w_i$ contribute $l\theta h$,
and those from $q m_i(1+n_i)$ contribute
$c(1+l)+p\theta(\mu N+h(1+l))$.
The terms involving $\delta_i$ in this line, multiplied by
$z^4$, cancel the contribution $\sum_i m_i\delta_i W$
from \eqref{eq:P5} by \eqref{eq:P9} and $v(\delta_i)>1/8$. All sums with
denominators $q$ are taken before disregarding signs.

The remaining part of the sum of the denominator changes
and the $r_i$ changes, after division by $q$, is
\[
                        c(W^2+W)+(1+(h+\alpha)\theta)W .
\]
Indeed the denominator terms give
$(1+h\theta)cW^2+(1+(h+\alpha)\theta)W$ and the $r_i$
terms give $cW+h^3\theta W^2$, using $h_b+h_c=1$
in reduction and $\bar c=\bar p$. Finally, with
$\mathcal R=R_b+R_c$, the higher terms give
\[
 \sum_i (R_i/a_i)(z^5+z^6)
    \simeq\mathcal R\,c z^4 W
    \simeq\mathcal R(W/c+z^2).
\]
Here $v(\mathcal R)>1/8$ and $W^2\simeq z^4+z^2$.

Put $\Lambda=(\Delta A/A)/q$. Substituting into \eqref{eq:P1}
and dividing by $q$, terms involving $\theta\mu$ cancel
since $\bar p\bar z^4=\bar W$. Replacing $z^4$ by
$\alpha^2 W$ in the other terms multiplied by $\theta$ yields
\[
\begin{aligned}
 0\simeq{}& lW+(N+Dc)z^2+(D^2 c^2+Dc+c(1+l)) z^4
              +c(W^2+W)+W \\
           &+\theta\big[(hD^2+\alpha(1+l))W+
                           (h^3D^2+h(1+l))z^2\big]\\
           &+\mathcal R(W/c+z^2)+\Lambda .
\end{aligned}
\]
Set $J=N+c(D+1)+\mathcal R$. Use \eqref{cancel} with
$B=Dc$ and substitute \eqref{eq:P9}. The first line together
with the $\mathcal R$ term becomes
\[
         J(1+J)W/c+Jz^2+\theta(pD^2+D+l)(\alpha W+h z^2),
\]
where $\mathcal R^2\simeq0$ was used. Adding the second
line, the coefficient of $\theta$ simplifies to
$h(D+1)(W/c+z^2)$. Thus $J'=J+\theta h(D+1)$ satisfies
\[
 0\simeq J'(1+J')W/c+J'z^2+\Lambda.                           \tag{P10}\label{eq:P10}
\]
Reduction and the independence of $\bar W,\bar z^2$ yield
$v(J')>0$. If $v(J')>1/4$, every change of $A$ has
relative valuation $>3/4$. Otherwise the initial form of
$\Lambda/J'$ is $\bar W/\bar c+\bar z^2=\bar W^2$.
\end{proof}

\subsection{Two children above the borderline}\label{twohigh}

Keep the notation of Section~\ref{twoequal} with the changes
specified below.

\begin{comparison}[Above the borderline]\label{above}
Suppose that
$T$ has level at least three and that
\[
 0<s<1/24,\qquad d=1/2+3s,\qquad
 k=d/2,\qquad t=1/2-k,\qquad p_*=1/4+s.
\]
Each of the two canonical children at $T$ has $v(F_i)=d$,
$v(E_i)\ge d+1/2$, and the grandchildren have defect $<3/4$
and satisfy \eqref{eq:T}. Assume the binary collision residues, the
independent equations $G=Z(2)=0$, and $v(A/q-1)\ge3/8$.
Suppose at least two wild conjugations give shifts
$z=\Delta T/q$ of valuation $s$ with distinct nonzero initial
forms, and $v(\Delta A/A)>1/2$. Then either all changes of $A$
have relative valuation $>3/4+s$, or they have a common
relative valuation at most $3/4+s$ with initial forms
proportional to the squares of the initial forms of $z$.
In particular in the latter case they cannot be proportional
to the initial forms of $z$.
\end{comparison}
\begin{proof}

In this comparison $\equiv_*$ denotes equality modulo valuation
$>1/2+p_*$ and $\simeq_*$ equality modulo valuation $>p_*$.
As before write $W=z^2+z$ and set
\[
 c_i=q/w_i^2,\quad a_i=f_i/q,\quad
 \widehat r_i=q/w_i,\quad \delta_i=Z_i(2,2)/Z_i-1-n_i.
\]
Now $v(w_i)=k$, $v(\widehat r_i)=v(r_i)=t$ and
$v(c_i)=-3s$. Note that $v(W)=s$.

\paragraph{Child expansions.}
Apply \eqref{eq:Q1} to each child with $d=1/2+3s<5/8$.
Since $\gamma>1/8$ for each, we get
\[
 v(D_2 Z_i(2)/Z_i-1),\
 v(D_2 Z_i(1,1)/Z_i-1),\
 v(D_2 Z_i(2,1)/Z_i-\delta_i)>k+1/8,\qquad
 v(\delta_i)>1/8.                                          \tag{H1}\label{eq:H1}
\]
Here $k+1/8<1/2$. The factor $q/(2T)$ in \eqref{eq:T} agrees
with one modulo valuation $\ge7/16$. The error in \eqref{eq:T}
at a shift of valuation $s$ in $z$ costs at least $1+s$
since it has zero constant coefficient. Consequently
\[
    \Delta w_i=qW+O(v>3/4+4s),\qquad
    \Delta Z_i/Z_i=q\delta_iW+O(v>3/4+4s).                 \tag{H2}\label{eq:H2}
\]
Here $1/2+s+k+1/8>3/4+4s$ and the change of the
denominator in $w_i$ obeys the same estimate after
multiplication by $w_i$.

The child equations first give the bounds
\[
 v(\Delta F_i/F_i)\ge1/2-2s,\quad
 v(\Delta r_i)\ge1/2-2s,\quad v(\Delta m_i)\ge1/2-2s.         \tag{H3}\label{eq:H3}
\]
For the first bound use \eqref{eq:T} and $v(D_2F_i)\ge d$.
For the second, $Z_i(1,1)$ changes by valuation at least
$1/2+s$ by \eqref{eq:T}. All larger nonempty inputs in \eqref{eq:2}
change by valuation at least $1-5s$ since at size three the
weight has valuation $1-d=1/2-3s$ and the variation of
the denominator costs at least $1/2-2s$. The changes
of the two empty inputs have positive valuation by wildness.
Applying the invertible difference matrix in these two entries
for $G,Z(2)$ to the conjugate equations proves the third
bound, since $v(\Delta A/A)>1/2$.

Euler and Pl\"ucker give \eqref{eq:P4} with errors of valuation
$>3/4+s$ in the first equation and $>3/4-s$ in the second.
For the latter, the omitted term involving $\delta_i$ has
valuation $>1/2+t+1/8=7/8-3s/2>3/4-s$. This stronger
precision is needed in $z^2\sum_i r_i/q$, where multiplication
by $z^2/q$ changes the valuation by $2s-1/2$.
For varying $r_i$ we may use the exact formula
$r_i=\widehat r_i(1-qm_i(1+n_i+\delta_i))$ before
dropping signs. As in \eqref{eq:P5}, the variations are
\[
\begin{aligned}
 \Delta F_i/F_i&\equiv_* q\big(c_iW^2+(1+\delta_i)W\big),\\
 \Delta r_i&\equiv_* q\big(c_iW+\widehat r_i c_i W^2\big).
\end{aligned}                                               \tag{H4}\label{eq:H4}
\]
Here the additional factor $w_i W$ after division by $q$
has valuation $k+s>p_*$. Terms with $q\Delta m_i$
cost at least $1-2s$, and $v(\Delta\delta_i)\ge1/2+s$
by \eqref{eq:T}. In the reciprocal expansion the omitted cubic
costs at least $t+3(t+s)=1-3s$. The linear error in
\eqref{eq:H2} is multiplied by $c_i$ in $\Delta r_i$, still leaving
valuation $>3/4+s$. This proves \eqref{eq:H4}.

Equation \eqref{eq:P7} holds with precision $\equiv_*$, using the
coefficients in \eqref{eq:P6} and the indicated terms of degrees five
and six. For the terms of degree at least four, use \eqref{eq:Q2}
and the gain $4s-3s=s$ after substitution and division
by $a_i$. The linear coefficient is needed through valuation
$3/4$, the quadratic through $3/4-s$ and the cubic
through $3/4-2s$. For the quadratic coefficient the omitted
high Euler term has valuation at least $1-3s$ by
$v(D_{2^j}E_i)\ge1$ for $j\ge2$. For the cubic, the accuracy
of $Z_i(1,1)'/Z_i$ in the calculation of \eqref{eq:P6} is now
strictly greater than $k+1/8$ by \eqref{eq:H1} and Euler.
Multiplication by $q/a_i$ thus leaves error of valuation
$>1/2-3s+k+1/8>3/4-2s$. The remaining scalar errors in
that derivative calculation have valuation at least $7/8$.
Finally the denominator correction is valid because
$v(\Delta m_i)+v(\Delta F_i/F_i)\ge1-4s>1/2+p_*$.

In the parent equation \eqref{eq:P1} the coefficient of
$\Delta A/A$ may be kept as a common unit $H$ independent
of the conjugation. More explicitly,
\[
  0\equiv_* \Delta(m_b+m_c)+h_b\Delta r_b+h_c\Delta r_c
                                  +H\Delta A/A .             \tag{H5}\label{eq:H5}
\]
Indeed take the linear coefficient in the relative change
of $A$ holding $m_i$ and all nonempty ratios fixed. It is
a unit by the binary evaluation. The terms with higher
powers of $\Delta A/A$, or with this increment times
another variation, cost at least $1-2s$. The corrections
from sizes three or higher change by valuation at least
$1-5s>3/4+s$, including a product with an empty variation
in \eqref{eq:H3}. The same symmetric two-box cancellation as in \eqref{eq:P1}
applies. The factor $A/q$ and its reciprocal can be
omitted against changes of valuation $\ge1/2-2s$ since
$7/8-2s>3/4+s$.

\paragraph{Coefficient comparison.}
Only $W$ and $c_i z^4$ can realize valuation $s$
in \eqref{eq:P7}. Thus $c_b/c_c$ has residue one. In fact
$v(w_b-w_c)\ge1/2$. Otherwise let this valuation be
$u_0$ with $k<u_0<1/2$. Then
\[
 v(c_b+c_c)=2u_0-1/2-6s,\qquad
 v(\widehat r_b+\widehat r_c)=u_0-3s.
\]
In the sum of \eqref{eq:P7} the term $(c_b+c_c)z^4$ has valuation
$2u_0-1/2-2s<1/2-2s$. The contribution of the combined
$r_i z^2$ has valuation $u_0-s$, strictly greater.
All other terms have strictly greater valuation as well
by \eqref{eq:P4}, \eqref{eq:P6} and \eqref{eq:H4}, contradicting \eqref{eq:H3}.

Set
\[
 w=w_c,\quad r=q/w,\quad c=q/w^2,\quad
 B=1/w_b-1/w_c,\quad N=n+l,\quad u=m_b .
\]
Then
\[
 v(B)\ge-3s,\quad v(c_b-c)\ge1/2-6s,\quad
 v(\widehat r_b-r)\ge 2t,\quad
 v(m_c-1-u-r)\ge \min(2t,3/8).
\]
Indeed $v(m_b),v(m_c-1)\ge t$ by the same binary
difference-matrix argument as in \eqref{eq:P1}. For the last
bound use the parent $G$ equation, since the first
omitted inputs have valuation $1-d=2t$ and the error
in replacing $A/q$ by one has valuation at least $3/8$.
From \eqref{eq:P7} for child $c$ we get
\[
                 c z^4=W+r W^2+O(v>1/4+4s).                 \tag{H6}\label{eq:H6}
\]
For this use \eqref{eq:H3}, $1/2-2s>1/4+4s$ and the expression
$1/a_c=c+r/P+O(v\ge1/2-3s)$ in \eqref{eq:P4}. The common
quadratic coefficient $B_*$ in \eqref{eq:P6} agrees with one
modulo valuation $\ge3/8$, and $3/8+2s>1/4+4s$.
The other retained correction comes from $r_c z^2$.
This proves \eqref{eq:H6}.

For brevity write $\Sigma$ for the sum over $b,c$.
In the next display each coefficient is compared only
after multiplication by its indicated power of $z$.
\[
\begin{aligned}
 z\,\Sigma L_i/q &\simeq_* z(l+lr+Nu),\\
 z^2\,\Sigma r_i/q &\simeq_* z^2(B+r(1+l)),\\
 z^2\,\Sigma B_i/q &\simeq_*z^2(\Sigma L_i/q+N+\Sigma r_i/q),\\
 z^3\,\Sigma C_i/q &\simeq_* 0,\\
 z^4\,\Sigma D_i/q &\simeq_*z^4\big(B^2+B+c(1+l)+rl
                 +c(Nu+r(1+l))+\sum_i c_i m_i\delta_i\big).
\end{aligned}
\]
In these formulas the choice of the reciprocal difference
$B$ gives $(c_b+c_c)/q=B^2+O(v\ge1/2-3s)$ by direct
squaring. Also
$\sum_i\widehat r_i/q=B+O(v\ge1-k)$.
Use \eqref{eq:P4} to expand $1/a_i$, as in the proof of \eqref{eq:P10}.
Replacing $c_b$ by $c$ against $z^4$ in terms with
integral multipliers costs at least $1/2-2s>p_*$.
In the cubic term the combined reciprocal $1/a_b+1/a_c$
has valuation at least $1/2-6s$, leaving $1/2-3s>p_*$
after multiplying by $z^3$. The factors $m_b+m_c$
may be replaced by $1+r$ against $W$, $c z^4$ or
$cW^2$ since $\min(2t,3/8)-s>p_*$. These observations prove the displayed
comparison. In forming the coefficient sums the signs are
only removed after combining the corresponding terms.

The terms involving $\delta_i$ cancel against the denominator
terms of \eqref{eq:H4}, because $v(c_i z^4-W)\ge t+2s$
by \eqref{eq:H6} and $v(\delta_i)>1/8$. Likewise
$u(W+c z^4)$ has valuation at least $2t+2s>p_*$.
The other changes in \eqref{eq:H4} contribute
$c(W^2+W)+(1+r)W$ after division by $q$.
In fact $rcW^2$ occurs twice, and the replacements
$c_i\mapsto c$ against $W$ and
$\widehat r_i\mapsto r$ against $cW^2$ cost at least
$1/2-5s$ and $2t-s$, respectively, both strictly above
$p_*$. The smaller margin in this pair is
$1/4-6s>0$. Finally the terms of degrees five and six give
$\mathcal R(W/c+z^2)$, with $\mathcal R=R_b+R_c$.
To see this, replace $1/a_i$ by $c$ against
$R_i z^4 W$, and then use \eqref{eq:H6} twice. The replacement
costs at least $1/8+\min(t,1/2-6s)+5s$ and
the first substitution error costs at least $1/8+t+3s$,
both strictly above $p_*$. The second substitution has
larger error valuation.

Thus with $\Lambda=H\Delta A/(qA)$, \eqref{eq:H5} becomes
\[
\begin{aligned}
 0\simeq_*{}&lW+(N+B)z^2+(B^2+B+c(1+l))z^4
                    +c(W^2+W)+W\\
 &+lrW+r(1+l)z^2+(rl+cr(1+l))z^4+rW\\
 &+\mathcal R(W/c+z^2)+\Lambda.
\end{aligned}
\]
Apply \eqref{cancel} with $J_0=N+B+c$ and substitute
\eqref{eq:H6} in the first line.
The coefficient of $c z^4$ has valuation at least $-3s$,
so the precision in \eqref{eq:H6} is sufficient. The result is
\[
     J_0(1+J_0) W/c+J_0z^2+(B^2+B+cl)wW^2 .
\]
After the second line is included the last correction is
$(w(B^2+B)+r)(W/c+z^2)$. Indeed $rW/c$ has valuation
$t+4s>p_*$, and $cr(1+l)z^4$ may be replaced by
$r(1+l)W$. Replacing $W^2$ by $W/c+z^2$ against
$w(B^2+B)$ costs at least $k-6s+t+5s>p_*$.
Put
\[
              J=J_0+\mathcal R+w(B^2+B)+r .
\]
Then
\[
             \Lambda\simeq_* J(1+J)W/c+Jz^2 .                \tag{H7}\label{eq:H7}
\]
Here the squares of the added corrections cost strictly above
$p_*$ against $W/c$ since $2v(\mathcal R)>1/4$ and
$2(k-6s)+4s=1/2-5s>p_*$.

If $v(J)<-2s$, the first term of \eqref{eq:H7} has strictly lower
valuation than the second and is of negative valuation,
which is impossible. If $v(J)=-2s$, both realize valuation
zero and cannot cancel for two distinct nonzero initial forms
of $z$, since the initial form of $W$ is that of $z$.
Thus $v(J)>-2s$. In that case the first term has strictly
greater valuation than $Jz^2$ for nonzero $J$. The claim
follows immediately from \eqref{eq:H7}.
\end{proof}

\subsection{Two children below the borderline}\label{twolow}

We give a version of \eqref{eq:P10} for two lower defects at which a
cross and a nearest displacement have to be compared. We continue
to use the notation of \eqref{eq:P1}--\eqref{eq:P9}, except for the following changes.
Fix $0<\epsilon<1/24$ and set
\[
 d=1/2-\epsilon,\qquad k=d/2,\qquad
 t=1/2-k.
\]
Both canonical children at $T$ are now assumed to have
$v(F_i)=d$, $v(E_i)\ge d+1/2$, and all four grandchildren
have defects at most $5/8$ and satisfy \eqref{eq:T}. We assume $T$ has level
at least three and $v(A/q-1)\ge3/8$. Assume the binary
collision residues and the exact independent equations
$G=Z(2)=0$ with the normalized inputs of \eqref{eq:2}.
As before $m_b,m_c$ have residues $0,1$. For each child let
\[
 c_i=q/w_i^2,\qquad a_i=f_i/q,\qquad
 \widehat r_i=q/w_i,\qquad \delta_i=Z_i(2,2)/Z_i-1-n_i.
\]
Then $v(w_i)=k$, $v(\widehat r_i)=v(r_i)=t$ and
$v(c_i)=\epsilon$. As in \eqref{eq:Q1}, let $R_i$ denote the sum
of the two grandchild two-box ratios at child $i$, with
the scale $1/T$. Thus $v(R_i)\ge3/16$.

\begin{comparison}[Below the borderline]\label{below}
With these hypotheses, suppose two conjugations of the field containing $A,T$ have
relative uniformizer displacements at least $1/12$. Set
$z=\Delta T/q$ as before and suppose that its two valuations
are $-\epsilon/2$ and zero, respectively. Then the following
two equalities cannot hold simultaneously
\[
 v(\Delta A/A)=3/4-\epsilon,\qquad
 v(\Delta A/A)=3/4+\epsilon,                              \tag{P11}\label{eq:P11}
\]
in the same order.
\end{comparison}
\begin{proof}
\noindent\emph{Precision for the individual children.}
For each shift put
\[
 p_*=1/4+\epsilon+4v(z)=
 \begin{cases}
 1/4-\epsilon&\text{at the cross},\\
 1/4+\epsilon&\text{at the nearest shift}.
 \end{cases}
\]
For estimates after substitution
write $\equiv_*$ for equality modulo valuation $>1/2+p_*$
and $\simeq_*$ for equality modulo valuation $>p_*$.
In computations with coefficients before substitution,
an error of valuation $\ge5/6$ in degrees at most four
will suffice, since $5/6+4v(z)>1/2+p_*$.
We justify explicitly how the preceding child calculation
applies with these precisions.

First, at the center of each child the calculations of \eqref{eq:Q1}
give
\[
 v(\delta_i)\ge3/16,\quad
 v(D_2Z_i(2)/Z_i-1)\ge 3/16+k,\quad
 v(D_2Z_i(2,1)/Z_i-\delta_i)\ge 3/16+k.                         \tag{P12}\label{eq:P12}
\]
Indeed at each child $d=1/2-\epsilon$, and the four bounds
on the grandchild defects give $\gamma=3/16$ and
$\mu=7/8-\epsilon$ in Section~\ref{single}.
Use \eqref{eq:Q2} there with $b=T$ and the normalization
fixed at $T$. Passing from $E_i/(q^2 Z_i)$ to
$\Delta E_i/(qF_i)$ in degrees at least four multiplies the
series by $qZ_i/F_i=1/a_i$, of valuation $\epsilon$. Thus,
taking the indicated terms before evaluating at $z=\Delta T/q$,
\[
 \left[\frac{E_i(T+qz)-E_i(T)}{qF_i}\right]_{\ge4}
 \equiv_*\left(\frac{1+q}{a_i}+q\right)z^4
       +\frac{qR_i}{a_i}(z^5+z^6).                         \tag{P13}\label{eq:P13}
\]
Indeed, at $\omega=v(z)$ the error has Gauss valuation at least
\[
 \min\{7/8+4\omega,\ 7/8+\epsilon+8\omega\}.
\]
Subtracting $1/2+p_*=3/4+\epsilon+4\omega$ leaves at least
$\min\{1/8-\epsilon,1/8+4\omega\}\ge1/8-2\epsilon>0$,
both at the cross and at the nearest shift. No cancellation
in $R_i$ is required.

For degrees one through three, the proof of
\eqref{eq:P6} applies with coefficient errors of valuation at least
$5/6$. For the quadratic coefficient use
$v(D_{2^j}E_i)\ge d+1/2$ for $j\ge2$. For the cubic
coefficient the multipliers of $E_i',F_i'$ are unchanged
modulo valuation $\ge7/8$. Their ratios to $F_i$ agree with
one and $n_i$ modulo valuation $\ge3/16+k$, and
$Z_i(1,1)'/Z_i$ agrees with one to the same precision by
\eqref{eq:P12}. Thus the errors in those terms have valuation at
least $\min(7/8,1/2+3/16+k)>5/6$.

For all raw coordinates the translation formula \eqref{eq:T} at the
larger shift can be used modulo valuation $\ge7/8-\epsilon$,
with multiplier $qW$ and $W=z^2+z$. To see this directly,
use the independent variables in the proof of \eqref{eq:Q2}.
In each coordinate the coefficient of $U$ agrees with
$D_2$ applied to that coordinate modulo valuation $\ge1/2$
by the first line of \eqref{eq:Q4} and the abacus rule. The normalized change due to the common
power or $Y-1$ costs at least $1-\epsilon/2$, and terms
of order at least two in $U$ cost at least $1-2\epsilon$.
Moreover $U$ agrees with $qW$ modulo valuation
$\ge7/8-\epsilon$ by the rational increment formula.
Together with \eqref{eq:P12} this gives
\[
 \Delta w_i\equiv_*qW,\qquad
 \Delta Z_i/Z_i\equiv_*q\delta_i W.
\]
In fact both errors have valuation at least $7/8-\epsilon$.
In particular $\Delta\delta_i$ has valuation at least
$1/2-\epsilon$.

\paragraph{The two changes in the parent.}
The binary difference-matrix estimate now gives
$v(m_b),v(m_c-1)\ge t$, since the two-box entries
have valuation $t$ and $v(A/q-1)\ge3/8$.
Hence
\[
             v(\Delta m_i)\ge t+1/12>1/3                    \tag{P14}\label{eq:P14}
\]
by the assumption on the uniformizer, first applied to
$E_i/(A F_i)$, and then by \eqref{eq:P11} with the scale $q$ fixed.
The two equations in \eqref{eq:P4} are valid modulo valuation
$\ge5/6$ by Euler, Pl\"ucker and \eqref{eq:P12}. Varying them as
in \eqref{eq:P5} now gives
\[
\begin{aligned}
 \Delta F_i/F_i&\equiv_* q\big(c_i W^2+(1+w_i+\delta_i)W\big),\\
 \Delta r_i&\equiv_* q\big(c_i W+\widehat r_i c_i W^2\big).
\end{aligned}                                               \tag{P15}\label{eq:P15}
\]
For example the relative change of $w_i$ has valuation
at least $k$, so the omitted cubic term in the reciprocal
costs at least $t+3k=1-\epsilon$. The relative change
of $w_i^2$ has valuation $\ge1/2-\epsilon$, and using
$qW$ in its evaluation makes an error of valuation at
least $2(7/8-\epsilon)-2k>1/2+p_*$ by termwise squaring.
Products containing $q\Delta m_i$ cost at least $5/6$.
Thus $v(\Delta F_i/F_i)\ge1/2-\epsilon$ and
$v(\Delta r_i)\ge1/2$.

The parent variation \eqref{eq:P1} holds with precision $\equiv_*$.
Indeed the unvaried terms omitted from the formula for
$G$ have valuation $\ge1/2$, and their changes gain at
least $1/3$ by \eqref{eq:P14}, \eqref{eq:P15}, the raw coordinate estimate
above and \eqref{eq:P11}. In size two, the correction replacing
$A D_2 E_i/F_i$ by $A$ costs at least one before variation,
and the product of the two symmetric two-box terms still
vanishes modulo two. As before this first gives
$v(\Delta(m_b+m_c))\ge1/2$, allowing replacement of
$A/q$ and its reciprocal by one in the changes.
We also have \eqref{eq:P7} with precision $\equiv_*$, since
$v(\Delta m_i)+v(\Delta F_i/F_i)\ge 5/6-\epsilon>1/2+p_*$.

\paragraph{The weighted cancellation.}
Use the cross first. In \eqref{eq:P7} only $W$ and $c_i z^4$
can contribute at valuation $-\epsilon$. Hence
$c_b/c_c$ has residue one, so $v(w_b-w_c)>k$.
In fact
\[
                      v(w_b-w_c)\ge 1/2-\epsilon .          \tag{P16}\label{eq:P16}
\]
If the valuation were $s$ with $k<s<1/2-\epsilon$,
then $v(c_b+c_c)=2s-1/2+2\epsilon$ and
$v(\widehat r_b+\widehat r_c)=s+\epsilon$.
By \eqref{eq:P4} and \eqref{eq:P6} the sum of the quartic terms in \eqref{eq:P7}
has valuation $2s-1/2$ from $(c_b+c_c)z^4$. Indeed the
next term from $(\widehat r_b+\widehat r_c)z^4/P$
has valuation $s-\epsilon>2s-1/2$. The quadratic
contribution from $(r_b+r_c)z^2$ has valuation $s$,
and all remaining terms in this sum are of strictly
higher valuation than $2s-1/2$, using
$1/2-2\epsilon>2s-1/2$. This is impossible since
$v(\Delta(m_b+m_c))\ge1/2$.

Set
\[
 w=w_c,\quad r=q/w,\quad c=q/w^2,\quad
 D=(w_b-w_c)/q,\quad B=cD,\quad N=n+l,\quad u=m_b .
\]
Thus $v(B)\ge0$ and $v(c)=\epsilon$.
Up to errors of valuation at least $3/8$ we have
\[
 m_c=1+u+r,\qquad
 c_i=c,\qquad w_i=w,\qquad \widehat r_i=r .
\]
For the first use the parent $G$ equation, the approximation
$A/q=1+O(v\ge3/8)$, and \eqref{eq:P16}.
From the individual equation \eqref{eq:P7} we deduce
\[
                 c z^4=W+r W^2+O(v\ge 1/3) .                \tag{P17}\label{eq:P17}
\]
Indeed $1/a_i=c_i+\widehat r_i/P+O(v\ge1/2)$ by \eqref{eq:P4}.
The corrections in $c_i-c$ and $\widehat r_i-r$
have valuation at least $1/2$ by \eqref{eq:P16}.
The common quadratic coefficient $B_*$ in \eqref{eq:P6}
agrees with one modulo valuation $\ge3/8$. Its error
against $z^2$ thus costs at least $3/8-\epsilon>1/3$.
Use now \eqref{eq:P14}, \eqref{eq:P15}, and $W^2=z^4+z^2+2z^3$.
In particular for both shifts
\[
                   v(W/c)=-2\epsilon\ \text{or}\ 0
\]
respectively. At the nearest shift $W/c$ and $z^2$ both
have residue one by \eqref{eq:P17}, since $z$ is a unit there.

We spell out the last algebra, taking $\Sigma$ to denote
summation over the two children. The coefficient sums
below hold modulo valuation $\ge1/3$ and hence can be
used with precision $\simeq_*$ even against $z^4$,
since $1/3+4v(z)>p_*$. We obtain
\[
\begin{aligned}
 \Sigma L_i/q&=l+lr+Nu,\\
 \Sigma r_i/q&=B+wB^2+r(1+l),\\
 \Sigma B_i/q&=\Sigma L_i/q+N+\Sigma r_i/q,\\
 \Sigma C_i/q&=0,\\
 \Sigma D_i/q&=B^2+B+c(1+l)+wB^2+rl+c(Nu+r(1+l))
                             +\sum_i c_i m_i\delta_i .
\end{aligned}
\]
Here $1/w_b+1/w_c$ equals $B+wB^2$ through
the given precision, by expansion in $(w_b-w_c)/w$
of valuation at least $k$. Also $(c_b+c_c)/q$
equals $B^2$ at that precision, since the relative
correction from the denominator after squaring has
valuation at least $2k$ and $v(2c/q)=1/2+\epsilon$.
The remaining terms follow directly from \eqref{eq:P4} and \eqref{eq:P6},
with the signs removed only after summing the numerators.
The terms involving $\delta_i$ cancel against the
corresponding denominator changes in \eqref{eq:P15} by \eqref{eq:P17}.
Indeed $v(c_i z^4-W)\ge t-2\epsilon$, and
$3/16+t-2\epsilon>p_*$. The terms involving $u$ cancel
for the same reason. The remaining changes from \eqref{eq:P15}
contribute
\[
                    c(W^2+W)+(1+w+r)W
\]
after division by $q$, since the $rc W^2$ terms from
the denominator and two-box input occur twice.
The sum of the terms of degrees five and six contributes
$\mathcal R(W/c+z^2)$ through precision $\simeq_*$, where
$\mathcal R=R_b+R_c$. Indeed
$\sum_i(R_i/a_i)(z^5+z^6)$ can be replaced by
$\mathcal R c z^4 W$, then by $\mathcal R W^2$ and
then by $\mathcal R(W/c+z^2)$ using $v(\mathcal R)\ge3/16$
and \eqref{eq:P17}. All errors cost at least $3/16+t-3\epsilon>p_*$.

With $\Lambda=\Delta A/(qA)$, substitution in \eqref{eq:P1}
thus gives
\[
\begin{aligned}
 0\simeq_*{}&lW+(N+B)z^2+(B^2+B+c(1+l))z^4
                    +c(W^2+W)+W\\
 &+lrW+(wB^2+r(1+l))z^2+(wB^2+rl+cr(1+l))z^4\\
 &+(w+r)W+\mathcal R(W/c+z^2)+\Lambda .
\end{aligned}
\]
Apply \eqref{cancel} with $J_0=N+B+c$. Using \eqref{eq:P17},
whose error after division by $c$ costs at least
$1/3-\epsilon>p_*$, the first line becomes
\[
 J_0(1+J_0)W/c+J_0z^2+(B^2+B+cl)w W^2 .
\]
Combining the last term with the second line and
$(w+r)W$ gives $(Bw+r)(W/c+z^2)$, using $r=cw$
and replacing $z^4$ by $W/c$ against terms of valuation
$\ge k$. This replacement costs at least
$k+t-3\epsilon>p_*$. Hence with
$J=J_0+\mathcal R+Bw+r$ we have
\[
              \Lambda\simeq_* J(1+J)W/c+Jz^2.               \tag{P18}\label{eq:P18}
\]
Indeed the squares of the added corrections cost at least
$3/8-2\epsilon>p_*$ against $W/c$. The two uniform margins
used here are $1/12-2\epsilon>0$ for the error in
\eqref{eq:P17} divided by $c$, and $1/8-3\epsilon>0$ for the squares.

At the nearest shift the right side reduces to $\bar J^2$.
Thus $v(J)>0$. At the cross the first term on the right
dominates because $v(W/c)=-2\epsilon$ and
$v(z^2)=-\epsilon$. By \eqref{eq:P11} this forces
$v(J)=1/4+\epsilon$. At the nearest shift the two
terms now cancel through this latter precision, contradicting
$v(\Lambda)=p_*$.
\end{proof}

\section{Successive events and completion of the induction}\label{successive}
We return to the notation of Section~\ref{induction}. At a
four-direction event on the preceding high zero we use the
child comparison to determine the valuation of one even-index
term in the expansion of the current minor. At a deficit this
will contradict the existence of the required approximation.
The following table indicates where the different precision
requirements enter. The first column gives the preceding defect
and $s,\epsilon$ are positive. The last column gives the conclusion
used at a current deficit.
\begin{center}
\small
\begin{tabular}{@{}lll@{}}
\toprule
Preceding defect & Comparison & Obstruction to approximation\\
\midrule
$1/2$ & \ref{border}, Section~\ref{twoequal}
  & \eqref{eq:I6} and Lemma~\ref{parity} give \eqref{eq:I7}\\
$1/2+3s$ & \ref{above}, Section~\ref{twohigh}
  & \eqref{eq:I6} and Lemma~\ref{parity} give \eqref{eq:I7}\\
$1/2-\epsilon$ & \ref{below}, Section~\ref{twolow}
  & Lemma~\ref{parity} and \eqref{eq:P22} contradict \eqref{eq:P11}\\
\bottomrule
\end{tabular}
\end{center}
To use the last row we must first show that the preceding
defect lies within $1/24$ of $1/2$. After an earlier deficit
this requires the argument of Section~\ref{small-low}.
\subsection{Two successive quartets}\label{border-prev}
We treat the borderline and strict cases together. Write $\beta=b_{j-1}$,
$b=b_j$, $B=L(\beta)$, $E=L(b)$ and $M=e/e_j$. We use the notation
\[
\begin{array}{c|ccc}
 &\text{gap}&\text{defect}&\text{threshold}\\ \hline
 \beta&S=1/2+s&1/2+3s&R_0=R_j(S/2)\\
 b&S'=1/2+s'&1/2+3s'&R_1=R_j(S').
\end{array}
\]
Here $0\le s<1/24$ and $0\le s'<1/12$. We need the case of
four central directions at both thresholds, with
\[
 i=H_B(R_0)>1/8+s,\qquad
 1/8+s'<i'=H_E(R_1)\le1/6+s',\qquad Q(R_0-)\ge4M.
\]
At each strict quartet assume that the corresponding iterate
approximates its zero to valuation strictly greater than its gap.
For $s>0$ assume also \eqref{eq:E5} with both child defects
$1/2+3s$, and the hypotheses of \eqref{eq:F5} for $\beta$.
If $s'=0$ the current event is a deficit.

The key quantity is the term of index two in
\[
 u=Z(2)/Z(2,1)=\sum_{l=0}^3 U_l,\qquad U_l\in\pi^l B,
 \qquad U_o=U_1+3U_3 ,
\]
where the minor is evaluated at $b$ and $\pi$ is a uniformizer of $E$.
We determine $v(U_2)$ by comparing two powers of a uniformizer
increment on the preceding three lifts. The answer bounds $s'$.
At a deficit it also excludes the approximation by Lemma~\ref{parity}.

\paragraph{The fields and the shifts.}
For $s=0$, take a root of each active child within the closed
$q$-disk at $T(b)$. Its difference from $T(b)$ changes under
every conjugation to valuation $>1/2$. Each child must therefore
realize all three nonzero directions of $\beta$. This excludes
a low pair and a strict quartet. The residual quartics have the
same parameter, since they have the same three nonzero shifts.
Moreover a conjugation fixes either chosen root exactly when
$v(\Delta T(b))>1/2$, or equivalently $v(\Delta b)>1/4$.
For $s>0$ we have the corresponding identity \eqref{eq:E5}.
In both cases $B$ is the field of the open disk $v(b'-b)>S/2$.
All conjugates of $b$ over $B$ lie in the closed $q$-disk
by \eqref{eq:E1}--\eqref{eq:E5}. Thus $[E:B]=4$ by the four current
directions. If $D$ is the field of the closed $q$-disk at
$\beta$, then $[B:D]=4$ as well.

All three nonidentity embeddings over $B$ have displacement $i'$,
and those of $B$ over $D$ have displacement $i$. Indeed the central
orbits exhaust the corresponding disks and are trivial immediately
after the thresholds. This uses \eqref{eq:A8} and, at a strict
quartet, the assumed precision. The initial uniformizer shifts at
each event are distinct. By \eqref{eq:T} the preceding minor
$u_\beta$ has change of valuation $S$ on the three preceding lifts.
For $s=0$ this uses the nonvanishing of $z^2+z$ at each nonzero
root of the residual quartic. Thus $i\le S-d_\beta/2=1/4-s/2$,
strictly below $1/4$ also for $s=0$ by the odd-term argument
following \eqref{eq:B3}. In particular $i'-i/4>s$.
Truncation and \eqref{eq:F5} give
\[
 H_E(R_0)=i/4,\qquad H_E(R_j(1/4))=(i-s)/4.                \tag{I1}\label{eq:I1}
\]
For $s=0$ the two radii coincide and no appeal to \eqref{eq:F5}
is needed.

Take $\rho=N_{E/B}(\pi)$ and fix one central lift $\sigma$
for each of the three nonidentity embeddings of $B$ over $D$.
On these lifts write
\[
 \eta=\sigma\pi/\pi-1,\quad\psi=\sigma\rho/\rho-1,\quad
 z_0=\Delta\beta/q,\quad W_0=z_0+z_0^2 .
\]
Then $v(\eta)=i/4$ by truncation, $v(\psi)=i$, $v(z_0)=v(W_0)=s$.
We have, with constants common to the lifts,
\[
 W_0\equiv c_0\eta^4,\qquad
 z_0\equiv W_0^2+(1+a_0)W_0
                          \pmod{v>2s},                     \tag{I2}\label{eq:I2}
\]
where $v(c_0)=s-i$ and
$a_0=-F(\beta)/(q(1+2\beta)Z_\beta(2,1))$ has valuation $3s$.
For the second congruence use \eqref{eq:B2} if $s=0$.
For $s>0$ both $z_0^4$ and $a_0 W_0$ already have valuation $4s$.

For the first congruence, \eqref{eq:T} gives $\Delta u_\beta/q$
equal to a fixed unit times $W_0$ modulo valuation $>2s$.
Only the linear change of the odd powers of $\rho$ contributes
in the expansion of $u_\beta$ over $D$. Indeed the even term
changes to valuation at least $d_\beta/2+2i>1/2+2s$ and
the higher odd changes gain an additional $i>s$.
Hence $W_0$ is proportional to $\psi$ through relative precision $s$.
To compare $\psi$ with $\eta^4$, factor the minimal polynomial of
$\pi$ over $B$ at $\sigma\pi$. Its value is $\pi^4\eta^4$
up to relative error of valuation at least $i'-i/4>s$.
Subtracting the conjugate polynomial at the same point leaves
the change of the constant coefficient $\rho$ to this precision.
Indeed each coefficient of index $a=1,2,3$ has valuation at least
$(4-a)v(\pi)+i'$ by expanding the elementary symmetric functions
of the four roots, which agree with $\pi$ to relative valuation
$i'$, and using the evenness of $\binom4a$. Its change gains
at least $i$. This proves \eqref{eq:I2}, and also shows that the
three $\eta$ have distinct initial forms.

With $\theta^2=q$ we obtain
\[
 \Delta b/\theta\equiv c_1\eta^2+c_2\eta^4\pmod{v>s},
 \qquad v(c_1\eta^2)\ge s/2,\qquad v(c_2\eta^4)=s .          \tag{I3}\label{eq:I3}
\]
In fact $\beta$ is on the side with zero residue, and by
\eqref{eq:L} and the contracting empty ratio,
\[
 v(T(b)-\beta)\ge1/2+r_*,\qquad r_*=1/4-3s/2>2s .
\]
The transition therefore gives $v(\Delta b)=1/4+s/2$
and $(\Delta b/\theta)^2\equiv z_0$ modulo valuation $>2s$.
The linear correction costs at least $1/4+s/2$ after division
by $q$, and the coefficient of the square agrees with one
to the required precision by the level formula.
Taking square roots of \eqref{eq:I2} now proves \eqref{eq:I3}.
Indeed the square of the proposed expression agrees to
valuation $>2s$ since the mixed term is divisible by two.
All terms are integral, so the square of the difference has
valuation $>2s$. When $s=0$ the first coefficient in
\eqref{eq:I3} may vanish. The coefficient of $\eta^4$ is
always nonzero at the stated precision.

\paragraph{The independent solution.}
By the choice of $\beta$ on the zero-residue side,
Lemma~\ref{approx2} gives $T_*,X_*\in B$. Put $A_*=1/X_*$.
We claim
\[
                     v(\Delta X_*)>1/4+s.                  \tag{I4}\label{eq:I4}
\]
Indeed $v(T_*-T(b))\ge3/4$, $v(X_*-b)\ge0$ and
$v(A_*/q-1)\ge3/8$ by the level formula. The binary residues
and defects persist at $T_*$. Thus $\Delta T_*/q$ agrees with
$z_0$ modulo valuation $>2s$, and $v(\Delta A_*/A_*)>1/2$
by wildness applied to $X_*-b$. We can use Comparison~\ref{border}
when $s=0$ and Comparison~\ref{above} when $s>0$.
The previous level is at least three since $\beta$ is high.

Inside $E$ deform $\pi$ at relative valuation $r=i/4$.
The variation of $b$ in degrees at least eight has valuation
strictly greater than $1/4+s$. For $s>0$, at $r_-=r-s/4$
the full variation has Gauss valuation $1/4$ by \eqref{eq:I1}
and \eqref{eq:F4a}.
In degrees at least eight it gains at least $2s$ on passing to $r$.
For $s=0$ use the left slope in \eqref{eq:F4a}. At $R_0$
the central group has four restrictions to $B$. Its subgroup
fixing $B$ pointwise acts transitively on the four embeddings
over $B$, since it contains the central group at $R_1$. Hence $D_E(R_0-)=16$. Differentiating
\eqref{eq:F4a} from the left and using \eqref{eq:A2}, the degree
of the initial polynomial is
\[
 \Psi_b'(r-)=M D_E(R_0-)/Q(R_0-)=16M/Q(R_0-)\le4 .
\]
Here \eqref{eq:F4a} holds slightly to the left since $j\ge4$.
The Gauss valuation is $1/4$, proving the required strict bound.

Since $X_*-b$ is integral, its variation in degrees at least
eight has valuation at least $8r=2i>1/4+2s$ by the strict
bound on $i$. Thus the terms of these degrees in the variation
of $X_*$ have valuation $>1/4+s$ as well. The relative change of $\rho$ in this
formal deformation has initial monomial of degree four by
\eqref{eq:F2}, since all four relative displacements over $B$
exceed $r$. Substituting this change into the representative
of $X_*$ over $L$ in powers of $\rho$ costs an error of
valuation at least $H_L(R_0)-1/2>1/4+s$ by \eqref{eq:F1}--\eqref{eq:F3}.
Suppose that the formal variation of $X_*$ has valuation
$\le1/4+s$. If its initial polynomial in the relative change of
$\rho$ has degree $l$, substitution gives degree $4l$ in the
relative change of $\pi$. Thus $0<4l<8$. The initial polynomial
in the first variable has zero constant term, so it is linear.

Evaluation of the formal deformation at $\eta$ gives the
actual change exactly, since the coefficients of the
representative in $\pi$ lie in $L$. The linear initial form
just found cannot vanish on any of the three lifts. Thus the
initial forms of $\Delta X_*$ would be proportional to those
of $\psi$, hence to those of $W_0$ by \eqref{eq:I2}. When
$s>0$ the latter agree with those of $z_0$. Passing to
$\Delta A_*/A_*=-\Delta X_*/(\sigma X_*)$ increases valuation
by $1/2$ and preserves proportionality. This contradicts
Comparison~\ref{border} or \ref{above} at relative valuation
$\le3/4+s$, and proves \eqref{eq:I4}.

\paragraph{The change in the parent equation.}
Write $Q_0=1/\beta$, $Y_0=1/(bQ_0)$, $Y_*=1/(X_*Q_0)$
and $U=(T(b)-T_*)/Q_0$, $V=Y_0-Y_*$. We show
\[
             \Delta V\equiv(\Delta u)^2\pmod{v>3/4+s}.       \tag{I5}\label{eq:I5}
\]
Put $\Lambda=3/4+s$. A Taylor remainder at the actual point can
have valuation $\le \Lambda$. We will bound its change under each
of the three lifts.

Let $\widehat G(U,V),\widehat Z(U,V)$ be the independent
coordinates $G=F-|\core_2\lambda|E$ and $Z(2,1)$ at
$T_*+Q_0U,Q_0(Y_*+V)$ in \eqref{eq:2}, with fixed
denominators $Q_0F_i(T_*)$. Their coefficients lie in $B$,
since the child scalars cancel. At the actual point they
represent the original coordinates up to a common unit and
errors of valuation at least one by the replacement estimate.
In particular the ratios with unit denominator are unchanged
modulo valuation one. We have
\[
 v(U)\ge1/4,\qquad v(V)\ge1/2,\qquad v(\Delta V)=3/4+s/2.
\]
Indeed $V=\beta(1/b-1/X_*)$. The last equality follows from
$v(\Delta b)=1/4+s/2$, \eqref{eq:I4} and $v(\Delta\beta/\beta)=1+s$.

Write $g_{mn}=[U^mV^n]\widehat G$. We need the bounds
\[
 g_{00}=0,\qquad v(g_{01}-1),v(g_{20})\ge r_*,\qquad
 v(g_{10})\ge1/2,\qquad
 v(g_{mn})\ge-3s\lfloor m/4\rfloor .
\]
The constant vanishes by construction. The last bound holds
also for $\widehat Z$ by Section~\ref{jacobian}, since only
empty inputs of $U$-degree at least four lose precision, at
most $d_\beta-1/2=3s$ each. Modulo valuation $\ge r_*$ the
empty inputs through degree two are their binary values plus
$U+U^2$. Indeed \eqref{eq:L} gives the constants at $T(b)$,
and moving to $T_*$ costs at least $1/4$ in the scaled
variable, with terms of degree at least four costing at least
$1-3s$. The change of each $F_i$ has relative valuation at
least $1-d_\beta=2r_*$ by \eqref{eq:T}. In the quadratic
coefficient $Q_0Z_i(1,1)/F_i$ has valuation $r_*$, and
$Q_0T_*/(1+2T_*)^3$ agrees with one to valuation at least
$3/8$. To the same precision the one-box inputs are $Y_*+V$
and all larger inputs vanish by their weights and \eqref{eq:4}.
Since $v(Y_*-1)\ge3/8$, formula \eqref{eq:6} gives the
assertions for $g_{01}$ and $g_{20}$.

For $g_{10}$ use \eqref{eq:D} at the actual point and translate
the derivative to the solution. The quadratic term acquires a
factor two, the cubic costs at least $1/2$, and the terms
involving $V$ cost at least $1/2$. For $m\ge4$ use
$(m-1)/4-3s\lfloor m/4\rfloor>1/2$. Changing the fixed
denominators multiplies the derivative by a unit.

We next show that
\[
 v(\Delta U),v(\Delta u)\ge t:=1/4+i/2>1/4+s.
\]
At the current threshold all three nontrivial lifts over $B$
give $v(\Delta_{\rm current}u)=S'$ by \eqref{eq:T} and, when
$s'=0$, the nonvanishing of $z^2+z$ at the nonzero residual
roots. Every $U_l$ has valuation at least $1/4$, since their
valuations are distinct modulo the value group of $B$.
Terms of degree at least two in the relative uniformizer
change cost at least $1/4+2i'>S'$, and the linear term from
$U_2$ has a factor two. Thus
\[
 v(U_o)=S'-i'\ge1/3 .
\]
In particular each odd summand has valuation at least $1/3$.
On the preceding lifts the coefficient changes over $B$ gain
at least $i$. Since $v(\eta)=i/4$, we obtain
$v(\Delta u)\ge\min(1/3+i/4,1/4+i/2)=t$ using $i<1/4$.
At the solution $Z(2)=0$, its $U$-derivative is a unit and
$\widehat Z(0,0)$ is a unit. Thus the independent quotient
gives $u=cU+O(v\ge1/2)$ for some unit $c\in B$.
Since $v(\Delta c)\ge i$, this proves the bound for $\Delta U$.

For clarity, the three terms of $\widehat G-V$ that require
separate estimates give
\[
\begin{aligned}
 v(\Delta(g_{10}U))&\ge\min(1/2+t,3/4+i),\\
 v(\Delta(g_{20}U^2))&\ge\min(r_*+2t,r_*+1/2+i),\\
 v(\Delta((g_{01}-1)V))&\ge\min(r_*+3/4+s/2,r_*+1/2+i).
\end{aligned}
\]
For the square use $\Delta(U^2)=(\Delta U)^2+2U\Delta U$.
Every displayed lower bound exceeds $\Lambda$, since $i>1/8+s$
gives $r_*+2t>7/8-s/2>\Lambda$. In $U^3$ and $UV$ the bound
$3/4$ increases under differencing by at least
$\min(i,t-1/4,1/4+s/2)>s$, by expanding the difference of
products. The remaining terms have valuation at least $1-3s>\Lambda$
even before differencing. For $m\ge4$ this follows from
$m/4-3s\lfloor m/4\rfloor\ge1-3s$. Thus $\Delta\widehat G\equiv\Delta V$
modulo valuation $>\Lambda$. For the denominator we have
\[
 v(\widehat Z-1)\ge r_*,\qquad
 v(\Delta\widehat Z)\ge\min(r_*+i,t)>1/4+s .
\]
Indeed $\widehat Z(0,0)-1$ lies in $B$ and has valuation
at least $r_*$ by the binary calculation of Section~\ref{unitminor}.
Its change gains $i$. For the linear terms use the bounds for
$\Delta U,\Delta V$, and the higher terms have valuation at
least $1/2$.

To identify $\widehat G$, write $P=1+2b$, $f=F/Z(2,1)$ in the
original array. At the zero, Euler gives
$D_2E/Z(2,1)=-f/P+O(v\ge1)$. By \eqref{minors} we get
$f=u(u+f/P)+O(v\ge1)$, whence
\[
 \widehat G=C u^2+O(v\ge1),\qquad C=\frac{\widehat Z}{1-u/P}.
\]
Since $v(u)\ge1/4$, $v(\Delta u)\ge t$ and $v(\Delta P)>1$,
the two bounds for $\widehat Z$ give $v(C-1)\ge r_*$ and
$v(\Delta C)>1/4+s$. The term $(\Delta C)(\sigma u)^2$ therefore
costs more than $\Lambda$. Also $v(\Delta(u^2))\ge2t$ and
$r_*+2t>\Lambda$. Hence $\Delta\widehat G$ agrees with
$\Delta(u^2)$, and thus with $(\Delta u)^2$, modulo valuation
$>\Lambda$. This proves \eqref{eq:I5}.

\paragraph{Extracting the coefficient of degree four.}
Set $\kappa_0=-\beta\theta/b^2$, so $v(\kappa_0)=3/4$. In varying
$V=\beta(1/b-1/X_*)$, the term from $X_*$ costs more than
$\Lambda$ by \eqref{eq:I4}. The term from $\beta$ costs at least
$1+s+v(V)$, and the terms beyond the linear one in the
reciprocal of $b$ gain at least $3/4+s/2$ over the linear term.
Thus \eqref{eq:I3} gives
\[
 \Delta V=\kappa_0(c_1\eta^2+c_2\eta^4)+O(v>\Lambda),\qquad
 v(\kappa_0 c_2\eta^4)=\Lambda .
\]
On the other hand
\[
 \Delta u=U_o\eta+U_2\eta^2+O(v>\Lambda/2).
\]
Indeed the changes of the coefficients in $B$, after restoring
the powers of $\pi$, have valuation at least
$1/4+i>3/8+s\ge\Lambda/2$. The quadratic and cubic terms from
$U_3$ have valuation at least $1/3+i/2>\Lambda/2$ and the linear
variation of $U_2$ contains a factor two. On squaring, every
mixed term has this extra factor two. Thus \eqref{eq:I5} reads
\[
 (\kappa_0 c_1-U_o^2)\eta^2+(\kappa_0 c_2-U_2^2)\eta^4=O(v>\Lambda).
\]
Choose $\eta_0$ of valuation $i/4$ and put $x_a=\eta_a/\eta_0$
for two of the lifts. The matrix with rows $(x_a^2,x_a^4)$
has unit determinant $x_1^2x_2^2(x_2^2-x_1^2)$, since the
residues are distinct and nonzero. Inverting it gives
$v((\kappa_0 c_2-U_2^2)\eta_0^4)>\Lambda$, even when $c_1=0$. As
$v(\kappa_0 c_2\eta_0^4)=\Lambda$, we conclude that
\[
                 2v(U_2)=3/4-(i-s).                         \tag{I6}\label{eq:I6}
\]

Since the terms in the expansion of $u$ have distinct valuations,
$1/4+3s'/2=v(u)\le v(U_2)<5/16$. Thus $s'<1/24$.
The choice of the uniformizer $\pi$ was arbitrary.

\paragraph{The parity criterion.}
The following lemma applies to all three types of predecessor.
When $s'=0$ the goal for the two quartets is
\[
              v(T(Y)-b)\le3/4-(i-s)-i'<1/2                 \tag{I7}\label{eq:I7}
\]
for either transition and every $Y\in E$ on the next level.
A better approximation would force $v(U_2)$ to exceed the
value in \eqref{eq:I6}. For a low predecessor we also need the
conclusion about the odd terms in the smaller field.

\begin{lemma}[Two successive extensions of degree four]\label{parity}
Suppose the current step is a deficit at $b=b_j$ and let
$D\subset B\subset E=L(b)$ be a tower with $[B:D]=[E:B]=4$.
Take a uniformizer $\pi$ of $E$ and write
$u=Z(2)/Z(2,1)=\sum_{l=0}^3 U_l$, $U_l\in\pi^l B$,
$U_o=U_1+3U_3$. Assume that the nonidentity embeddings $\tau$
of $E$ over $B$ have displacement $1/8<i'=H_E(R_j(1/2))<1/4$,
with $z=(\tau b-b)/q$ taking three distinct nonzero residues.
Write $\chi=\tau\pi/\pi-1$. In \eqref{eq:B2} and
\eqref{eq:B3} we use $a=-F/(q(1+2b)Z(2,1))$ at $b$ on all
three embeddings. Set
$\kappa=4H_E(R_j(1/4))$ and assume $0<\kappa<1/4$.
In particular $H_B(R_j(1/4))=\kappa$ by \eqref{eq:A3}, because
$i'>\kappa/4$.
Let $\rho$ be a uniformizer of $B$ and $m=N_{B/D}(\rho)$.
Suppose that for some $0<\delta<1/8$ and $q_D\in D$ we have
\[
\begin{gathered}
  1-2i'>1/2+\delta,\qquad 2v(U_2)+4i'>1+\delta,\\
  1/4-\kappa+4i'>1/2+\delta,\qquad
  v(q/q_D-1),\ v(\rho^4/m-1)>\delta .
\end{gathered}                                                \tag{I8}\label{eq:I8}
\]
If a point $Y\in E$ of the next level satisfies
$v(T(Y)-b)>1/2+\delta-i'$, then
\[
          v(U_2)>1/4+\delta/2,\qquad v(U_o)=1/2-i'.
\]
Also, in the expansion $U_0=\sum_{l=0}^3 C_l\rho^l$ over $D$
both odd terms have valuation $>1/4+\delta/2$.
\end{lemma}
\begin{proof}
Write $Y=\sum_{l=0}^3 V_l$, $V_l\in\pi^lB$, and
$V_o=V_1+3V_3$. First use the formal displacement in $E$ at
relative valuation $\kappa/4$. By \eqref{eq:F4a}, $\Delta^*b$ has
valuation $1/4$. The error $T(Y)-b$ has valuation $>1/4$,
so the increment formula gives $v(\Delta^*Y)=1/8$.
All substitutions are valid by \eqref{eq:F1}--\eqref{eq:F3}, since $H_L\ge2$
and the terms in $T$ have valuation at least $-1$.
The relative change of $\rho$ has valuation $\kappa$ with
initial monomial of degree four by \eqref{eq:F2}, since $i'>\kappa/4$.
Thus
\[
                         v(V_2)+\kappa/2\ge1/8 .
\]
Indeed, with coefficients fixed, the odd terms and the term
of index two have initial degrees one and two, respectively,
and gain $\kappa/4$ and $\kappa/2$. Changes in their coefficients
over $B$ gain at least $\kappa$. Any leading change in $V_0$
has lowest degree at least four at this precision by \eqref{eq:F3}.
Thus a fixed-coefficient contribution below $1/8$ could not
cancel.

Now take any of the three actual embeddings $\tau$ over $B$.
The error $T(Y)-b$ changes to valuation $>1/2+\delta$, so
$v(\tau Y-Y)=1/4$ and
\[
          qz\equiv(\tau Y-Y)^2\pmod{v>1/2+\delta}.
\]
Indeed the linear correction costs $3/4$, and $4Y^4$ agrees
with one to the required relative precision by the level formula.
Also $v(\tau u-u)=1/2$ by \eqref{eq:B3}. By \eqref{eq:I8} and the bound on $V_2$,
\[
   v(U_2)+2i'>1/2+\delta/2,\qquad
   v(V_2)+2i'>1/4+\delta/2 .
\]
The linear terms from these even powers have a factor two.
Consequently $v(U_o)=1/2-i'$ and $v(V_o)=1/4-i'$.
After the linear terms $U_o\chi,V_o\chi$, all higher changes
of the odd terms gain at least $i'>\delta/2$. Squaring and
putting $W=z^2+z$, we get modulo valuation $>\delta$
\[
   W^2\equiv U_o^2\chi^2/q^2,\qquad
   z\equiv V_o^2\chi^2/q,\qquad
   z\equiv C\big(az+(1+a)z^2\big),\quad C=qV_o^2/U_o^2 .     \tag{I9}\label{eq:I9}
\]
The last congruence uses \eqref{eq:B2}. Comparing on two distinct
nonzero residues of $z$ gives $a\equiv1$ at this precision,
since $C$ is a unit. Hence $v(u^2-q_D)>1/2+\delta$.

Write $U_0=\sum_{l=0}^3 C_l\rho^l$ with $C_l\in D$.
Since the summands have distinct valuations, each has valuation
at least $1/4$. By \eqref{eq:I8} the
squares of $U_1,U_3$ have valuation at least $1-2i'>1/2+\delta$.
Squaring termwise and replacing $\rho^4$ by $m$ thus gives
\[
       (C_0^2+mC_2^2-q_D)+\rho^2(C_1^2+mC_3^2)+U_2^2
                             \equiv0\pmod{v>1/2+\delta}.
\]
In units of $1/N=v(\rho)$ the three summands, when nonzero,
have valuations divisible by four, congruent to two modulo
four, and odd, respectively. The last assertion follows from
$U_2\in\pi^2 B$ and $v(\pi)=1/(4N)$, where $1/N=v(\rho)$.
Only the valuation of $U_2^2$ is used here. No membership
of $U_2^2$ in $B$ is required. Moreover the two terms
inside $C_1^2+mC_3^2$ have distinct valuations when nonzero.
Indeed their valuations in the same units are respectively
zero and four modulo eight. Thus cancellation at or below
the cutoff is impossible, first among the three summands
and then within the middle one.
This gives the asserted strict bounds.
\end{proof}

\paragraph{Excluding approximation after a high step.}
For $s'=0$ apply Lemma~\ref{parity} with
\[
        \kappa=4H_E(R_j(1/4))=i-s,\qquad
        \delta=1/4+s-i.
\]
By \eqref{eq:I1}, $1/8<\kappa<1/4$, so $0<\delta<1/8$.
The three numerical tests in \eqref{eq:I8} reduce to
$1-2i'>1/2+\delta$ and $4i'>1/2$ by \eqref{eq:I6}.
These follow from $1/8<i'\le1/6$.
Each conjugate of $\rho$ over $D$ agrees with it to relative
valuation at least $i>\delta$, giving the norm condition.
Expand $\beta$ in powers of $\rho$ over $D$ and call the
constant term $\beta_0$. The nonconstant terms have valuation
at least $S-2i>0$, since a smaller leading change in \eqref{eq:L3}
could not cancel on three distinct initial shifts. Thus
$q_D=1/\beta_0$ works by the level formula for $\beta$.
If $v(T(Y)-b)>1/2+\delta-i'$, the lemma forces
$2v(U_2)>1/2+\delta=3/4-(i-s)$, contradicting \eqref{eq:I6}.
This proves \eqref{eq:I7}, since $(i-s)+i'>1/4$.

\subsection{Recovery to a low step with small displacement}\label{small-low}

We sharpen the case of four conjugates and $0<d<1/2$
in the recovery argument. Write $B=L(\beta)$ for the
preceding deficit field and $E=L(b)$ for the present one,
$i=H_B(R_{1/4})$, $r=i_c$, $n=i_n$, $S=r+n$, and
$\epsilon=1/2-d$. Suppose
\[
                         H_E(R_{1/2})\le 1/6 .
\]
Then
\[
       0<\epsilon<1/24,\quad 1/12<r<n\le1/6,
       \qquad n-r=2\epsilon.                                \tag{L7}\label{eq:L7}
\]
Every active child of $b$ has defect $1/2$ and the same
three residual directions at the preceding threshold.
Indeed $v(T(b)-\beta)\ge1/2$, and the change of this
difference has valuation strictly greater than $1/2$.
Thus all three nonzero directions are realized on the
closed child disk. A low child has only two simple
residual roots there, and a strictly high child only one.
The ratio $F_i/(qZ_i(2,1))$ has residue one on both
child disks by the preceding deficit and \eqref{eq:T}.
We take $\beta$ on the zero-residue side. Both active
child fields are the same by the stabilizer description.

By \eqref{eq:L4}, $n\le1/6$, $S>1/4$, and $r>1/12$.
The cross cannot be central. In fact
$\Psi_b(H_E(R_s))=s$ on $1/4\le s\le1/2$, by the
formal displacement lemma and $v(t_j-b)\ge1/2$.
Thus the slopes of $H_E(R_s)$ in $s$ are at most one.
As $n-r>1/2-s_c$ and $H_E(R_{1/2})\ge n$, we have
$H_E(R_{s_c})>r$.

If no cancellation occurs in \eqref{eq:L3} for $b$ at the cross,
both valuations at $n$ have increased by at least $n-r$,
forcing the nearest gap to have valuation at least
$s_c+n-r>1/2$, which is impossible. Hence
\[
             h_o(b)=h+r,\qquad S=1/2-h .
\]
The preceding approximation bounds give
\[
   S\ge 3i/2\quad(i>1/6),\qquad
   S>1/4\quad(i\le1/6).
                                                               \tag{L8}\label{eq:L8}
\]
For the first inequality use $v(T(Y)-\beta)\le1-3i$
with $Y\in B$ attaining $v(b-Y)=h$. If $h>1/2-3i/2$,
the increment formula gives valuation $>1-3i$,
a contradiction. It follows that
\[
                         S-i/2>1/6.                           \tag{L9}\label{eq:L9}
\]

Put $k=h_2(w)$ and $l=h_o(w)$ in \eqref{eq:L3}. We use one consequence
of the simultaneous comparison for the two active children.
There cannot be a number $\lambda$ satisfying
\[
  \frac{11}{48}<\lambda=k+i/2<\min(3/8,d),\qquad
  \lambda<d/2+i,\qquad d>1/3,\qquad l\ge k+r.              \tag{L10}\label{eq:L10}
\]
To prove this, take the three lifts $\sigma$
of the preceding deficit as in the proof of \eqref{eq:I2}, with $\rho$ a
uniformizer of $B$, $\pi$ a uniformizer of $E$,
$\eta=\sigma\pi/\pi-1$ and $\psi=\sigma\rho/\rho-1$.
We have $v(\eta)=i/4$ by truncation since $r>1/12>i/4$.
Put $z_0=\Delta\beta/q$, $W_0=z_0^2+z_0$.
The change of $w$ comes from the even term of index
two and has valuation $\lambda$. With
$\nu=\max(2\lambda,1/4+\lambda)$, we claim
\[
       (\Delta w)^2\equiv c_0 W_0\pmod{v>\nu},
       \qquad v(c_0)=2\lambda,                               \tag{L11}\label{eq:L11}
\]
where $c_0$ is independent of the lift. For $\lambda\ge1/4$
the leading-form argument of \eqref{eq:I2} suffices, since all
three displacements over $B$ exceed $i/4$. For $\lambda<1/4$ the
additional relative precision required is
$g=1/4-\lambda<1/48$. The squared changes of the constant
and odd terms are negligible since $d/2+i>1/6+1/8$ and
$l+i/4-\lambda\ge r-i/4>1/48$. The coefficient changes
in the term of index two cost at least $k+i$.
Also $\eta^4$ agrees with a fixed multiple of $\psi$
through relative precision $g$. Indeed every factor
of the minimal polynomial of $\pi$ over $B$ at $\sigma\pi$
agrees with $\pi\eta$ to relative valuation
$\ge r-i/4>1/48$. On subtracting its conjugate polynomial,
the constant term has valuation $4v(\pi)+i$.
For each other coefficient of index $a=1,2,3$ its
valuation exceeds $(4-a)v(\pi)$ by at least $r$. To see this, expand the elementary symmetric functions of the conjugates,
which agree with $\pi$ to relative valuation $r$, and
use the evenness of $\binom4a$. Their changes are
therefore negligible. We take $\rho=N_{E/B}(\pi)$.

Finally $\psi$ agrees with a fixed multiple of $W_0$
through this precision by \eqref{eq:B3} and the odd term of $u_\beta$.
For $i\ge1/7$ the even term in $u_\beta$ changes to
relative precision at least $2i-1/4>1/48$. If $i<1/7$,
use the ordinary high-step estimate \eqref{eq:T3} at the
\emph{preceding} level. Its proof uses only \eqref{eq:T1} and
integration. Since $5/32>1/7$, that step must itself have
followed a deficit with displacement $j_0>1/8$. In this case \eqref{eq:I6} at that preceding
step gives even-term valuation $3/8-j_0/2$. Its change
gains at least $2i-1/8-j_0/2>1/24$ relative to $1/2$.
Indeed use $i>1/8$ if $j_0\le1/6$. For $j_0>1/6$
use $i\ge3j_0/4$, as follows. At the full deficit the leading change of
$\beta$ is proportional to the square of the relative
uniformizer change by \eqref{eq:B1}. Comparing the linear and
quadratic terms in \eqref{eq:L3} on three distinct initial forms
gives $h_2(\beta)=1/2-2i$ and $h_o(\beta)>1/2-i$,
now over the preceding disk field. Its constant term
therefore approximates $\beta$ to valuation $1/2-2i$.
The bound \eqref{eq:B4} from that earlier deficit gives
$1-4i\le1-3j_0$.
This proves \eqref{eq:L11}.

Use in \eqref{eq:2} both canonical children at $T=T(b)$ with
denominators $A F_i$ as in the simultaneous comparison.
Write $G$ for the resulting $F-tE$ and $Z$ for the
$(2,1)$ coordinate. We have
\[
                \Delta G\equiv c_1 W_0\pmod{v>\nu},
                     \qquad v(c_1)=2\lambda.                  \tag{L12}\label{eq:L12}
\]
Indeed in this normalization $G/Z$ equals
$w^2/(1-w/P)$ modulo valuation at least one by Pl\"ucker and
Euler at the actual zero, including the canonical replacement
errors. Its change is $(\Delta w)^2$ to the indicated precision
since $d+\lambda>\nu$.
The two empty inputs change with valuation at least $\lambda$. Apply the invertible difference matrix in those inputs
for $G/Z,Z(2)/Z$, using $v(\Delta w)=\lambda$.
It remains invertible on dividing by $Z$, since both
numerators vanish in reduction. Changes in all nonempty
inputs have valuation at least $1/2$ by \eqref{eq:T} and the
relative change of each child $F_i$, of valuation $\ge1/2$.
Thus also $v(\Delta Z)\ge\lambda$, proving \eqref{eq:L12}.

Put $z=\Delta T/q$, $W=z^2+z$. We have
$v(z-z_0)\ge d/2$ by \eqref{eq:L} and the zero approximation
on the zero-residue side. Use the names in \eqref{eq:P1}--\eqref{eq:P10}
locally for the two children, their sizes and their coordinates.
Suppose first $\lambda\ge1/4$. We may repeat that comparison
through precision $p_0=2\lambda-1/2<1/4$ after division by $q$.
In \eqref{eq:P1} the left side is now $\Delta G$, and the term
$\Delta A/A$ is negligible. The change of each ratio
$m_i$ has valuation at least $\lambda>p_0$, as just shown,
so every error in \eqref{eq:P1}, \eqref{eq:P5} and \eqref{eq:P7} from multiplying
$\Delta m_i$ by a term of valuation at least $1/2$
is negligible. As in \eqref{eq:P8}, $D$ is integral since
$v(\Delta G)\ge1/2$.

We record the change in the coefficient calculation because
the parent now has smaller defect. Put $u=m_b$ temporarily.
The two $m_i$ differ from their binary values by terms of
valuation at least $d/2$. The unvaried expression for $G$
gives $v(m_b+m_c-1)\ge1/4$. Thus at precision $p_0<1/4$
we may put $m_c=1+u$ and $c_i=c$. Expanding \eqref{eq:P4}
and \eqref{eq:P6} as in the proof of \eqref{eq:P10}, the five sums
after division by $q$, modulo valuation $>p_0$, are
\[
\begin{aligned}
 \sum_i L_i/q &\equiv l+Nu, &
 \sum_i r_i/q &\equiv Dc,\\
 \sum_i B_i/q &\equiv l+Nu+N+Dc, &
 \sum_i C_i/q &\equiv0,\\
 \sum_i D_i/q &\equiv
 D^2c^2+Dc+c(1+l)+cNu+\sum_i c_i m_i\delta_i.
\end{aligned}
\]
Here \eqref{eq:P7} gives $W+cz^4\equiv0$ at this precision
since $v(\Delta m_i)>p_0$. This kills the correction
$Nu(W+cz^4)$, and the $\delta_i$ terms cancel as in
\eqref{eq:P10}. Consequently
\[
 \Delta G/q\equiv J(1+J)W/c+Jz^2\pmod{v>p_0},
 \qquad J=N+c(D+1)+\mathcal R .
\]
Comparing with \eqref{eq:L12} first forces $v(J)\ge p_0$. Otherwise compare at $v(J)$, using independence
of $W$ and $z^2$ on two distinct nonzero residues.
At precision $p_0$ the same comparison, using
$W\equiv W_0$ in the residue field, forces
$v(J)>p_0$ and contradicts \eqref{eq:L12}.

Finally suppose $\lambda<1/4$. The same calculation reduces to
\[
 \Delta G\equiv (r_b+r_c)z^2+
                      (1/a_b+1/a_c)z^4\pmod{v>\nu}.
\]
Let $s=v(w_b-w_c)>1/4$ for the child two-box ratios.
For $s<1/2$ the displayed coefficients have valuations
$s$ and $2s-1/2$, respectively, by \eqref{eq:P4}.
For $s\ge1/2$ both are negligible. Hence
$s=1/4+\lambda=\nu$ by \eqref{eq:L12}. But $z^4$ is a fixed
multiple of $W_0$ through relative precision
$\nu-2\lambda$ by \eqref{eq:B2} and $v(z-z_0)\ge d/2$.
Comparing \eqref{eq:L12} with the last display forces
the coefficient of $z^2$ to have valuation strictly greater
than $\nu$, again a contradiction. This excludes \eqref{eq:L10}.

Return to the notation of \eqref{eq:L10}. Suppose $d\le11/24$.
Then $n-r<1/12\le1-2d$. If $l+r\le k+2r$, the odd term
dominates at $n$, so $1-d=l+n\le d+n-r$, impossible.
Thus $d=k+2r$ and $l>k+r$. Since $k\ge d/2$,
$d\ge4r>1/3$. Set $\lambda=k+i/2=d-2r+i/2$.
We have
\[
 \lambda\ge d/2+i/2>11/48,\qquad
 \lambda\le d-2S+1/3+i/2<3/8
\]
by $S>1/4$ and \eqref{eq:L9}. Also $2r>i/2$ and
$d/2<2r+i/2$ since $d/2\le11/48$,
$2r>1/6$ and $i/2>1/16$. Thus \eqref{eq:L10} applies, a
contradiction. We have shown $\epsilon<1/24$.

If $k+S\le1-d$, then $l\ge k+r$, since otherwise
$1-d=l+n<k+S$. In this case
\[
  11/48<d/2+i/2\le\lambda=k+i/2
       \le 1-d-S+i/2 < 3/8
\]
by \eqref{eq:L9} and $d>11/24$. Also $\lambda<d$ and
$\lambda<d/2+i$, the latter since
$3d/2+S+i/2>11/16+1/4+1/16=1$.
Again this contradicts \eqref{eq:L10}. Thus $k+S>1-d$.
The nearest change must come from the odd term since
$k+2n>k+S$. We have $l+n=1-d<k+S$,
so the odd term dominates at the cross as well.
Subtracting $l+r=d$ gives $n-r=1-2d=2\epsilon$,
as claimed in \eqref{eq:L7}.

\subsection{A low predecessor with two displacements}\label{low-prev}
Let $B=L(\beta)$ be the field at the preceding step and $D$ its
subfield under the stabilizer of the last four roots (a regular
cross followed by a nearest gap). Assume these four are conjugate,
and put $i=I_B(\sigma_n)$ at the nearest embedding and
$r=I_B(\sigma_c)$ at each cross embedding. Suppose
\[
 d_\beta=1/2-\epsilon,\quad 0<\epsilon<1/24,\qquad
 1/8+\epsilon<i\le 1/6,\qquad r=i-2\epsilon .
                                                               \tag{P19}\label{eq:P19}
\]
The preceding step ends with $Q=2M$ immediately after its
nearest event, where $M=e/e_j$ at the current step. Suppose
$b=b_j$ has $d_b=1/2$, $E=L(b)$ and the current step has a
four-direction deficit. Put $R_0=R_j(1/4)$ and $R_1=R_j(1/2)$.
Thus $H_B(R_0)=i$. We assume the hypotheses on the grandchildren
in Comparison~\ref{below}. We also require $2(i+r)-J\ge1/3$,
where $J$ is the value of $H_D$ at the entrance to the four-root
cell of $\beta$. We detail the two sources of this inequality
at \eqref{eq:P24} and verify its use in Section~\ref{endproof}.

First expand $\beta=\sum_{l=0}^3 B_l$ over $D$, with
$B_l\in D\rho^l$ for any uniformizer $\rho$ of $B$. Write
$B_o=B_1+3B_3$. There is cancellation at the cross in \eqref{eq:L3}.
Otherwise both terms would gain at least $i-r=2\epsilon$
at the nearest embedding, whereas the gap valuation increases
by only $\epsilon/2$. Thus $v(B_o)=v(B_2)+r$, and the odd
term dominates at the nearest shift. Consequently
\[
         v(B_o)=1/2-i,\qquad v(B_2)=1/2-i-r .
\]
This argument covers both ways of reaching \eqref{eq:P19}.

Both children at $b$ have the same defect $1/2-\epsilon$.
Indeed the cross of $\beta$ forces a gap $1/2-\epsilon/2$
at the other child by the common parameter and the lifts of
$\sigma_c$. Here $a=1/2-\epsilon>11/24$ is above $\delta/2$ for
either child, so \eqref{eq:E3} forces a regular cross at exactly
this defect. A strictly high child is excluded already
by the nearest displacement at the preceding event. The two
child fields therefore coincide with $B$ by the disk stabilizer
identity. We have $[E:B]=4$ by the open-cell count and
centrality, with uniformizer displacement $i'=H_E(R_1)$
on all three nonidentity embeddings. There are no events
between $R_0$ and $R_1$, and $Q=2M$ throughout, by the
incoming and outgoing bounds and \eqref{eq:A4}. Consequently
\[
       H_E(R_0)=i/4,\qquad i'=1/8+i/4.
\]
We claim that no point $Y\in E$ of the next level can satisfy
$v(T(Y)-b)\ge1/2$.

Take the independent solution $X_*,T_*\in B$ of Lemma~\ref{approx2}.
With $u=Z(2)/Z(2,1)$ at $b$ we obtain
\[
               b-X_*=u^2/Q_0+O(v\ge1/4),\qquad Q_0=1/\beta .
                                                               \tag{P20}\label{eq:P20}
\]
To verify this, put $Y_0=1/(bQ_0)$, $Y_*=1/(X_*Q_0)$.
Expand $G$ at the actual point in $(T'-T(b))/Q_0$ and
$Y'-Y_0$ with fixed denominators $Q_0F_i(T(b))$.
All coefficients are integral since the two child defects
are below $1/2$. The increments to the solution have valuations
at least $1/4$ and $1/2$. By \eqref{eq:D} the first linear coefficient
costs at least $1/2$. Modulo valuation $\ge1/4$ the second is one,
and the pure quadratic in the first variable vanishes by
\eqref{eq:6}. Indeed the binary values have precision $1/4$ by
\eqref{eq:L}, the empty inputs have common increment $U+U^2$
through degree two to that precision, and two-box and higher
inputs vanish there. The same calculation gives $Z(2,1)=1$
modulo valuation $\ge1/4$ at the center. Consequently
$Y_0-Y_*\equiv G\equiv u^2$ modulo valuation $\ge3/4$,
by Pl\"ucker and Euler at the zero. The canonical replacement
errors have valuation $>1$. Since $Y_0,Y_*$ agree with one
to valuation at least $1/4$, taking reciprocals proves \eqref{eq:P20}.

Use the notation of Lemma~\ref{parity} for $E/B$.
Here
\[
                \kappa=i,\qquad \delta=1/4-i+\epsilon.
\]
We have $0<\delta<1/8<i'$, so a point $Y$ as above satisfies
$v(T(Y)-b)>1/2+\delta-i'$. The first inequality of \eqref{eq:I8}
holds since $\epsilon<i/2$ and $i'=1/8+i/4$.
The next two follow from $v(U_2)\ge1/4$ and $\delta<i$.
As $v(\beta-B_0)=1/2-i-r>0$, we take $q_D=1/B_0$.

For the norm condition, the three nonidentity displacements
of $B/D$ are $r,r,i$. Put $M_\rho$ for the minimal polynomial
of $\rho$ over $D$. We have
$v(M_\rho'(\rho)/\rho^3)=2r+i$ by factorization. The terms
of this derivative divided by $\rho^3$ have distinct valuations
modulo the value group of $D$, so its cubic-coefficient term
gives $v(\operatorname{Tr}_{B/D}(\rho)/\rho)\ge2r+i$.
Thus in $m/\rho^4=\prod_{\sigma:B/D}(1+\psi_\sigma)$,
where $\psi_\sigma=\sigma\rho/\rho-1$, the sum of the
$\psi_\sigma$ has valuation at least $2r$, as do all higher
terms. This suffices since $2r>\delta$ by \eqref{eq:P19}.

The conclusion of Lemma~\ref{parity} is therefore
\[
                   v(U_2)>3/8-i/2+\epsilon/2,                \tag{P21}\label{eq:P21}
\]
and every odd term of $U_0$ over $D$ has valuation
$>1/4+\delta/2>1/4+\epsilon/2$.
We also have $v(U_o)=1/2-i'=3/8-i/4$ by the calculation
leading to \eqref{eq:I9}.

We now compare the two embeddings of $B$ by a single formal
calculation. We will show that for $\sigma=\sigma_c,\sigma_n$
one has
\[
 v(\sigma X_*-X_*)=1/4-\epsilon+I_B(\sigma)-r .              \tag{P22}\label{eq:P22}
\]
It suffices to show that the variation of $X_*$ in the
$B$-uniformizer $\rho$ at relative valuation $r$ satisfies
\[
    \Psi_{X_*}(r)=1/4-\epsilon,\qquad
    \text{its normalized reduction is linear}.                \tag{P23}\label{eq:P23}
\]
Indeed the linear term then strictly dominates at $r$ and
continues to do so at $i>r$. The argument from here on uses
only \eqref{eq:P20}, \eqref{eq:P21}, the bound just proved on the odd terms of
$U_0$, and $v(U_o)=3/8-i/4$, $v(u)\ge1/4$ for the minor.

Write $S=i+r$ and let $J$ be $H_D$ at the entrance to the
four-root cell of $\beta$, at parameter $s_{\rm prev}=1/4+A/2$
in its own band, with $A$ defined as in Proposition~\ref{assertions}
at the preceding step.
By \eqref{eq:P19} we have $1/4<S\le1/3$. We use
\[
                        2S-J\ge1/3.                          \tag{P24}\label{eq:P24}
\]
If the step producing $\beta$ followed a deficit, this follows
from $S\ge\max(1/4,3J/2)$ by \eqref{eq:L8}. Otherwise $H_D'=Q$ after
the entrance and $Q\ge2M_{\rm prev}$ through the nearest event
from the left, since the cross was not central. This gives
$2S-J\ge1/2-A$, using $H_D(R_0)=2S$ by truncation.

Since $J/4\le1/12<r$, the value of $H_B$ at the entrance
is $J/4$ by \eqref{eq:A3}. At this radius the formal change of $\beta$
has valuation at least $1/4$ by \eqref{eq:F4a}. Hence so does that of
its constant coefficient $B_0$ over $D$. Indeed, in the
$B$-uniformizer any leading change from $D$ has lowest degree
at least four by \eqref{eq:F2}, since $J/4<r$. In the nonconstant
terms $B_l$, changes of coefficients from $D$ gain at least
$J$, whereas with coefficients fixed the least terms have
degree one or two and gain only $J/4$ or $J/2$. They cannot
cancel a smaller leading change of $B_0$.

Choose $R_\times$ by $H_B(R_\times)=r$. This lies strictly
between the entrance and $R_0$. At $R_\times$ we have by \eqref{eq:A3}
\[
        H_D=4r,\qquad H_E=r/4,
\]
since the three nonidentity displacements over $B$ exceed
$r/4$. Throughout these calculations $H_L\ge2$, so the
substitution errors in \eqref{eq:F1}--\eqref{eq:F3} are harmless, even for
$T(b)$ whose individual terms have valuation at least $-1$.
By \eqref{eq:F3} and the lower slope bound one in the $D$-uniformizer,
the formal change of $B_0$ at $R_\times$ has valuation at least
\[
       1/4+4r-J\ \ge\ 7/12-4\epsilon\ >\ 1/2-2\epsilon .
\]
Indeed if the formal variation at the entrance is below
the substitution error bound, apply \eqref{eq:F3} there. Otherwise
$\Psi_{B_0}(J)$ is already at least that bound by \eqref{eq:F1}
and the nonconstant substitution in the proof of \eqref{eq:F3}.
The required lower bound is automatic for $B_0\in L$. The changes
of coefficients over $D$ in the other terms $B_l$, after
restoring the powers of $\rho$, cost at least
$1/2-S+4r>1/2-2\epsilon$.

Compute in $E$ with formal variable $\eta$ of valuation $r/4$.
Put $\psi=\Delta^*\rho/\rho$. By \eqref{eq:F2} its valuation is $r$
and its initial polynomial is a monomial of degree four.
Consequently
\[
 \Delta^*\beta\equiv B_o\psi+B_2\psi^2\pmod{v>1/2-2\epsilon}.
\]
Both terms have valuation exactly $1/2-2\epsilon$, by the
values of $B_o,B_2$ proved after \eqref{eq:P19}. Thus the initial
polynomial has precisely degrees four and eight. Since
$v(T(b)-\beta)\ge3/4$ by the zero-residue choice, the
increment formula gives $v(\Delta^* b)=1/4-\epsilon$.
Its initial polynomial has precisely degrees two and four,
because its square, up to a unit, is the initial polynomial
of $\Delta^*\beta$.

At this same radius $\Delta^*u$ has valuation
$3/8-\epsilon/2$ and leading term $U_o\eta$. Indeed the
odd terms of $U_0$ over $D$ change to valuation strictly
greater than $1/4+\epsilon/2+r>3/8-\epsilon/2$.
Its even terms cost at least $1/4+2r$, and changes of
their coefficients over $D$ gain at least $4r$.
The term $U_2$ costs at least $v(U_2)+r/2>3/8-\epsilon/2$
by \eqref{eq:P21}, and changes of coefficients over $B$ gain at least
$r$. This leaves exactly the stated linear term.

The relative change of $Q_0$ has valuation $1-2\epsilon$.
It follows that at valuation $1/4-\epsilon$ the change of
$u^2/Q_0$ has only degree two. In \eqref{eq:P20} the error has
valuation at least $1/4$, so $\Delta^*X_*$ has valuation
$1/4-\epsilon$ with nonzero degree-four term and no higher
degrees in its initial polynomial. But $X_*\in B$, so by
\eqref{eq:F2}--\eqref{eq:F3} this polynomial is obtained by substituting the
degree-four initial monomial of $\psi$ in the normalized
variation in the $B$-uniformizer. This proves \eqref{eq:P23}, hence
\eqref{eq:P22}.

The two valuations in \eqref{eq:P22} are $1/4-\epsilon$ and
$1/4+\epsilon$. For $A=1/X_*$ this gives precisely \eqref{eq:P11}.
Also $v(T_*-\beta)\ge3/4$, so the two valuations of
$\Delta T_*/q$ are $-\epsilon/2$ and zero, respectively.
Both uniformizer displacements in $B$ exceed $1/12$.
Comparison~\ref{below} therefore gives a
contradiction, proving the asserted exclusion of $Y$.

\paragraph{A strict quartet after the same low step.}
In the setting of \eqref{eq:P19}, suppose instead that the current
step has a full central strict quartet at valuation $1/2+s'$,
with $d_b=1/2+3s'$, $v(t_j-b)>1/2+s'$ and common
relative displacement $i'=1/8+i/4+s'$.
Then $s'<1/24$. Otherwise $v(u)\ge5/16$ and
$v(U_o)=1/2+s'-i'=3/8-i/4$ by the odd-term calculation
at the strict quartet. The estimate \eqref{eq:P21} and the bound
on the odd terms of $U_0$ over $D$ hold automatically since
$5/16>3/8-(i+r)/4$ and $5/16>1/4+\epsilon/2$.
Formula \eqref{eq:P20} used only $d_b\ge1/2$ at the current zero.
The argument proving \eqref{eq:P22}--\eqref{eq:P24} therefore applies without
any assumption on $Y$, since still $i'>r/4$.
The same contradiction proves the bound.

\subsection{Proof of Proposition~\ref{assertions}}\label{endproof}
We prove all four assertions simultaneously by induction
on $j$. For a strict quartet, the assertion at its actual gap
is conditional on the stronger approximation stated in
Proposition~\ref{assertions}. We check this condition whenever
the next interval requires it. Write $M=e/e_j$ at the current step, and let
$\beta=b_{j-1}$, $B=L(\beta)$, $b=b_j$, $E=L(b)$.
Use $A=\delta/3$ as in \eqref{eq:E1}--\eqref{eq:E5}, and set
\[
             s_A=1/4+A/2,\qquad R_A^*=R_j(s_A).
\]
Let $D$ now be the field of the stabilizer of the open disk
$v(b'-b)>s_A$. For $A=0$ we have $D=B$.
Indeed the chosen child is active and has defect $\le1/2$.
The difference $T(b)-\beta$ has valuation at least $1/2$,
so its change has strictly higher valuation. There is only
one child zero at distance of valuation strictly greater
than $1/2$ from $\beta$, counting $\beta$ itself. The
transition formula thus gives the equality of stabilizers.
The same observation applies to all active children of
defect $\le1/2$ in this case.

\paragraph{Entrance to an ordinary step.}
We start with the bounds at level one following \eqref{eq:A8}.
In particular this level has no small-area case. At level two
the defect is below $1/2$ by the same initialization. For
$j\ge2$, assume all preceding assertions through level $j-1$.
First suppose the preceding step did not end in a deficit.
For $A=0$ the induction gives
\[
       J:= H_D(R_A^*)>1/8+A,\qquad Q(R_A^*+)\ge2M.          \tag{T1}\label{eq:T1}
\]
For $A>0$ the preceding step is strict. Its assertion
at $R_j(1/4)$ gives \eqref{eq:C1}, since $M_{j-1}=2M$ and there
is no shift of that child at valuation $1/2$.
By \eqref{eq:C2}--\eqref{eq:C5} the only possible event up to $A$ comes
from the preceding quartet at $A$. At this event there
are at most four directions, and the comparison \eqref{eq:B1}
excludes the fall from $4M$ to $M$. This proves the
ratio bound in \eqref{eq:T1} even with an inactive child or with
unequal excesses.

When $d>\delta$, we also have the area bound in \eqref{eq:T1}.
Indeed if there is a conjugate gap at $a=A$, \eqref{eq:E5} gives
$D=B$ and $v(t_{j-1}-\beta)>1/2+A$. By \eqref{eq:F5} for the
preceding step,
\[
              J=H_B(R_j(1/4))+A>1/8+A .
\]
The conditions for \eqref{eq:F5} hold because \eqref{eq:C1}--\eqref{eq:C5} gave
$Q\ge4M$ on the initial open interval. If there is no
such gap, \eqref{eq:E5} and the exclusion just before it show
that $D=P$, the original open-cell field. In this case
$J>1/2+2A$ and the outgoing ratio is still at least $4M$.
In the range $A>0$, $d\le\delta$ we use \eqref{eq:E7} directly.

In either case $D_D(R)=1$ to the right of $R_A^*$, so
$H_D'=Q$ there. This follows at the entrance from \eqref{eq:A8}
and persists by monotonicity of the central groups.

\paragraph{Low steps.}
If $d<1/2$ and there is no preceding deficit, the
one-drop argument \eqref{eq:E7}--\eqref{eq:E10} gives $Q(R_{1/2}+)\ge M$.
For $d=0$ and $A=0$ there are at most two conjugates
over $D$ and no event before the endpoint, hence
$H_E(R_{1/2})>1/4$. For $A>0$, $d\le\delta$ we proved
$H_E(R_{1/2})>1/6$. For $\delta<d<1/2$, the ordinary
low-step estimate gives either $H_E(R_{1/2})>1/6$
or \eqref{eq:L7} with four conjugates over $D$. In that case
$H_E(R_{1/2})\ge n>1/8$ by \eqref{eq:L7} and $S=r+n>1/4$.
Here $n$ denotes the nearest displacement, as in \eqref{eq:L7}.
To see $S>1/4$ directly in this ordinary case, use
$r>1/8$ from the estimate at the cross.

After a preceding deficit, the induction assertion excluding
an approximation gives \eqref{eq:L1}. The choice of the child forces
$A=0$. The two- and four-conjugate cases of \eqref{eq:L1}--\eqref{eq:L4}
give $H_E(R_{1/2})>1/8$ and $Q(R_{1/2}+)\ge M$.
If $H_E(R_{1/2})\le1/6$, the proof of \eqref{eq:L7}--\eqref{eq:L12}
applies. To check its use of \eqref{eq:I6} when the preceding deficit
has displacement $i<1/7$, observe that an ordinary high
step has area $>5/32$ at $1/2$, as proved just below.
Thus this particular preceding deficit itself came after
a deficit. Thus part~4 of the induction hypothesis at level $j-1$
supplies precisely the required instance of \eqref{eq:I6}. The bound $i\ge3j_0/4$ used there for
$j_0>1/6$ also follows directly from \eqref{eq:B4}. In the notation
of \eqref{eq:L5}, the approximation by the constant term has
valuation at least $1/2-2i$, giving a transition error
of valuation at least $1-4i$.

In both low cases with small area, $n-r=2\epsilon$ and
$S>1/4$, so $n>1/8+\epsilon$. By \eqref{eq:F4a} no cross can
be central, since $n-r>1/2-s_c$. Thus an outgoing
ratio $M$ requires a nearest event. In the case after
a deficit use also the rise to at least $2M$ before
the endpoint proved using \eqref{eq:L2}. For the remainder of this
low-step argument assume the outgoing ratio is $M$.
The nearest event then gives
$H_E(R_{1/2})=n$ and $H_D(R_{1/2})=2S$, giving \eqref{eq:P19}.
The inequalities used in \eqref{eq:P24} follow by \eqref{eq:L8} in the
recovery case and by integrating $Q\ge2M$ from $R_A^*$
in the ordinary case. In the latter case necessarily
\[
      Q(R_A^*+)=2M,\qquad J\le1/6+A.                       \tag{T2}\label{eq:T2}
\]
Indeed there is no fall until the nearest event, which
loses at most a factor two, and
$J+(1/2-A)\le 2S\le2/3$. At level two $J\ge1$, so
this low outcome with small area cannot occur before
level three.

Here the two children are active since $d>0$. With
$A=0$ their defects are at most $1/2$. With $A>0$,
\eqref{eq:T2} forces an inherited event at $A$, so \eqref{eq:E5} gives
two equal excesses. By \eqref{eq:T2} and the small-area assertion
at that preceding strict event we have $A<1/24$.
This bounds both defects by $5/8$ as claimed.

\paragraph{High steps and the propagation of the bounds.}
Suppose $d=1/2+3s'$, $0\le s'<1/12$. For the ordinary
step, $d>\delta$ and \eqref{eq:T1} applies. All the conjugates
over $D$ are in the closed $q$-disk since there is
no intervening gap by \eqref{eq:E1}--\eqref{eq:E5}. Conversely all conjugates
in that closed disk lie over $D$. Thus $[E:D]\le4$ and
$Q\ge2M$ until $R_{1/2}$ from the left. Integration gives
\[
      H_D(R_{1/2})\ge J+1/2-A>5/8,\qquad
      H_E(R_{1/2})>5/32 .                                   \tag{T3}\label{eq:T3}
\]
In particular, if $H_E(R_{1/2})\le1/6$, \eqref{eq:T2} must hold
here too. In fact $H_D(R_{1/2})\le2/3$, and a ratio
at least $4M$ throughout would by itself contribute
$1-2A>2/3$. For a step following a deficit the
four-conjugate argument \eqref{eq:L5}--\eqref{eq:L6} gives the required
bounds $H_D(R_{1/2})>1/2$, $H_E(R_{1/2})>1/8$
and $Q(R_{1/2}-)\ge2M$.

If $s'=0$, any event at $R_{1/2}$ has four directions
by the exclusion of a final orbit of size two following
\eqref{eq:F7}. The central orbit on $b$ is trivial just after this
threshold by \eqref{eq:A8}. The only possible fall below $M$ is a
deficit. If $s'>0$, the asserted ratio at any inherited
event is the strict comparison \eqref{eq:B1}, which needs only
the agreement of initial forms proved after \eqref{eq:C5} and the lower bound $H_E(R_{1/2})>1/8$.
For precision, when $v(t_j-b)>1/2+s'$ there is no event
in $1/2<s<1/2+s'$ by \eqref{eq:A8} and the gap formula.
Then \eqref{eq:F5} applies and
\[
 i'=H_E(R_{1/2+s'})=H_E(R_{1/2})+s',\qquad
 H_D(R_{1/2+s'})>1/2+2s' .
\]
The orbit is trivial immediately after $R_{1/2+s'}$.
Consequently there are four central directions by \eqref{eq:F5}
and the orbit exclusion. In this strict case \eqref{eq:F8} gives
$Q(R_{1/2}-)=2M$ as well.

For a full high event at $s'=0$ the common displacement
$i'$ lies strictly between $1/8$ and $1/4$ and has odd
numerator in the value group of $E$. Indeed the argument
using the odd term of $u$ following \eqref{eq:B3} uses only that
the event has four directions. If the event gives a
deficit and $i'>1/6$, \eqref{eq:B4} supplies both desired
approximation bounds. We are left to treat
\[
 \begin{gathered}
 s'=0,\quad \text{a deficit with }i'\le1/6,
 \qquad\text{or}\\
 s'>0,\quad v(t_j-b)>1/2+s',\quad i'\le1/6+s'.
 \end{gathered}                                             \tag{T4}\label{eq:T4}
\]
In the latter case our task is to prove $s'<1/24$.
In both cases $H_E(R_{1/2})\le1/6$, so that either we
follow a deficit or \eqref{eq:T2} holds.

We give the exhaustive alternatives at the preceding step.
If we follow a deficit we have a full preceding event at
defect $1/2$ with $1/8<i<1/4$. Otherwise \eqref{eq:T2} applies.
For $A>0$ this requires a gap at $A$ by the entrance
argument. Hence the preceding strict quartet had the
precision of \eqref{eq:E5} and displacement $i=J\le1/6+A$.
The outgoing ratio there was $2M=M_{j-1}$. Thus by
induction $A<1/24$ and there were four central directions.
For $A=0$ we have $i=J\le1/6$ and the preceding ratio
was $M_{j-1}$. The preceding step either was low,
in which case \eqref{eq:P19} holds, or gave a full borderline
event. Indeed for a high preceding step the ratio
had to fall at the endpoint. The initialization at
level one excludes that level from these alternatives.

\paragraph{Preceding high step.}
Take $s=A$ in Section~\ref{border-prev}. If $A=0$ there are
four central directions on $\beta$ with $Q(R_j(1/4)-)\ge4M$.
If $A>0$, equality of the two defects and the stabilizer
identity follow from \eqref{eq:E5}. In this case \eqref{eq:C1}--\eqref{eq:C5}
give $Q\ge4M$ up to the preceding event from the left, and
\eqref{eq:F5} gives $i>1/8+A$. At the current event we have
$1/8+s'<i'\le1/6+s'$ in either case. Thus \eqref{eq:I6}
bounds $s'$ and supplies the even coefficient when both steps
are deficits. If $s'=0$, \eqref{eq:I7} excludes approximation.

\paragraph{Preceding low step.}
At the preceding nearest event $i=H_B(R_j(1/4))$.
The ordinary entrance has $Q=2M$ throughout the current
open band since the ratio at the right end from the
left is $2M$ in both cases of \eqref{eq:T4}. Because all four
conjugates of $b$ over $B$ are central up to the current
event, truncation and integration give
$i'=1/8+i/4+s'$. The two active children have the same
defect by the cross argument following \eqref{eq:P19}.
We verify the grandchild hypothesis of \eqref{eq:P11} for both low
children. For this verification use $A,D,S$ at the level
of $\beta$, as in \eqref{eq:P24}. Thus $D$ is now the field of
the four-root cell of $\beta$, $S=i+r$ and $\gamma=b_{j-2}$
is the chosen child of $\beta$ with maximal effective excess $3A$. If $A>0$, the inherited
event has an actual conjugate gap with $a=A$ on $\beta$.
Indeed the incoming ratio at this entrance must be $2M_{j-1}$,
since there is no fall before the nearest event and that
event reduces the ratio to $M_{j-1}$. Thus the initial bound
$4M_{j-1}$ forced a fall at $A$. By \eqref{eq:E5}, the preceding
strict quartet was tracked to precision $>1/2+A$.
Here $D=L(\gamma)$ by that same identity. Its displacement
is at most $1/6+A$, since $H_D$ at the entrance is at most $2S-(1/2-A)\le1/6+A$.
Consequently $A<1/24$ by induction.
The other low child has the same gap on the same lift,
because both low zeros differ from $T(b)$ to valuation
at least $1/2$. Any larger effective excess $3A'$ among
its own children would contradict \eqref{eq:E5} at $a=A<A'$,
since $1/2-\epsilon>3A'$. Thus all four grandchildren
have defects at most $1/2+3A<5/8$.

When $A=0$, the step of $\gamma$ ended with an event at
its nearest or borderline threshold. Indeed this holds for
a preceding deficit. Otherwise a higher incoming ratio again
prevents the required low outcome. In the latter case the
preceding area is at most $1/6$ by the same integration
and the induction assertion for the small outgoing ratio
applies. The lift at that event moves $\beta$ by valuation
$1/4$, and moves the other low zero to the same precision.
Thus on either low zero every active child realizes a
conjugate gap of valuation $1/2$, since its distance from
the common parameter has valuation at least $1/2$ and
the relative error changes strictly above this valuation.
This excludes a strictly high child, proving the required
bound in this case too.

At the lifted point $T_*$ these bounds on the grandchildren
still hold. Indeed it differs from each low zero by valuation
at least $1/2$. Their respective next parameters therefore
differ by valuation at least one. By \eqref{eq:T} and Euler the two
coordinates measuring any defect below $3/4$ change to
strictly higher valuation than that defect on this smaller
disk. The estimates \eqref{eq:T} at the grandchildren are available
by the original minimality of $h$. Thus \eqref{eq:P11} is available,
at a child level at least three, with the two embedding
displacements $r,i>1/12$.
The comparison \eqref{eq:P20}--\eqref{eq:P24} and its strict version now
give exactly the desired conclusions in \eqref{eq:T4}. This
finishes the induction and proves Proposition~\ref{assertions}.
The deduction following its statement proves Proposition~\ref{dyadic},
and \eqref{herm} together with the count in Section~\ref{disks}
proves Theorem~\ref{main}. \hfill$\square$

\end{document}